\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Bord}{\mathcal B}
\newcommand{\Cact}{\mathcal C}

\newcommand{\Spec}{\operatorname{Spec}}

\title{Five slices, sharp defining degree, and\\ universal affine schemes in tensor border rank}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Five slices, sharp defining degree, and universal affine schemes in tensor border rank},pdfdisplaydoctitle=true}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\begin{abstract}
Over every algebraically closed field, the least degree bound for equations defining the border-rank-at-most-$r$ locus in format $5\times r\times r$ as a set is $\exp(\Theta(r^2))$. We construct affine-linear tensor sections whose ideal-theoretic pullbacks realize division-free arithmetic circuit systems, including nonreduced schemes, with matrix size linear in circuit size. A finite flat pencil family produces both many simple intersection points and a single intersection of the same exponential length. We also study local generator growth, explicit exterior witnesses, and the contrasting four-slice construction. The proofs connect finite Schubert intersections, invariant-subspace incidence, alternating compression, and Fitting ideals.
\end{abstract}
\tableofcontents

\section{Introduction and statements}\label{sec:introduction}

Let $K$ be an algebraically closed field of arbitrary characteristic and put $W_{m,r}=K^m\otimes K^r\otimes K^r$. Write $\Bord_r(W_{m,r})$ for the reduced affine variety of border-rank-at-most-$r$ tensors and $\Cact_r(W_{m,r})$ for the reduced closure of spans of schemes of length at most $r$ on the Segre variety. In this paper $\Bord_r$ and $\Cact_r$ mean these loci in $W_{5,r}$. Although the ambient ideals are radical, their pullbacks to affine-linear sections need not be. We study both their point sets and their scheme-theoretic pullbacks.

Three complexity measures will be kept separate. The set-theoretic defining degree is the least $D$ for which equations of degree at most $D$ cut out the whole variety. A separator at an exterior point is a single vanishing equation nonzero there. A local minimal-generator number is the dimension of $I/\mathfrak m I$ at a point. Large degree does not imply a large arithmetic circuit: repeated squaring is a familiar counterexample. Conversely, a pencil detecting many exterior points need not capture the ideal's nilpotents.

\begin{theorem}[Five-slice degree]\label{thm:five-degree}
For all sufficiently large $r$, over every algebraically closed field,
\[
  \exp(\Omega(r^2))\le d_{\rm set}(\Bord_r)\le\exp(O(r^2)).
\]
An affine pencil meets $\Bord_r$ and $\Cact_r$ in the same finite set of $\exp(\Omega(r^2))$ distinct points. Every polynomial separating any other point of the pencil from either locus has degree at least this cardinality.
\end{theorem}

The lower bound comes from a transverse intersection of 64 Schubert conditions, each imposed on a $k$-plane in a $2k$-space. A moving linear test assigns distinct parameters to the solutions. The alternating-array compression transports the entire finite incidence into only four nonidentity slices, and an identity slice makes five. The matching upper exponent follows from a degree estimate for the abstract join of $r$ Segre cones and a finite projection that separates each prescribed exterior point; Section~\ref{upper:section} proves the needed estimate rather than treating the pencil as an upper-bound argument. This strengthens the degree profile of the earlier unit-tensor orbit-closure construction~\cite{GanzUnit} while retaining its distinction between geometric loci and inverse-image ideals.

\begin{theorem}[Universal affine scheme sections]\label{thm:five-schemes}
Suppose a division-free arithmetic circuit of size $s$ computes polynomials $f_1,\ldots,f_u$ over $K$, counting inputs, wires, gates, and outputs. There is an affine-linear embedding $\Phi$ of the input space into $W_{5,r}$, with $r=O(s+1)$, such that
\[
 \Phi^*I(\Bord_r)=\Phi^*I(\Cact_r)=(f_1,\ldots,f_u).
\]
The equality is of ideals, including nilpotents, and persists under increasing $r$ by padding.
\end{theorem}

Circuit equations first become equations for invariant subspaces of a finite quiver. The five-slice array represents that incidence, while the Fitting argument transfers its full ideal to the tensor section. The schemes can therefore have arbitrary singularities and embedded structure despite the reduced ambient loci. The proof occupies Sections~\ref{sec:05} and~\ref{sec:06}.

\begin{theorem}[Collision and local generators]\label{thm:five-local}
A second line in the same five-slice construction has a unique intersection point of scheme length $B=\exp(\Omega(r^2))$ with each locus; a parallel line has $B$ simple intersections. At a suitable point of either locus, every local ideal-generating family contains $\exp(\Omega(r^4))$ linearly independent members of degree at least $\exp(\Omega(r^2))$. Using the degree-component Hamiltonian-cycle circuit bound of~\cite{OpenAIHC}, each of these members also has border arithmetic-circuit size at least
\[
 \exp\!\left(\Omega\!\left(\frac{(\log r)^2}{(\log\log r)^2}\right)\right).
\]
\end{theorem}

The collision statement is proved in Section~\ref{collision:main}, with exact scheme length rather than only a set-theoretic count. The generator count uses weighted Hamiltonian-cycle extraction to avoid characteristic-dependent cancellation. Its circuit corollary uses an external arithmetic theorem; the geometric degree and generator-count assertions do not. A deterministic integral exterior tensor over $\mathbb C$ and the four-slice comparison appear in Sections~\ref{sec:08} and~\ref{sec:09}. The latter establishes a superpolynomial lower bound, without asserting the optimal four-slice exponent.

\begin{center}
\begin{tikzpicture}[node distance=5mm and 7mm,>=Latex,
 box/.style={draw,rounded corners,align=center,minimum width=31mm,minimum height=10mm,font=\small}]
 \node[box] (s) {Schubert\\intersection};
 \node[box,right=of s] (q) {quiver and circuit\\incidence};
 \node[box,right=of q] (a) {alternating\\compression};
 \node[box,below=of a] (t) {five-slice\\tensor section};
 \node[box,left=of t] (l) {pencils and\\local ideals};
 \draw[->] (s)--(q);\draw[->] (q)--(a);\draw[->] (a)--(t);\draw[->] (t)--(l);\draw[->] (s) |- (l);
\end{tikzpicture}
\end{center}

\paragraph{Conventions.} Closures are Zariski closures over the stated algebraically closed field. Border cactus rank refers to the reduced closure of length-$r$ spans, not to an ideal-theoretic image of a chosen Hilbert scheme. We distinguish the degree needed to separate one point from the degree needed to define the entire variety. Classical context includes Strassen's commutator method~\cite{Strassen1983}, secant ideal work of Landsberg and Manivel~\cite{ULM}, and Grassmannian intersection theory as in Fulton~\cite{Fulton1998}. Related all-characteristics minimal-border-rank hardness is treated in~\cite{GanzConcise}; the present paper concerns equations and section ideals.

\section{Equations, incidence and universality in context}
\label{sec:contextfive}
\subsection{Which parameters are allowed to grow?}
There are two reasons to seek equations for a secant variety. An equation that
survives evaluation at a particular tensor certifies a lower bound for that
tensor. A collection of equations that separates \emph{every} exterior point
provides a membership criterion. The first task is pursued, for example, by
Hauenstein, Ikenmeyer and Landsberg~\cite{LitHIL}. For an instance of the
second, see Qi's work on the third secant of a Segre product~\cite{LitQi}.
In comparing the two, it helps to put the quantifiers into the notation.
For a proper closed subset $X$ of affine space and a point $p$ outside it, set
\[
 \delta_X(p)=\min\{\deg h:h\in I(X),\ h(p)\ne 0\}.
\]
Then
\[
 d_{\rm set}(X)=\max_{p\notin X}\delta_X(p).
\]
Indeed any finite set of generators bounds the right side, so the maximum
exists. Conversely take a basis of the finite-dimensional subspace of the
ideal up to the indicated maximum degree. At every exterior point some
basis member has nonzero value. In the conical case homogeneous components
can be taken separately. Neither the number of basis members nor the
cost of evaluating them enters this identity.

For fixed rank threshold, Draisma and Kuttler~\cite{LitDK} establish a
bounded-degree theorem uniform in the dimensions and number of factors
in their setting. The dependence of the bound on the threshold is precisely
what matters here. Even if there are only three factors and the first
dimension stays at five, the other two dimensions and the rank threshold
can grow together. The resulting lower bound on the dependence is already
exponential in the square of the threshold. There is no conflict with
uniformity in the format. For comparison, Snowden's finiteness theory
for syzygies~\cite{LitSn} studies how equations and relations can vary
with Segre embeddings. A uniform description of families of relations,
an upper bound on the largest generating degree, and a pointwise bound
on $\delta_X$ have different logical strengths.

One can see the distinction even on the format studied here. For $r\ge 5$
all ordinary one-factor flattenings have rank at most $r$ for dimension
reasons. On the other hand, in coordinates with first slice the identity,
noncommutation of two further slices can certify nonmembership at once.
To see the degree cost, write $A,B,C$ for the three selected slices and form
\[
        B\,\operatorname{adj}(A)\,C-C\,\operatorname{adj}(A)\,B.
\]
On a dense set of sums of $r$ simple tensors, the slices have simultaneous
left and right factors with diagonal middle matrices and $A$ is invertible.
The displayed expression vanishes there, hence on the whole secant cone.
Its entries have degree $r+1$. Taking $A=I$, $B=E_{12}$, $C=E_{21}$ gives
a nonzero diagonal difference in every characteristic. Thus there are
exterior points with a short certificate in the very same space where
other points require exponentially high degree. In particular, all these
commutator equations vanish identically along our long pencils once the
number of intersection points exceeds $r+1$. This last assertion follows
by restriction to one variable, with no choice of coordinates on the pencil.

\subsection{What is retained by the matrix description?}
Commuting slices are central to Strassen's equations~\cite{Strassen1983}
and to the study of abelian tensors by Landsberg and Micha\l ek~\cite{LitLM}.
For concise tensors of minimal border rank, see Jelisiejew, Landsberg and
Pal~\cite{LitJLP}. A related question asks for a common enlargement of a
tuple of matrices to a commuting tuple. Koiran studies the connection
to rank, and the computation and uniqueness of extensions~\cite{LitK,LitK2}.
Here the auxiliary data include subspaces of prescribed dimensions.
Remembering the dimensions prevents a vacuous solution obtained by
choosing all the subspaces zero. Remembering the scheme structure
prevents a second loss of information when several subspaces coalesce.
The large ambient matrix size in an incidence construction should also
be distinguished from the dimensions of the minimal supporting spaces
of its specialized tensors.

One useful diagnostic is to write the incidence equations in a chart.
Represent a subspace at vertex $i$ by the columns of
$\bigl(\begin{smallmatrix}I\\X_i\end{smallmatrix}\bigr)$.
For an arrow to vertex $j$ with blocks $A,B,C,D$, the condition is
\[
 C+D X_i-X_j A-X_j B X_i=0.
\]
Indeed the upper block forces the matrix of the restricted map to be
$A+B X_i$, after which the lower block gives exactly the displayed
condition. The computation holds over any commutative base ring.
The final product explains how quadratic relations can appear even
for constant arrows. The chart also shows the danger of eliminating
the subspaces by solving the equations only over a field. For instance,
$y=x^2$ and $y=0$ have a unique solution over a field, whereas the
projection to $x$ has defining ideal $(x^2)$. The distinction persists
if more variables are introduced to record successive squarings.

\subsection{From moduli spaces to embedded sections}
Reineke~\cite{LitR} realizes projective varieties as quiver
Grassmannians. Hille~\cite{LitHi} explains the link between Hilbert
schemes, moduli of representations and quiver Grassmannians, including
scheme-theoretic constructions. These results suggest the use of arrows
to encode multiplication. They leave a further requirement for the
present application. Given an ideal in specified input coordinates we
must recover that very ideal by restricting equations on a fixed kind
of tensor space. A realization as a parameter space alone gives no
such restriction map.

For example, apply Theorem~\ref{thm:five-schemes} to the outputs
$x^2,xy,y^3$. The input coordinate ring modulo the pulled-back ideal
has basis $1,x,y,y^2$. Its maximal ideal has a two-dimensional cotangent
space and a one-dimensional square. A generic line through the origin
cuts out length two, even though the whole scheme has length four.
The special line $x=0$ cuts out length three. These assertions follow
by substituting $(x,y)=(at,bt)$ into the three outputs, separating
$a\ne0$ from $a=0$, $b\ne0$. They describe actual restrictions of
the same ambient tensor ideal. Neither checking the support nor
finding one line of high contact would determine the ideal in this example.

This comparison matters also for complexity statements. Shitov~\cite{LitSh}
and Schaefer and \v Stefankovi\v c~\cite{LitSS} study the complexity of
ordinary tensor rank. Bl\"aser, Ikenmeyer, Lysikov, Pandey and
Schreyer~\cite{LitBIP} treat variety membership including slice rank and
minrank. A slice in the present title is a matrix obtained by contraction
against a basis covector. Five such matrices specify the input format.
The threshold in our theorem concerns border rank with respect to the
Segre variety. Moreover deciding whether a given input annihilates a
given list of circuit outputs is different from deciding whether there
exists an input that does so. The section construction retains input
coordinates, and any use as an existential test must account for that
quantifier.

\subsection{The role of cactus rank}
Border apolarity, as developed by Buczy\'nska and
Buczy\'nski~\cite{LitBB2}, tracks limits of decompositions through a
multigraded Hilbert scheme. Their work on border cactus
decompositions~\cite{LitBB} supplies further context for the distinction
between finite schemes and limits of reduced schemes. A general issue
with rank methods is that bounds on simple tensors extend to larger
classes than the class one initially wishes to test. See Efremenko,
Garg, Oliveira and Wigderson~\cite{LitEG} for rank methods in arithmetic
complexity, and Buczy\'nski~\cite{LitB} for the geometric role of cactus
varieties. One must specify the class of tests carefully. In particular,
Dole\v z\'alek and Micha\l ek~\cite{LitDM} construct tangency flattenings
giving determinantal equations that distinguish secant and cactus loci.

The transfer here goes in two directions. If a pencil contains $N$
distinct points of $\Bord_r$, every equation of $\Cact_r$ vanishes at
those points because $\Bord_r\subseteq\Cact_r$. To get a lower bound
for defining $\Cact_r$, one must still exhibit a point on the pencil
outside the larger locus. The incidence argument supplies precisely
this exclusion. For ideals the direction of containment reverses.
Writing $J$ for the circuit ideal, the two substantive inclusions are
\[
 J\subseteq\Phi^*I(\Cact_r)
       \quad\text{and}\quad
 \Phi^*I(\Bord_r)\subseteq J.
\]
The middle inclusion is automatic. Replacing $J$ on the right by
$\sqrt J$ would erase the distinction in the length-four example above.
This is why the argument needs both a construction over quotient rings
and a way to obtain equations on the larger locus.

\section{Tensor loci and finite incidence}
\label{sec:02}

\noindent The transfer from tensor rank to a finite incidence problem begins with a normalized identity slice. Alternating blocks of the remaining slices record the failure of a proposed simultaneous diagonalization. Their factorization through an auxiliary $h$-space becomes the parameter that can encode invariant planes. The construction below gives both directions: a factorization yields a border-rank realization, while a border-rank limit yields a plane satisfying closed incidence conditions.

\begin{center}\begin{tikzpicture}[>=Latex,node distance=14mm and 18mm,every node/.style={font=\small}]
\node[draw,rounded corners] (e) {$E$};
\node[draw,rounded corners,right=of e] (l) {$L\oplus K$};
\node[draw,rounded corners,right=of l] (f) {$F$};
\draw[->,bend left=12] (e) to node[above] {$B_i,Q_i$} (l);
\draw[->,bend left=12] (l) to node[above] {$D_i,P_i$} (f);
\draw[->,bend right=33] (e) to node[below] {$C_{ij}=P_iQ_j-P_jQ_i$} (f);
\end{tikzpicture}\end{center}

\subsection{Exponential degree on a pencil for three-factor Segre secants}
\label{source:SecLinear}

Work over an algebraically closed field $\mathbb F$. Tensor rank and border rank are taken for three ordinary tensor factors. Write $V_r$ for the reduced affine cone of border rank at most $r$.

\textbf{Theorem.} There is a fixed number $m$ such that, for every sufficiently large $r$, an affine line of tensors in format $m\times r\times r$ meets $V_r$ in a finite set of at least $2^{\Omega(r)}$ distinct points. In particular the same holds in cubic format $r\times r\times r$.

Every polynomial vanishing on $V_r$ and nonzero at \textbf{any} other point of this line has degree $2^{\Omega(r)}$ or higher. Consequently even set-theoretic defining equations require this degree. The conclusion concerns ordinary degree. Unrestricted circuits can have exponentially large degree.

The key is to count invariant planes of one endomorphism while using just a linear number of tensor coordinates per matrix side. We first give the transfer to border rank, as it also applies to other matrix data.

\subsubsection{Alternating matrices and compression}\label{source:SecLinear:s1}

For $d$ fixed and finite-dimensional spaces $E,F$, consider an alternating array $C_{ij}:E\to F$, $1\le i,j\le d$. Here alternating means $C_{ii}=0$ and $C_{ji}=-C_{ij}$ even in characteristic two. Call it realizable in dimension $h$ if
\[
             C_{ij}=P_iQ_j-P_jQ_i
\]
for maps $Q_i:E\to K$, $P_i:K\to F$ through an $h$-space $K$.

\textbf{Transfer.} Put $e=\dim E$, $f=\dim F$. There are tensors $\mathcal T(C)$ given by affine-linear functions of $C$, of format $(d+1)\times N\times N$ with $N=O_d(e+f)$, such that
\[
 \mathcal T(C)\in V_{N+h}
 \quad\Longleftrightarrow\quad
 C\in\overline{\{\text{arrays realizable in dimension }h\}}.
\]
Any larger $N$ works as well.

\textbf{Proof, construction and necessity.} Take $H=E\oplus L\oplus F$ of dimension $N$. On this space use the identity slice and $d$ matrices $A_i$ with just two possibly nonzero blocks
\[
                B_i:E\to L,\qquad D_i:L\to F .
\]
Require $D_iB_j-D_jB_i=-C_{ij}$. To achieve this take $d$ copies of $E$ in $L$ with $B_i$ the corresponding inclusion. Take $D_iB_j=-C_{ij}$ for $i<j$ and zero otherwise. Let $D_i$ vanish on the remaining coordinates of $L$.

On the open chart with first slice invertible, normalize by left multiplication by its inverse. A tensor of rank at most $N+h$ is a limit of ones admitting a decomposition with all first-slice coefficients nonzero, by perturbing those coefficients. After normalization the remaining matrices have the form $X\Lambda_i Y$ with $XY=I_N$ and $\Lambda_i$ diagonal on an $(N+h)$-space, using zero summands if needed. Then
\[
 -[X\Lambda_iY,X\Lambda_jY]
 =X\Lambda_i(I-YX)\Lambda_jY-X\Lambda_j(I-YX)\Lambda_iY.
\]
The idempotent $I-YX$ has rank $h$. Taking the block from $E$ to $F$ and passing to the closure proves necessity. This is the simultaneous version of the commutator argument of Strassen.

\textbf{Proof, sufficiency.} Assume first that $C$ is realizable. Extend $L$ to $L'=L\oplus K$, replacing $B_j$ by $(B_j,Q_j)^{\mathsf T}$ in block notation and $D_i$ by $(D_i,P_i)$. Write the resulting maps as $B'_j,D'_i$. The products $\beta_{ij}=D'_iB'_j$ satisfy $\beta_{ij}=\beta_{ji}$. The enlarged matrices commute.

Here is a stable diagonalization argument, since mere commutativity would be insufficient. Allow
\[
            \dim L\ \ge\ de+d(e+f)+2\binom{d+1}{2}\min(e,f).
\]
Stack the $D'_i$ vertically to get $D:L'\to F^d$ and concatenate the $B'_j$ horizontally to get $B:E^d\to L'$. By using disjoint unused parts of $L$ for a small injective perturbation of $B$ and a small surjective perturbation of $D$, assume $B$ injective and $D$ surjective without changing $DB=\beta$. It will suffice to take a limit at the end.

Write
\[
           \beta_{ij}=\sum_p w_{pi}w_{pj}x_p y_p ,
 \qquad w_p\in \mathbb F^d,\ x_p\in F,\ y_p\in E^*,
 \qquad \sum_p w_{pi}x_p y_p=0 .
\]
Indeed the symmetric scalar matrices are spanned by $ww^{\mathsf T}$ for coordinate vectors and their pairwise sums. Each matrix coefficient in this basis has rank at most $\min(e,f)$. Split every term with vector $w$ into two with vectors $w,cw$, for $c\ne0,1$, multiplying the two rank-one matrices by constants $\lambda,\mu$ satisfying $\lambda+c^2\mu=1$, $\lambda+c\mu=0$. This works in all characteristics. Add at most $d(e+f)$ terms with $x_p=0$ or $y_p=0$ to make the maps
\[
         \widetilde B_j=(w_{pj} y_p)_p,\qquad
         \widetilde D_i=(w_{pi} x_p)_p
\]
jointly injective and jointly surjective in the concatenated and stacked senses, respectively. The first display gives rows, the second columns. Fill out to $\dim L'$ by zero terms.

The two factorizations of $\beta$ are related by a change of basis on $L'$. Indeed the isomorphism $Bv\mapsto \widetilde Bv$ identifies the intersections of the two images with the respective kernels of $D,\widetilde D$. Extend it to an isomorphism on those kernels, then lift a common basis of a complement of the image of $\beta$ in $F^d$. This gives the required change of basis.

Use the tilded form and add diagonal entries $\epsilon w_{pi}$ to the middle block of each enlarged matrix. For $\epsilon\ne0$ the middle basis vectors $e_p$ give simultaneous eigenvectors $(0,e_p,x_p/\epsilon)$. All of $F$ is a common zero eigenspace in the sense that every matrix kills it. Vectors
\[
                   (v,-(y_p v)_p/\epsilon,0),\quad v\in E,
\]
are also killed, by the first-moment identity. These vectors give a common eigenbasis. Thus the enlarged tensor with identity slice has border rank at most $N+h$. Projecting back to $H$ on both matrix sides gives the desired tensor. Closedness and the affine-linear construction give sufficiency throughout the closure. $\square$

\subsubsection{Encoding an invariant subspace}\label{source:SecLinear:s2}

Fix an $h$-space $K$, and identify $H_0=X\oplus Y$ with $K\oplus K$. Use $E=H_0\oplus E_+$ and $F=H_0\oplus F_+$. Fix endomorphisms $a,d_0$ of $K$ and put $g=a-d_0$. (The number of indices is still denoted by $d$.) Fix maps $L:K\to F_+$ and $R:E_+\to K$.

The desired subspace is the graph $\{(Ay,y): y\in K\}$ of an endomorphism $A$ satisfying
\[
                  d_0 A=Aa,\qquad LA=0,\qquad AR=0.
\]
Assume also $a(\operatorname{im}R)\subseteq\operatorname{im}R$. We want invariance under a distinguished operator and a list of auxiliary operators on $H_0$,
\[
             N_J=\begin{pmatrix}e_J&f_J\\g&h_J\end{pmatrix},
 \qquad      N_i=\begin{pmatrix}e_i&f_i\\0&h_i\end{pmatrix}
 \quad (i\in\mathcal I),
\]
where $a h_i=h_i a$ for each auxiliary operator. The symbol $h_i$ denotes a matrix.

We construct an alternating array on indices $1,2,J,\mathcal I,p,q$. Its entries are affine-linear in the $f_i$ and $f_J$ for fixed other data. For now list the blocks from $H_0$ to $H_0$. Set $C_{21}=I$, $C_{j2}=N_j$ and
\[
 C_{j1}=
 \begin{pmatrix}a_j&h_j-e_j\\0&d_j\end{pmatrix}
 \qquad(j\in\{J\}\cup\mathcal I),
\]
where $(a_J,d_J)=(a,d_0)$ and $(a_i,d_i)=(0,0)$ for $i\in\mathcal I$. For $i,l\in\mathcal I$ set
\[
 C_{il}=\begin{pmatrix}0&e_i h_l-e_l h_i\\0&0\end{pmatrix},
 \qquad
 C_{Ji}=\begin{pmatrix}
  -e_i a & e_J h_i-e_i h_J-f_i a\\0&-d_0 h_i
 \end{pmatrix}.
\]
All these entries are zero elsewhere. The remaining blocks are defined by
\[
 \begin{array}{llll}
 C_{p1}=(0,L), & C_{p2}=(-L,0), &
 C_{pJ}=(-La,-Lh_J), & C_{pi}=(0,-Lh_i),\\
 C_{1q}=\binom{R}{0}, & C_{2q}=\binom{0}{R}, &
 C_{Jq}=\binom{-e_J R}{d_0 R}, & C_{iq}=\binom{-e_i R}{0}.
 \end{array}
\]
The first row is from $H_0$ to $F_+$ and the second from $E_+$ to $H_0$. Finally $C_{pq}=LR$ from $E_+$ to $F_+$. Extend by zero blocks and alternation.

\textbf{Graph criterion.}

\begin{itemize}
\item Any graph as above gives a realization in dimension $h$.
\item If the array belongs to the closure of the realizable arrays, there is an invariant $h$-plane $W\subset H_0$ for all $N_j$ with
\end{itemize}
\[
                 0\oplus\operatorname{im}R\ \subseteq W
                 \ \subseteq\ \ker L\oplus Y.
\]
No graph assumption is needed in this direction.

\textbf{Proof.} In the first direction take
\[
\begin{aligned}
 P_1&=\binom I0, & P_2&=\binom A I, &
 Q_1&=(0,I), & Q_2&=(-I,A),\\
 P_j&=\binom{A a_j-e_j}{d_j}, &
 Q_j&=(-a_j,Aa_j-h_j).
\end{aligned}
\]
on the main blocks. Extend these by zeros. Take $P_p=L$ into the extra rows, $Q_q=R$ on the extra columns and $P_q=Q_p=0$. Invariance says
\[
              f_j=A(a_j-d_j)A+A h_j-e_j A.
\]
Multiplying gives the specified blocks. In particular the only potentially variable part of the upper right block of $C_{Ji}$ is $e_i A a-A a h_i=-f_i a$. The extra blocks use $LA=AR=AaR=0$.

For the second direction work in the open set of arrays whose block $C_{21}:H_0\to H_0$ is invertible. In any realization the full $C_{21}$ has rank at most $2h$, so on the closure it has rank exactly $2h$ in this open set. By regular row and column operations normalize $C_{21}$ to the identity on the main block and zero elsewhere. These operations, applied to every entry, preserve realizability and are the identity at the displayed array. The images of $P_1,P_2$ for a normalized realization sum directly to $H_0$, and $Q_1,Q_2$ vanish on $E_+$. Also
\[
             Q_2P_2=0
\]
by applying $P_2 Q_1-P_1 Q_2$ to $P_2$. Hence $W=\operatorname{im}P_2$ is invariant under the main blocks of all $C_{j2}$, since $C_{j2}P_2=-P_2Q_jP_2$. The extra columns of $C_{2q}$ land in $W$, and the extra rows of $C_{p2}$ kill $W$. These are closed incidence conditions on the normalized data and a Grassmannian. Properness gives a $W$ at the limit, as asserted. $\square$

\subsubsection{Exactly a central binomial coefficient of parameters}\label{source:SecLinear:s3}

Fix $k\ge1$. Use five summands indexed by $0,*,1,2,\infty$ in $H_0$, with dimensions
\[
\begin{array}{c|ccccc}
s&0&*&1&2&\infty\\ \hline
\dim X_s&1&k&k&k&0\\
\dim Y_s&0&1&k&k&k .
\end{array}
\]
Thus $h=3k+1$ and $H_s=X_s\oplus Y_s$ in this table, with the full direct sum denoted by $H_0^{\rm tot}$ to disambiguate the index $0$ from the earlier notation for the whole space.

Identify copies of $K$ so the corresponding coordinate groups match as follows,
\[
                X_0\to Y_*,\qquad X_*\to Y_\infty,\qquad
                X_1\to Y_2,\qquad X_2\to Y_1 .
\]
Give $0,*,1,2,\infty$ scalar labels with only $*$ and $1$ sharing a label. Let $d_0$ act on $X_s$ by its label and $a$ on $Y_s$ by its label. Then the lower left block $g=a-d_0$ acts by isomorphisms on the four displayed pairs. The identifications of matching coordinate groups can be chosen independently, so \textbf{any} four isomorphisms can be prescribed this way. Take $L$ the projection to $X_0$ and $R$ the inclusion of $Y_\infty$.

Use among the $N_i$ the five projectors onto the summands, which meet the required commutation condition. For $N_J$ take the isomorphisms $X_0\to Y_*$ and $X_*\to Y_\infty$ above, and two isomorphisms
\[
              U:H_1\to H_2,\qquad V:H_2\to H_1
\]
with invertible lower left blocks, using those blocks for the last two identifications. No other components occur.

Use two more auxiliary operators, each zero on summands other than $H_*$.

\begin{itemize}
\item The first sends $(x,b)\in X_*\oplus Y_*\simeq \mathbb F^{k}\oplus \mathbb F$ to $(x,b y_0)\in X_1\oplus Y_1$, identifying $X_*$ with $X_1$ and taking a fixed nonzero $y_0\in Y_1$. Here and below coordinate spaces are over the given field.
\item The second sends $(x,b)$ to $\ell(x)-tb$ in $X_0$ for a fixed nonzero linear functional $\ell$.
\end{itemize}

The first has lower right block commuting with $a$ because $*$ and $1$ have the same label. The second has lower right block zero.

Choose $U,V$ so $VU$ has $2k$ distinct eigenvalues and all its invariant $k$-planes $Z$ are graphs over $Y_1$, with $UZ$ graphs over $Y_2$. Require also that for $Z=\operatorname{graph}(A_Z)$ the scalars
\[
                         \ell(A_Z y_0)
\]
are pairwise distinct. These are simultaneous nonempty open conditions. Indeed first choose an ordered eigenbasis in $H_1$ and distinct nonzero eigenvalues. For each subset of size $k$ the projection condition is a nonzero minor test. For each pair of distinct subsets place a basis vector unique to the first at $(0,y_0)$ and one unique to the second at $(x_0,y_0)$ with $\ell(x_0)=1$. Complete the two subsets by lifting the same remaining basis of $Y_1$, matching their common vectors and using independent differences in $X_1$ for the other unmatched pairs. This is possible since the number of unmatched pairs including the first is at most $k$. Extend their union to a basis. This proves the separation condition for each pair is nonempty, so irreducibility gives a simultaneous choice. Finally for this endomorphism $M$ take $U$ general and $V=MU^{-1}$. The two lower left blocks are invertible on nonempty open sets and each $UZ$ is transverse to $X_2$ on a nonempty open set.

\textbf{Counting.} Any plane $W$ supplied by the closure part of the graph criterion splits into $W_s$ by the projectors, with $W_0=0$ and $W_\infty=Y_\infty$. The isomorphisms in both directions imply $W_2=UW_1$ and $VU W_1=W_1$. Hence
\[
                  2\dim W_1+\dim W_*=2k+1 .
\]
In particular $\dim W_1\le k$. Every invariant subspace of dimension at most $k$ is contained in an invariant $k$-plane, by simple spectrum. Thus $W_1$ is transverse in the sense $W_1\cap X_1=0$. The first extra operator embeds $W_*$ into $W_1$ with projection to $Y_1$ of dimension at most one. Therefore $\dim W_*=1$ and $\dim W_1=k$. The two extra operators now force $t=\ell(A_{W_1}y_0)$.

Conversely choose any such invariant $k$-plane $Z$. Take $W_1=Z$, $W_2=UZ$, $W_*$ the span of $(A_Zy_0,1)$ and the prescribed end summands. The sum is invariant and is the graph of a map $A$ which respects the labels, has zero $X_0$ component and kills $Y_\infty$. This gives a realization at the stated scalar.

The transfer therefore gives exactly $\binom{2k}{k}$ parameters. There are $d=12$ indices, counting $1,2,J$, seven auxiliary operators and $p,q$. Both $e$ and $f$ are $O(k)$. Take $k=\lfloor c r\rfloor$ with any sufficiently small fixed $c>0$ and $N=r-h$. This meets the stable size requirement for all sufficiently large $r$. Zero padding the two matrix sides from $N$ to $r$ preserves border rank by inclusion and projection. Taking $m=13$ proves the theorem. $\square$

\section{Transverse Schubert intersections in every characteristic}
\label{sec:03}

\noindent Two versions of the finite Schubert construction are needed for different purposes. Osculating flags over the complex numbers supply an explicit specialization and a direct polynomial model. For arbitrary characteristic we use a transverse incidence projection at a displayed point, then take general flags. Both versions have the same top intersection number; the second avoids any appeal to generic transversality of osculating flags in positive characteristic. The numerical estimate is a representation-theoretic bound on that intersection number.

\subsection{Schubert intersections yielding many distinct values of a moving linear test}
\label{source:SchubertLines}

Let $k$ be a positive multiple of 32. Put $U=\mathbb C[z]_{<2k}$ and
\[
          E_j(u)=\{p\in U: \operatorname{ord}_u p\ge j\}.
\]
Here the zero polynomial belongs to every $E_j$. Use either of the following parameter rows.

\begin{center}
\begin{tabular}{ccc}\toprule
Number of flags $a$ & Height $h$ & Width $w$ \\ \midrule
$64$ & $k/2$ & $k/32$ \\
$2k$ & $1$ & $k/2$ \\ \bottomrule
\end{tabular}
\end{center}

\textbf{Lemma.} Consider the $k$-planes $P\subset U$ satisfying
\[
                 \dim(P\cap E_{k-h+w}(i))\ge h,\qquad i=1,\ldots,a.       \tag{S1}
\]
For either row the solution set is finite of cardinality $N\ge\exp(\Omega(k^2))$. All the displayed dimensions are exact and $P\cap E_{k+w}(i)=0$ at the specified points. For each $s\notin\{1,\ldots,a\}$, every solution has
\[
         R_P(s)=P\cap E_{k-1}(s)\text{ a line},\qquad
         P\cap E_k(s)=0.
\]
Add the test
\[
           p^{(k-1)}(s)-\theta H(p)=0\qquad (p\in R_P(s)),             \tag{S2}
\]
where $H\in U^*$. For general $s,H$ it is solvable at exactly $N$ distinct values of $\theta$. At $\theta=0$ it is impossible for \textbf{every} permitted $s$ and \textbf{every} $H$.

\subsubsection{Transversality and vanishing orders}\label{source:SchubertLines:s1}

Condition (S1) is the rectangular Schubert condition $(w^h)$ for the osculating flag at $i$ in the polynomial model of the Grassmannian. Indeed its last essential rank condition is the one displayed, and the smaller ranks follow by nesting and codimension. The codimensions sum to $ahw=k^2$. The theorem of Mukhin, Tarasov and Varchenko~\cite[Corollary~6.3]{MTV2007} on transversality at distinct real points shows that the points in the indicated Schubert cells are counted without multiplicity.

To check that no boundary cells contribute, use the Wronskian of a basis of $P$. This is a nonzero polynomial of degree at most $k^2$. Indeed a basis of distinct degrees gives a nonzero Vandermonde leading factor, and the maximal sum of the degrees less $k(k-1)/2$ is $k^2$. At any finite $u$ take a basis adapted to vanishing order with orders $e_1<\cdots<e_k$. The same Vandermonde argument gives Wronskian order $\sum_j(e_j-j+1)$. At the points of (S1), the largest $h$ orders start at least at $k-h+w$, hence this sum is at least $hw$. The full degree budget is used. Thus those $h$ orders are precisely $k-h+w,\ldots,k-1+w$ and the others $0,\ldots,k-h-1$. At every other point the orders are $0,\ldots,k-1$. This proves the stated rank conclusions and shows that the intersection consists of the indicated cells alone. By the Schubert intersection rule its cardinality is
\[
               N=\int_{\operatorname{Gr}(k,2k)}\sigma_{(w^h)}^{a}.
\]

\subsubsection{Exponential count with 64 conditions}\label{source:SchubertLines:s2}

Use Schur polynomials in $k$ variables and ordinary Grassmannian Schubert calculus, as in Fulton~\cite{FultonYoung}. For $\lambda=((k/32)^{k/2})$ write
\[
                    s_\lambda^{32}=\sum_\mu c_\mu s_\mu .
\]
Every partition occurring is in the $k$ by $k$ square, by the highest-weight bound on its first part. Complementing $\lambda$ with a half-turn in the $k$ by $k/32$ rectangle gives $\lambda$ itself. Thus $c_\mu=c_{\mu^c}$ for complement in the square, by duality $s_\lambda(x)=(x_1\cdots x_k)^{k/32}s_\lambda(x^{-1})$. Schubert duality gives $N=\sum_\mu c_\mu^2$.

We compare representation dimensions using Weyl's formula with natural logs. For each $\mu$ in the square, grouping the positive roots by index difference $j$ gives
\[
 \begin{aligned}
 \log s_\mu(1^k)&=\sum_{j=1}^{k-1}\sum_{i=1}^{k-j}
     \log\left(1+\frac{\mu_i-\mu_{i+j}}{j}\right)\\
    &\le\sum_{j=1}^{k-1}(k-j)\log(1+k/(k-j))\\
    &\le k^2\int_0^1 x\log(1+1/x)\,dx=k^2/2.
 \end{aligned}
\]
Indeed $\sum_{i=1}^{k-j}(\mu_i-\mu_{i+j})\le jk$ by telescoping, and the last integrand is increasing.

For $\lambda$ only pairs with first index in the upper half and second in the lower half contribute. Split both halves into equal quarters of the full index range. On the four resulting rectangles the mean positive index differences are $k/4,k/2,k/2,3k/4$ in some order. By convexity of $x\mapsto\log(1+(k/32)/x)$,
\[
   32\log s_\lambda(1^k)
       \ge 2 k^2\big(\log(1+4/32)+2\log(1+2/32)+\log(1+4/96)\big)
       >0.55 k^2 .
\]
The strict inequality follows already from $\log(1+x)\ge x-x^2/2$. There are at most $\binom{2k}{k}$ shapes. Evaluation at $1^k$ therefore forces some $c_\mu\ge \exp(0.05k^2)/\binom{2k}k$, proving the claimed asymptotic.

\subsubsection{Exponential count with line conditions}\label{source:SchubertLines:s3}

For the second row Pieri's rule counts chains of $2k$ horizontal strips of size $k/2$ reaching the square. Equivalently $N$ is the weight multiplicity of $(k/2,\ldots,k/2)$ in the representation of $\mathrm{GL}_{2k}$ of highest weight $(k^k)$, by the semistandard tableau rule. This balanced weight maximizes the multiplicity. Indeed when two entries differ by at least two, transferring one unit from the larger to the smaller cannot decrease multiplicity, by restricting to the corresponding $\mathfrak{sl}_2$ and holding the remaining entries and the pair sum fixed. The lowering operator is injective on positive weights by the finite-dimensional $\mathfrak{sl}_2$ decomposition. Repetition reaches the balanced weight. Weyl's dimension formula gives dimension at least $(3/2)^{k^2}$ from the $k^2$ cross pairs. At most $(k^2+1)^{2k}$ weights are possible, which proves the assertion.

\subsubsection{Separation and specialization}\label{source:SchubertLines:s4}

The lines $R_P(s)$ depend rationally on $s$ and span $P$ as $s$ varies. Indeed locally choose an analytic generator $p_s(z)$ by solving the full rank jet conditions, normalizing its derivative of order $k-1$ at $s$ to one. It is divisible by $(z-s)^{k-1}$ with a residual factor nonzero at $s$. Its derivatives with respect to $s$ of orders $0,\ldots,k-1$ thus have distinct orders of vanishing in $z$ at that $s$. These $k$ independent vectors lie in the span of the lines as asserted.

Consequently no two distinct $P$ give identical line curves. For general $s$ all the lines are pairwise distinct, and general $H$ takes different nonzero values on their normalized generators. Their reciprocals are exactly the parameters in (S2). At $\theta=0$ the test contradicts the order statement at every permitted $s$.

In particular, suppose a polynomial map of $s,H,\theta$ to an ambient space is affine in $\theta$, and for general $s,H$ maps those $N$ parameters into a closed set $Y$. Every polynomial of degree below $N$ vanishing on $Y$ then vanishes identically after substitution, first for general $s,H$ by the root count and then for all parameters by polynomial identity. This permits an explicit special choice, for example $s=0$, $H=0$, $\theta=0$, even though the separated values of the test were obtained using general parameters.

\subsection{Optimal defining degree in every characteristic}
\label{source:AllFields}

Let $K$ be algebraically closed, with arbitrary characteristic. For the reduced border rank at most $r$ locus of three-factor tensors of side $r$, the least degree bound for a set-theoretic definition is
\[
                           2^{\Theta(r^2)}.
\]
The same estimate holds in format $m\times r\times r$ for every fixed $m$ sufficiently large. The lower bound holds on a single pencil and also for border cactus rank. The constants in the degree estimates do not depend on the characteristic.

For both ideals and every sufficiently large $r$, at a point of either format at least $\exp(\Omega(r^4))$ independent polynomial generators are required locally, each of degree $\exp(\Omega(r^2))$ or more. Using OpenAI~\cite[Theorem~1.1]{OpenAIHC}, each of these generators also requires border arithmetic circuit size at least
\[
                 \exp\left(\Omega((\log r)^2/(\log\log r)^2)\right),
\]
where the threshold may depend on the characteristic. The estimates concern a linearly independent subfamily of every generating family.

We give the modifications to \hyperref[source:SecQuadratic]{the prescribed dimension construction} and \hyperref[source:SecQuiverGenerators]{the generator proof}. They avoid two characteristic issues. Osculating flags are replaced by a direct transversality argument. A sum over a large finite fiber is weighted to avoid multiplication by zero in the field.

\subsubsection{A transverse intersection in any characteristic}\label{source:AllFields:s1}

Take $k$ divisible by 32, set $h=k/2$, $w=k/32$, and take $U$ of dimension $2k$. Choose 64 general subspaces $F_i$ of dimension $k+h-w$ in $U$. Consider
\[
 P\in\operatorname{Gr}(k,U),\qquad \dim(P\cap F_i)\ge h.
\]
The incidence with auxiliary $h$-planes $A_i\subset P\cap F_i$ is projective, smooth and irreducible, by choosing $P$, then the $A_i$ in $P$, then the $F_i$ containing them in Grassmann bundles. The dimension equals that of the product of the 64 Grassmannians for $F_i$. Indeed imposing $A_i\subset F_i$ costs $h(k-h+w)$ parameters for $F_i$, while $A_i$ contributes $h(k-h)$, and $64hw=k^2$.

The differential to this product is invertible at one point. Take $U=P\oplus Q$. Split $P$ into two summands of dimension $h$ and $Q$ into 32 of dimension $w$. For each pair of summands take
\[
                F_i=P_{\rm chosen}\oplus
                   \bigoplus_{\text{other }Q\text{ summands}} Q_j ,
                   \qquad A_i=P_{\rm chosen}.
\]
A tangent vector over fixed $F_i$ is a map $\phi:P\to Q$ such that $\phi(A_i)$ projects to zero on the chosen $Q$ summand, with the motions of the $A_i$ uniquely determined. This follows immediately by writing each infinitesimal subspace as a graph. These independent rectangular blocks exhaust $\phi$, giving zero kernel.

Thus the projection is dominant by étaleness at this point. The non-étale locus and the locus of larger intersections are proper closed subsets of the source. Their images have smaller dimension. Consequently the general fiber is finite, nonempty and reduced, with exact intersections. Its length is the top Schubert product $\int\sigma_{(w^h)}^{64}$, by the Grassmannian Chow ring and proper transverse intersection. Equivalently, in the rank-exact charts each $A_i$ is uniquely determined as the kernel and the incidence imposes the ordinary Schubert minors. The Chow ring Schubert rule over any field gives the same integer as in characteristic zero, independent of its residue in $K$. See Fulton~\cite{Fulton1998} for Grassmannian Schubert calculus. The \hyperref[source:SchubertLines]{dimension count by Schur polynomials} is a calculation of this integer and gives $B=\exp(\Omega(k^2))$ points.

Choose a general subspace $F$ of dimension $k+1$. The lines $P\cap F$ are distinct for the finitely many solutions. Indeed each intersection has dimension one, and $F$ misses every $P\cap P'$ for distinct solutions since those intersections have dimension at most $k-1$. Write $p_P$ for a nonzero representative of each line. For general forms $H,L$ the ratios
\[
                         \beta_P=H(p_P)/L(p_P)
\]
are defined, distinct, nonzero and have \textbf{nonzero sum}. The last assertion follows by varying $L$ for fixed general $H$. Each denominator defines its own hyperplane, and only its summand has a pole along that hyperplane.

\subsubsection{Transport through the alternating array}\label{source:AllFields:s2}

Use these subspaces for the 64 sources and the line source of the Schubert pencil, replacing the last scalar equation by $H(p)-tL(p)=0$. Choose graph complements simultaneously for the finite set of solutions.

\hyperref[source:SecLinear]{Commutator compression} already works in every characteristic. In the \hyperref[source:SecQuadratic]{dimension recovery argument} the commutator of the two new units is diagonal with entries $1,-1$ and remains invertible in characteristic two. The only label divisions are by nonzero differences. The square identity for monic characteristic polynomials implies equality over the field also in characteristic two, by injectivity of Frobenius. On schemes the argument of Section~\ref{source:SecQuiverGenerators:s2} splits the summands first. Characteristic polynomials there have constant coefficients on each rank stratum, and their integer root multiplicities recover the ranks by unique factorization, without taking a square root in a nonreduced ring. The cactus argument uses only multiplication operators and works unchanged.

The resulting pencil meets both loci exactly at the $B$ scalars. Taking $k=\Theta(r)$ as there proves the degree lower bounds. The parametrization and projection proof of the upper bound for border rank works in every characteristic. In the source Bézout argument each point of a general section in the image need only have one preimage after the extra cuts, so inseparability does not affect the estimate. A fixed larger number of slices is accommodated by zero padding and projection.

\subsubsection{Weighting the Hamiltonian cycle extraction}\label{source:AllFields:s3}

Use $n=\lfloor k^{1/6}\rfloor$ and the complete directed Hamiltonian-cycle branching program of Section~\ref{source:SecProduct:s5}, together with the local specialization of Section~\ref{source:SecProduct:s6}. Let $b$ range over its bit assignments, including all verifier wires. A valid tour has one accepting assignment. Denote the resulting degree-$n$ polynomial for an assignment by $g_b(Z)$, where it is zero for a rejected assignment. For fresh variables $z_j$ put
\[
                  f_b=g_b(Z)+\sum_j z_j b_j.
\]

This has weight $n$ with weight $n$ on tags and one on $Z$. Use the same line replication as in \hyperref[source:SecQuiverGenerators]{the quiver proof}. In characteristic two use the swap-fixed subspace of $V\otimes V$ in place of the symmetric power inclusion. In a frame starting with $\ell$ its intersection with $\ell\otimes V$ is exactly $\ell\otimes\ell$, and the individual coordinate functions there give every quadratic monomial. No division by two occurs. The cost remains $O(n^4\log^2 n)=O(k)$.

Combine the lines $(1,\beta)$ and $(1,f_b)$ by projecting a line in three coordinates to pairs $(1,2)$ and $(2,3)$ respectively. As $\beta\ne0$, the first coordinate cannot vanish and the line is forced to be $(1,\beta,\beta f_b)$. The final replicated tests now give
\[
                        T=\beta X+\beta f_bY.
\]
As in the quiver proof all branches map into the border rank locus, and the product of their entry ideals is in the pulled-back ideal locally at zero for both varieties. On $T=tv,X=xv,Y=yv$ their scalar factors are distinct, by the tags and $\beta\ne0$. This gives the same quotient of dimension $\binom{D+k^2-1}{k^2-1}$ with $D=B$ times the number of bit assignments, by setting $X,Y,Z,z$ to zero.

For any polynomial generator with nonzero image in this quotient choose $v$ where its initial form is nonzero. Scaling with weights $n+1$ on $t,x$, one on $y$, and the preceding weights on the program parameters recovers
\[
                          \prod_{\beta,b}(t-\beta x-\beta f_b y)
\]
up to a nonzero scalar, as in \hyperref[source:HardGenerators]{the extraction argument}. Set $t=1,x=0,y=1,z=0$, replace $Z$ by $\rho Z$, subtract the result from one and divide by $\rho^n$. The limit is
\[
                           \left(\sum_\beta\beta\right)\mathrm{HC}_n(Z).
\]
The scalar is nonzero by construction. Both limits are algebraic specializations with polynomial overhead in $r$, so the degree-component circuit lower bound applies. This proves the assertions in all characteristics.

\section{Alternating arrays and invariant-subspace compression}
\label{sec:04}

\noindent A border-rank limit initially gives only an invariant plane, without a prescribed dimension at each vertex of a quiver. The first construction below recovers dimensions using a characteristic-polynomial identity. The second retains the scheme structure of the finite incidence and its local equations. The distinction is essential: pointwise recovery proves separator degree, whereas the local-generator and circuit-section theorems require ideal equality.

\subsection{Sharp quadratic exponent for the degrees of equations of three-factor Segre secants}
\label{source:SecQuadratic}

Work over $\mathbb C$. Let $V_r$ denote the affine cone of tensors of border rank at most $r$.

\textbf{Theorem.} There is an absolute constant $m$ such that for every sufficiently large $r$, some affine line of tensors of format $m\times r\times r$ meets $V_r$ in a finite set of $\exp(\Omega(r^2))$ distinct points. Thus at \textbf{every} other point of the line every separating equation has degree at least $\exp(\Omega(r^2))$. This holds also for format $r\times r\times r$.

The quadratic exponent is best possible up to constants. Indeed $V_r$ in cubic format is the closure of the image of a polynomial map of degree three from an affine space of dimension $3r^2$, by the definition of border rank. Its degree is at most $3^{3r^2}$. To see this, pull back a general complementary linear section, which meets the dense open part of the image in $\deg V_r$ distinct points with fibers of the generic dimension. Cut these fibers by as many general affine hyperplanes in the source as their common dimension to get a nonempty finite intersection for every fiber. Bézout gives the bound. A line not contained in the variety has at most this many points of intersection, even if special. Indeed successive hyperplanes through the line can be chosen to cut every positive-dimensional component properly, since none is contained in the line. There are also separating equations of degree at most $\deg V_r$ at any point outside $V_r$, by general linear projection to a hypersurface. Explicitly, if the projectivized variety has dimension $b$, a general codimension-$(b+1)$ subspace through the point misses it. Project from a hyperplane of that subspace avoiding the point. The projection on the variety is finite because its center is disjoint, its image misses the projected point, and the image hypersurface has degree at most the original degree. Pull back its equation.

We use the \hyperref[source:SecLinear]{compression and graph construction} and the \hyperref[source:SchubertLines]{Schubert count with 64 flags}. The extra ingredient is a way to recover \textbf{each prescribed dimension in a limit}. Preserving only the total dimension of an invariant subspace would allow spurious solutions to the Schubert conditions.

\subsubsection{A characteristic polynomial identity for limits}\label{source:SecQuadratic:s1}

Recall the notation of the graph criterion in Section~\ref{source:SecLinear:s2}. We have two copies $X,Y$ of $K$, a main space $H=X\oplus Y$, matrices
\[
 D=\begin{pmatrix}d_0&0\\0&a\end{pmatrix},
 \qquad T_0=\begin{pmatrix}0&I\\0&0\end{pmatrix},
\]
and a distinguished operator $N_J$ with lower left block $a-d_0$. Write $M_j=C_{j1}$ and $N_j=C_{j2}$ on $H$. Double all the spaces and data by tensoring with the identity on $\mathbb C^2$, doubling the realization dimension as well. Add two auxiliary operators with $e_i=h_i=I_K\otimes B_i$, $f_i=0$ where $B_i$ are the two off-diagonal matrix units of size two. These commute with the label operator $a$ in the sense required there. In formulas below the doubled symbols denote the enlarged spaces and maps until we explicitly remove the doubling.

\textbf{Claim.} If the constructed array is in the closure of realizations, the plane $W$ in the graph criterion may be chosen $D$-invariant, with
\[
                  \chi_{D|W}=\chi_a .
\]
Here $\chi$ denotes a characteristic polynomial. Moreover $W$ is a doubled plane. After removing the doubling the same equality holds for the original data.

\textbf{Proof.} As in the graph criterion, work on the open chart normalized by $C_{21}$. First consider exact realizations. Restrict the maps $Q_i$ to $H$ and project the $P_i$ to $H$, so all formulas refer to the main blocks. Now $W=\operatorname{im}P_2$, $Q_2P_2=0$, $Q_1P_2=I$ and
\[
                P_2Q_1-P_1Q_2=I_H.
\]
We do not initially assume any special block forms for $M_i,N_i$ in the approximating arrays.

Define $T=P_1 P_2^{-1}$ on $W$, where $P_2$ is viewed as an isomorphism onto $W$. For $w\in W$,
\[
          P_jP_2^{-1}w=M_j w-TN_j w .
\]
Indeed $N_j w=-P_2Q_j w$. Substituting into $C_{il}w$ gives
\[
       (C_{il}+M_i N_l-M_l N_i)w=T[N_i,N_l]w.
\]
Take $i,l$ to be the two added indices. Their commutator is invertible at the target array, so work on the open set where it stays invertible. It preserves $W$ bijectively there. Thus $T$ extends regularly to all of $H$ by
\[
       T=(C_{il}+M_i N_l-M_l N_i)[N_i,N_l]^{-1}.
\]
At the target this extension is $T_0$, since $M_i=M_l=0$ and $C_{il}=T_0[N_i,N_l]$.

Apply the same construction to the transposed array, realized by $Q_i^{\mathsf T},-P_i^{\mathsf T}$. Denote its extension by $\widehat T$. At the target $\widehat T=-T_0^{\mathsf T}$ because transposition reverses the commutator. Put
\[
       S=M_J-TN_J,\qquad R'=M_J-N_J\widehat T^{\mathsf T}.
\]
For the approximating realizations $S P_2=P_J$ and $Q_2R'=Q_J$. In particular, with $B=P_2Q_2$,
\[
                        B R'=S B-N_J .
\]

Although $B$ need not stay bounded, use the isomorphism
\[
   F:W\oplus W\longrightarrow H,\quad (w,v)\longmapsto w-Tv,\qquad
   F^{-1}x=((I+TB)x,Bx).
\]
The inverse follows from $I+TB=P_2Q_1$ and $Q_2P_1=-I$. Write $F^{-1}R'F(w,v)=(w',v')$. The preceding identities give
\[
        v'=Sv-N_J(w-Tv),\qquad
        w'=R'(w-Tv)+Tv'.
\]
These expressions are regular in the normalized array, independent of the choice of a realization. Consequently the displayed operator preserves $W\oplus W$ and has characteristic polynomial $\chi_{R'}$ there, by closed conditions that persist at a limiting plane. Formally take the closure of the pairs of arrays and planes on this open chart and use properness of the Grassmannian. Preservation is a bundle map vanishing condition and the characteristic polynomial coefficients are regular on the preservation locus.

At the target,
\[
  S=\begin{pmatrix}d_0&-e_J\\0&d_0\end{pmatrix},\qquad
  R'=\begin{pmatrix}a&h_J\\0&a\end{pmatrix}.
\]
Thus $S+N_J T_0=R'-T_0N_J=D$ and $T_0D=R'T_0$. The regular operator becomes
\[
                     (w',v')=(Dw,Dv-N_Jw).
\]
This proves $D W\subseteq W$ and $\chi_{D|W}^2=\chi_a^2$. Monicity gives the claim. The two added matrix units generate the full two by two matrix algebra, so any common invariant plane is of the form $W_{\rm old}\otimes\mathbb C^2$ by applying the units to its vectors. Removing the doubling takes another monic square root. All incidences of the graph criterion descend. Conversely, any admissible graph before doubling gives one after doubling, including invariance under the two extra operators. $\square$

\subsubsection{Subspace incidence with prescribed dimensions}\label{source:SecQuadratic:s2}

Here is a general consequence useful beyond the Schubert example. Fix a finite directed graph and vector spaces $H_s=X_s\oplus Y_s$ at its vertices. For each arrow $s\to t$ fix a linear map $H_s\to H_t$. Seek subspaces $Z_s\subseteq H_s$ of dimensions $\dim Y_s$ carried into one another along every arrow. Optionally prescribe linear equations $L_s(\theta)Z_s=0$ with coefficients affine in a parameter $\theta$ and fixed target spaces. Put $n$ equal to the sum of the dimensions of the vertex spaces and equation target spaces.

There is an affine pencil of tensors with a constant number of slices and both matrix sizes and rank threshold $O(n)$ having the following properties. Constants depend only on the directed graph.

\begin{enumerate}
\item If one solution has every $Z_s$ a graph over $Y_s$, the tensor has border rank at most the threshold.
\item If the tensor has border rank at most the threshold, a solution exists without the graph proviso.
\end{enumerate}

Thus whenever the graphs cover at least one solution at every feasible parameter, the construction is exact.

\textbf{Proof.} Replace a loop by two arrows using a fresh copy of its vertex, with the identity for the first arrow. Matching dimensions force the copies to coincide. It suffices to treat arrows between different vertices.

For each vertex take one base copy and a separate copy for each incident arrow. Also take a space $X_0$ with no $Y$ part and a space $Y_\infty$ with no $X$ part, sized below. Denote the sum of all $X$ parts by $X$ and similarly for $Y$. Assign distinct scalar labels to the vertices and to $0,\infty$, giving all copies of a vertex the same label. The operators $d_0,a$ act by these labels on the respective $X,Y$ parts.

Make $N_J$ implement each arrow from its own source copy to its own target copy. We detail why its prescribed lower left blocks are compatible with $a-d_0$. On the source $X$ part split off a complement to the kernel of the arrow's lower left block. This complement maps isomorphically to the image, for which choose a complement in the target $Y$ part. These matched pieces all have different labels at their two ends. Pair all unused $X$ pieces, including the kernels, with fresh coordinates in $Y_\infty$. Pair all unused $Y$ pieces with fresh coordinates in $X_0$. Include in $X_0$ a separate copy of the equation target spaces and pair these coordinates with further coordinates in $Y_\infty$. Use any isomorphisms on the added pairs in $N_J$. All blocks beyond the stated arrows and added isomorphisms are zero.

Now $\dim X=\dim Y$. Identify both with a single $K$ so that $a-d_0$ gives exactly these lower left blocks. Indeed, for each matched pair with map $G$ and labels $\lambda,\mu$, use the identification from the first piece to the second given by $G/(\mu-\lambda)$. In these coordinates $a$ and $d_0$ are scalar on each piece. This completes the construction of $N_J$.

Use auxiliary operators for the projectors onto individual copies, and for the identity from the base to each copy and back, extended by zero. Their lower right blocks commute with $a$. Use one more auxiliary operator taking the base copies by $L_s(\theta)$ to their equation targets in $X_0$. Its lower right block is zero. Its varying upper blocks enter the alternating array affinely, as is seen directly in the formulas of the graph criterion. Take the maps called $L,R$ in that criterion to be the projection to $X_0$ and the inclusion of $Y_\infty$.

Apply the doubling of Section~\ref{source:SecQuadratic:s1}. At a point of the realization closure the resulting plane, after removing the doubling, splits by the projections and has zero part at $0$ and full part at $\infty$. The identity arrows make all copies of one vertex identical. The multiplicity of its label in $\chi_a$ is the number of copies times $\dim Y_s$. By Section~\ref{source:SecQuadratic:s1} the corresponding subspaces therefore have dimension $\dim Y_s$ individually. Invariance under $N_J$ gives exactly the designated arrow conditions, since any extra images in $Y_\infty$ are unrestricted. Invariance under the last operator gives the equations.

Conversely a solution by graphs gives a graph on the sum, with equal copies, zero at $0$ and the whole of $Y_\infty$ at $\infty$. Its map respects the labels and all constraints of the graph criterion. The alternating array is therefore realizable after doubling. Apply \hyperref[source:SecLinear]{the transfer} to obtain the tensor assertions. All the numbers of indices and copies are bounded in terms of the graph, and the total dimensions after enlargement are $O(n)$. $\square$

\subsubsection{The pencil}\label{source:SecQuadratic:s3}

In the \hyperref[source:SchubertLines]{64-flag Schubert lemma} take $k$ a multiple of 32, $h=k/2$ and $w=k/32$. Use a central vertex $\mathbb C[z]_{<2k}$ with desired subspace dimension $k$. For $i=1,\ldots,64$ take a vertex
\[
                          E_{k-h+w}(i)
\]
with desired dimension $h$ and an inclusion arrow to the center. Here $E_b(u)$ means the polynomials in the central space vanishing to order at least $b$ at $u$. Add a last vertex $E_{k-1}(s)$ with desired dimension one, an inclusion arrow to the center and a single linear equation
\[
                      p^{(k-1)}(s)-\theta H(p)=0
\]
on its line. Choose $s,H$ general as in that lemma.

There are precisely $N\ge\exp(\Omega(k^2))$ parameters with a solution. Indeed the central planes are the counted Schubert solutions, the intersections with the source spaces have exactly the prescribed dimensions and the additional equation separates them. Since there are finitely many solutions, one can choose a decomposition at each vertex with $\dim Y_s$ the prescribed dimension and every solution a graph. It suffices to choose $X_s$ transverse to finitely many subspaces and take any complement. Section~\ref{source:SecQuadratic:s2} gives a pencil meeting the desired secant at exactly these $N$ parameters.

The graph is fixed and $n=O(k)$. Choose the largest multiple of 32 below $c r$ with $c>0$ sufficiently small. The matrix size in the transfer can be increased until the threshold equals $r$, by the arbitrary padding in that transfer, since the threshold is the matrix size plus the realization dimension. Zero-pad the remaining matrix coordinates to $r$ and, for cubic format, the slice coordinates to $r$. Inclusions and projections preserve the claimed equivalence. The line is nonconstant since the intersection is finite and nonempty. Restricting a separating polynomial to it gives at least $N$ distinct roots and a nonzero polynomial. This proves the theorem. $\square$

\subsection{At least \texorpdfstring{$\exp(\Omega(r^4))$}{exp(Omega(r to the power 4))} independent hard local equations for a Segre secant}
\label{source:SecQuiverGenerators}

Work over $\mathbb C$. For every sufficiently large $r$, in format $r\times r\times r$ even the \textbf{local} defining ideal of border rank at most $r$ at a certain point requires at least
\[
                         \exp(\Omega(r^4))
\]
generators. In every polynomial generating family at this point at least this many linearly independent equations each have degree at least $\exp(\Omega(r^2))$. Using the circuit theorem specified in \hyperref[source:Transfer]{the transfer argument}, each of these same equations has border arithmetic circuit size at least
\[
               \exp\!\left(\Omega\!\left(\frac{\log^2 r}{(\log\log r)^2}\right)\right).
\]
The generator and degree assertions are independent of the circuit theorem. This result also holds in format $m\times r\times r$ for an absolute constant $m$, and for border cactus rank in both formats.

\subsubsection{Extension to cactus rank}\label{source:SecQuiverGenerators:s1}

The necessity in \hyperref[source:SecLinear]{the compression proof} holds for the reduced closure of spans of schemes of length at most $r=N+h$ on the Segre. Indeed let a tensor lie in such a span, where the first slice projected to the prescribed $N\times N$ block is invertible. Let $A$ be the coordinate algebra of the scheme, of dimension $\ell\le r$. Trivialize each of the three coordinate line bundles by a section nonvanishing at every support point. Thus entries are values of a single linear functional $\lambda$ on $A$ applied to products $a_i b_j c_k$ of the restricted coordinates in the three slots. Such a functional exists since the tensor annihilates every linear form in Segre coordinates vanishing on the scheme, hence factors through the image of restriction. Projection of the matrix sides simply selects the required lists of $b_j,c_k$.

By a general small change of the first slice, assume its coordinate $a_0$ a unit in $A$ and its projected matrix still invertible. This is achieved by linear combinations of the original slices, even when the number of slices is to be reduced subsequently. Let $Y$ have columns $c_k$ in $A$, let $X_0$ have rows $v\mapsto\lambda(a_0 b_j v)$, and let $\Lambda_i$ be multiplication by $a_i/a_0$. After normalizing by the inverse of the first projected slice the remaining projected slices are
\[
             X\Lambda_i Y,\qquad X=(X_0 Y)^{-1}X_0,\qquad XY=I_N.
\]
The operators $\Lambda_i$ commute and $I_A-YX$ has rank $\ell-N\le h$. The commutator calculation therefore applies without change. Pass to the limit in the first slice and then to the closure. The converse construction already gives border rank at most $r$, so it also gives border cactus rank at most $r$. In particular the sharp degree lower bound of \hyperref[source:SecQuadratic]{the Schubert pencil} holds even for this larger closed locus.

\subsubsection{Transferring the scheme of solutions}\label{source:SecQuiverGenerators:s2}

Use the construction of \hyperref[source:SecQuadratic]{the prescribed dimension theorem}, with affine-linear equations depending on any number of parameters. Let $S$ be the local ring of parameter space at a designated point. Let $\mathcal Z$ denote the incidence scheme of quiver solutions over $S$. This is cut out on the product of Grassmannians by the arrow and linear test conditions, imposed as vanishing of maps from tautological subbundles to quotient bundles or to fixed target spaces.

\textbf{Claim.} If $\mathcal Z$ is finite over $S$, the ideal generated by pullbacks of equations of either variety contains
\[
                   \operatorname{Fitt}_0^S(\Gamma(\mathcal Z,\mathcal O)).
\]

\textbf{Proof.} Use the ambient tensor space near the designated tensor. Project away zero padding, retaining the matrix size $N$ of the compression construction. Normalize the first slice to the identity. From the other slices extract the negative commutators on the block from $E$ to $F$. This is a regular map to arrays on the open chart in question. For all points of either variety on this chart the extracted array lies in the closure of realizations by Section~\ref{source:SecQuiverGenerators:s1}. On our affine-linear family the extracted array is the original array exactly.

Apply the row and column operations normalizing $C_{21}$ as in that proof. They are regular when the main block is invertible. Away from the realization closure the extra corner need not vanish, which causes no difficulty. Work where both commutators used to recover $T,\widehat T$ are invertible. These open conditions hold throughout the constructed family.

Over this ambient open set introduce a Grassmannian plane $W$ of the doubled realization dimension. Impose the following closed conditions.

\begin{itemize}
\item The main operators $N_j$ preserve $W$. The extra rows of $C_{p2}$ kill it and the extra columns of $C_{2q}$ land in it.
\item The operator on $H\oplus H$ given by the regular formulas for $(w',v')$ in \hyperref[source:SecQuadratic]{the characteristic polynomial argument} preserves $W\oplus W$ and has characteristic polynomial $\chi_{R'}$ there.
\end{itemize}

By that argument the projection of this incidence contains every point of either variety on the chart. We check that on our family this incidence \textbf{is} the stated quiver solution scheme, with its full scheme structure.

The two matrix units imply $W$ is a doubled summand over any base ring. Indeed the diagonal units split it and the off-diagonal units identify the two summands. All these operations are on subbundles with locally free quotients since the projectors act on the quotients too. Likewise the individual vertex projectors split the undoubled plane, and both identity arrows identify the copies. The extra rows and columns force the prescribed end summands. The regular operator is $(Dw,Dv-N_Jw)$. Its preservation condition already follows from the vertex projectors and $N_J$. Its characteristic polynomial condition imposes exactly the prescribed dimensions. On each locus of fixed ranks the polynomial is the product of powers of constant linear factors with exponents determined by these ranks. It gives no further equations there when the ranks are correct, and rules out all other loci by distinct labels. Remaining arrow and linear test conditions on the sum of copies are precisely the original incidence conditions, since padding arrows either start at a zero subbundle or land in a full one. Loop replacements by identities also work over arbitrary bases, since an inclusion between subbundles of equal rank in the same bundle is equality, as can be checked on fibers and by Nakayama. These mutually inverse operations commute with base change.

The ambient incidence is projective and its fiber at the designated point is finite. Hence it is finite on an open neighborhood, by upper semicontinuity of fiber dimension and proper quasi-finiteness. The zeroth Fitting ideal of the resulting finite algebra as module vanishes on its support, which contains both reduced varieties there. Thus it belongs to each defining ideal locally. Finite pushforward and Fitting ideals commute with the base change to $S$, proving the claim. $\square$

\subsubsection{Constructing the branches with a fixed quiver}\label{source:SecQuiverGenerators:s3}

Take $k$ divisible by 32, $n=\lfloor k^{1/4}\rfloor$ and matrices $T,X,Y$ of size $k$ and $Z$ of size $n$ as parameters. The symbols $T,X,Y$ henceforth denote these parameters. Use the homogeneous polynomials of \hyperref[source:HardGenerators]{the hard generator argument},
\[
 G_b(Z)=(-1)^{n-|b|}\prod_{i=1}^n\sum_{j=1}^n Z_{ij}b_j,
                         \qquad b\in\{0,1\}^n .
\]
We construct a fixed quiver of total space dimension $O(k)$ with linear tests whose solution scheme is the disjoint union, over $B=\exp(\Omega(k^2))$ distinct constants $\beta$ and all bits $b$, of the graphs
\[
                           T=\beta X+G_b(Z)Y .
\]

\textbf{Constant labels.} Take the Schubert star in \hyperref[source:SecQuadratic]{the quadratic construction} without its last linear test. There are $B$ reduced solutions. Indeed the central scheme is reduced by the transversality in \hyperref[source:SchubertLines]{the Schubert lemma}. To check the incidence description scheme-theoretically, near each solution the projection of the central plane to each quotient by a flag space has a minor of the exact required rank invertible. Eliminate that block by row and column operations. Vanishing of the remaining block is precisely the determinantal condition, and the kernel is then the unique subbundle of the required incidence dimension. The extra line at $s$ is also the unique kernel by maximal rank. Thus the incidence introduces no extra scheme structure. Use the arrow
\[
                   p\longmapsto (p^{(k-1)}(s),H(p))
\]
from the extra line's ambient space into a two-dimensional vertex of desired dimension one. For general $s,H$ this forces the line $(1,\beta)$ with pairwise distinct $\beta$ by the same separation lemma.

\textbf{An elementary replication device.} To force the subspace $\ell\otimes\mathbb C^a$ in $V\otimes\mathbb C^a$ for a variable line $\ell\subset V$, prescribe dimension $a$, invariance by $I\otimes D$ and $I\otimes J$ and containment of the image of $\ell$ under $v\mapsto v\otimes e_1$. Here $D$ is diagonal with distinct entries and $J$ has every entry one. These generate the full matrix algebra by interpolation and multiplication with matrix units on the diagonal. Thus every invariant subbundle is a line tensored by the entire second factor, by the same projector argument as in Section~\ref{source:SecQuiverGenerators:s2}. Containment identifies its line with $\ell$ over arbitrary bases.

\textbf{Boolean labels and arithmetic.} Represent $G_b$ by an arithmetic branching program with $O(n^2)$ size. For each row use $n$ parallel two-step paths with weights $Z_{ij}, b_j$. Concatenate the row stages and the $n$ factors $2b_j-1$ for the sign. Use \hyperref[source:SecProduct]{the finite projective gate equations} without the output test or perturbing variables, retaining the Boolean equations. This gives $O(n^2)$ homogeneous quadrics, affine-linear in the base parameters, on a space $V$ of dimension $a=O(n^2)$. The line $\ell$ of projective coordinates has anchor $u$ nonzero and output $o/u=G_b(Z)$, with exactly one reduced relative branch per bit string by elimination in the anchor chart.

To impose all these quadrics by a fixed quiver, replicate $\ell$ in $V\otimes V$ as above. Introduce a line in $\operatorname{Sym}^2 V$ and require its image by the symmetric inclusion to lie in $\ell\otimes V$. It must be $\ell^{\otimes2}$ scheme-theoretically, since in a local frame starting with $\ell$ this intersection with symmetric tensors has that single coordinate. Impose the quadrics as one linear test on this symmetric line. The arrow $v\mapsto(u(v),o(v))$ from $V$ to a two-dimensional vertex of desired dimension one now forces $(1,G_b(Z))$. Total dimension for this part is $O(a^2)=O(k)$.

\textbf{Combining.} Add a line in $\mathbb C^3$ and take the projections to coordinate pairs $(1,2)$ and $(1,3)$ as arrows to the two label vertices just constructed. This forces the line $(1,\beta,G_b(Z))$, since its first coordinate cannot vanish. Replicate this line with second factor $\mathbb C^k$. The last linear test on the replicated subspace is the block row
\[
                               (T,-X,-Y).
\]
This yields the stated disjoint union even over nonreduced bases. There are a constant number of vertices and arrows, and all dimensions including test targets sum to $O(k)$.

\subsubsection{The local lower bounds}\label{source:SecQuiverGenerators:s4}

At $T=X=Y=Z=0$ there are finitely many quiver solutions, all reduced. Choose decompositions at every vertex making them all graphs. On each of the parameter graphs the quiver solution is therefore in the graph charts on a nonempty open set. The affine-linear tensor construction from Section~\ref{source:SecQuiverGenerators:s2} maps this open set into $V_r$, hence the entire parameter graph by irreducibility and closedness. As in \hyperref[source:SecQuadratic]{the quadratic construction} we can choose $k$ of order $r$ and pad the matrix size appropriately. The construction has polynomial evaluation cost with complex constants.

Put $D=B2^n$ and $M=k^2$. Section~\ref{source:SecQuiverGenerators:s2} and the direct sum presentation of the finite module give the local inclusion
\[
        \prod_{\beta,b}(T-\beta X-G_b(Z)Y)
                  \ \subseteq\ \Phi^*I
\]
where $\Phi$ is the affine-linear tensor family, $I$ either defining ideal, and each factor on the left is the ideal of \textbf{all} entries of the indicated matrix. This is the zeroth Fitting ideal because each summand is cyclic with exactly that presenting ideal.

For clarity, specialize to $X=Y=Z=0$. The pulled-back ideal then equals $(T)^D$. The inclusion above gives one direction. In the other, restrict any polynomial equation to $T=tv,X=xv,Y=yv$ for a constant matrix $v$ and retain $Z$ as variables. It is divisible by all distinct monic linear polynomials $t-\beta x-G_b(Z)y$ by membership on the graphs. The $G_b$ are distinct by their single-column monomials. Specialization now gives divisibility by $t^D$ for every $v$, proving the reverse inclusion. Local units do not affect the argument.

Modulo $(T)^{D+1}$ we obtain a quotient of dimension
\[
           \binom{D+M-1}{M-1}=\exp(\Omega(r^4))
\]
since $(M-1)(\log D-\log(M-1))=\Omega(k^4)$. Any polynomial generating family at the point spans this quotient and a nonzero class requires degree at least $D$.

Finally, the two hypotheses of Section~\ref{source:HardGenerators:s1} are exactly membership on every graph and the local product inclusion proved here. For every equation contributing a nonzero class one can choose $v$ with nonzero degree-$D$ coefficient on the specialized line. Consequently the same permanent extraction there applies to every such equation. Since $n$ is a positive power of $r$ up to constant factors, this gives the stated individual circuit bound on a linearly independent family of the asserted size. $\square$

\section{The five-slice construction and sharp defining degree}
\label{sec:05}

\noindent The preceding constructions use more alternating indices than the final theorem allows. The compression in this section retains only indices $1,2,J,i$. The distinguished index $J$ supplies half of the commutator identities needed for dimension recovery, so an additional auxiliary index is unnecessary. Vertex copies, arrow maps, rank tests, and a cyclic shift are packed into the blocks of one operator $N_J$; a diagonal operator $N_i$ splits the copies. The tensor then has four alternating indices plus the identity slice.

\subsection{Five slices suffice for the sharp degree exponent and scheme universality}
\label{source:SecFive}

Let $K$ be an algebraically closed field of any characteristic. In format $5\times r\times r$, let $V_r$ be the reduced locus of border rank at most $r$, and $C_r$ the reduced closure of spans of length at most $r$ schemes on the Segre.

\textbf{Theorem.}

\begin{enumerate}
\item For every sufficiently large $r$ there is an affine line meeting both $V_r$ and $C_r$ in the same finite set of $\exp(\Omega(r^2))$ points. Every polynomial separating any other point on this line from either locus requires that much degree. For $V_r$ the least set-theoretic defining degree is $\exp(\Theta(r^2))$.
\item At a common point of the two varieties, each local defining ideal requires $\exp(\Omega(r^4))$ generators. In every polynomial generating family at that point a linearly independent subfamily of this size has individual degrees at least $\exp(\Omega(r^2))$. With the arithmetic circuit input of \hyperref[source:AllFields]{the all-characteristics proof} these same equations each require border circuit size at least $\exp(\Omega((\log r)^2/(\log\log r)^2))$.
\item Let an arithmetic circuit of size $s$ compute a list $f$ of polynomials, counting the inputs, binary operations, wires and outputs, with no divisions or degree restriction. There is an affine-linear embedding $\Phi$ of the input space with
\end{enumerate}
\[
                       \Phi^*I(V_r)=\Phi^*I(C_r)=(f)
\]
for $r=O(s+1)$, or any larger $r$. The right side is the ideal generated by the list, with no radical.

The bounds use absolute constants except where the cited circuit input depends on the field. The proof compresses the subspace construction of \hyperref[source:SecQuadratic]{the quadratic degree proof} and \hyperref[source:SecCircuits]{the circuit section theorem} into just four alternating indices and one identity slice.

\subsubsection{Four indices}\label{source:SecFive:s1}

Use the notation of \hyperref[source:SecLinear]{the graph criterion}. Take only indices $1,2,J,i$ with $i$ a single auxiliary index. There are no exterior blocks. Write $H=X\oplus Y$ with two copies of the same space, and
\[
 T_0=\begin{pmatrix}0&I\\0&0\end{pmatrix},
 \quad D=\begin{pmatrix}d_0&0\\0&a\end{pmatrix},
 \quad g=a-d_0 .
\]
Choose main operators
\[
 N_J=\begin{pmatrix}E&F\\g&H' \end{pmatrix},
 \qquad N_i=\begin{pmatrix}e&0\\0&h\end{pmatrix},
 \qquad [d_0,e]=[a,h]=0 .
\]
Here $H'$ denotes a matrix. With $C_{21}=I$, $C_{j2}=N_j$, the remaining array entries are
\[
 M_J=C_{J1}=\begin{pmatrix}a&H'-E\\0&d_0\end{pmatrix},
 \quad M_i=C_{i1}=\begin{pmatrix}0&h-e\\0&0\end{pmatrix},
 \quad C_{Ji}=\begin{pmatrix}-e a&E h-eH'\\0&-d_0 h\end{pmatrix}.
\]

Let $B=[N_J,N_i]$. Direct multiplication gives both identities
\[
 \begin{aligned}
 C_{Ji}+M_J N_i-M_i N_J&=T_0 B,\\
 C_{Ji}+N_i M_J-N_J M_i&=B T_0.
 \end{aligned}
\]
Indeed the first left side has upper row $(ge-hg,[H',h])$ and zero lower row. The second has right column $([E,e],ge-hg)^{\mathsf T}$ in block notation and zero left column. Thus when $B$ is invertible, \textbf{the distinguished index itself supplies half of the commutator} used in \hyperref[source:SecQuadratic]{dimension recovery}. The regular extensions there specialize to $T_0$ and $-T_0^{\mathsf T}$, since transposition reverses the commutator.

For precision, on a normalized nearby realization put $W=\operatorname{im}P_2$. The extensions $T,\widehat T$ obtained using $J,i$ agree on the appropriate images with $P_1P_2^{-1}$ and $Q_1^{\mathsf T}(Q_2^{\mathsf T})^{-1}$. The derivation uses $C_{j2}|_W=-P_2Q_j|_W$ and applies to any pair of indices whose commutator is invertible. The same derivation of the regular operator on $W\oplus W$ now gives, on the constructed family,
\[
                (w,v)\longmapsto(Dw,Dv-N_Jw)
\]
with required characteristic polynomial $\chi_a^2$. The incidence conditions in the ambient tensor space are preservation of $W$ by the two operators $N_J,N_i$ after normalization, and preservation of $W\oplus W$ and the characteristic polynomial condition for the regular operator. As in \hyperref[source:SecQuiverGenerators]{the scheme argument}, their projection contains both reduced loci wherever the chart is defined. This description uses neither extra rows nor a doubling operation. Conversely any common invariant graph for $D,N_J,N_i$ yields the realization by the graph criterion, since $D$-invariance is $d_0 A=Aa$ for its graph matrix $A$.

\subsubsection{Packing arrows and tests into \texorpdfstring{$N_J$}{N J}}\label{source:SecFive:s2}

Use a finite directed graph with vertex spaces $X_s\oplus Y_s$ and prescribed subspace dimensions $\dim Y_s$. The arrow maps are fixed. Additional linear equations on the chosen subspaces have coefficients affine-linear in the input parameters.

Replace loops by two arrows through a new vertex with the same space and dimension, taking the first arrow to be the identity. For each vertex use a list consisting of a base copy and one separate copy per incident arrow. Ensure each list has length at least two, adding a copy if needed. Give all copies of a vertex the same scalar label on both sides, with different vertices labeled distinctly. Let $d_0,a$ act on the $X,Y$ parts respectively by these labels.

Use the matched-pair construction in Section~\ref{source:SecQuadratic:s2}. Each arrow operates between its designated source and target copies inside $N_J$. The lower left block pairs a complement of its kernel to its image. Match unused $X$ coordinates to fresh $Y_\infty$ coordinates and unused $Y$ coordinates to fresh $X_0$ coordinates by fixed isomorphisms. Include the linear test targets in $X_0$, matched with additional $Y_\infty$ coordinates. Use two new distinct labels at $0,\infty$. All matched pairs have different labels at their ends, so these blocks give exactly $g=a-d_0$ under the identifications specified in that construction. Now duplicate all the preceding spaces and arrows in parallel, giving two copies of every list entry, $X_0$ and $Y_\infty$, retaining the same labels. This duplication merely supplies two slots at each end. A vertex still has a single list, consisting of both rounds of its entries, with a cyclic order chosen once. The test maps from the base copies to the matching copies of $X_0$ are included in $N_J$. They only change $E,F$, so the array remains affine-linear.

Set $N_i$ equal to a scalar on each individual copy, all these scalars pairwise distinct, including on the end copies. This gives $[d_0,e]=[a,h]=0$. Finally add to $N_J$ a scalar $\gamma$ times the forward cyclic shift on each vertex list and each of the two end lists, using the identity on corresponding coordinates. These shifts act separately on $X$ and $Y$, so they do not change $g$.

\textbf{Invertibility throughout the family.} Split $X_0$ into the part supplying unmatched ordinary $Y$ coordinates and the part reserved for test targets. The swap of the two end copies preserves this split. Order the spaces as the supplying part, the ordinary vertices, the test targets, then $Y_\infty$. The resulting $N_J$ is block lower triangular in these four groups and all parameter dependence is strictly off the diagonal. The same holds for $[N_J,N_i]$. Its determinant is therefore independent of the parameters. Its leading coefficient in $\gamma$ is nonzero because the commutator of the cyclic shift and the diagonal operator is a weighted permutation with nonzero weights, the differences of successive scalars. Choose a fixed nonzero $\gamma$ away from the finitely many roots. This works in every characteristic.

\textbf{Exact incidence.} Over any parameter scheme, invariance under $N_i$ splits the plane into individual copy subbundles by constant spectral projectors. The block of $N_J$ from each copy to its successor in the same list is just $\gamma$ times the identity, since arrows only connect distinct labels. Thus the subbundles in that list are all equal by the cycle of inclusions. In particular $D$ preserves the sum. The regular operator condition reduces to the characteristic polynomial equality. On each rank locus this is an equality of constant polynomials. The multiplicity of a label on the left is twice the list length times its chosen rank and on the right twice the list length times the desired rank. Integer root multiplicities agree exactly, even in positive characteristic. Consequently the chosen dimensions are prescribed, including zero at $X_0$ and full dimension at $Y_\infty$. The remaining blocks of $N_J$ impose the original arrows and tests, with the parallel copies imposing the same equations. The construction and its inverse commute with base change. In particular the incidence scheme on this family is exactly the original subspace incidence scheme.

Compression has four indices, so adding the identity gives five slices. With matrix threshold $r$ as before, the cost in $r$ is linear in the sum of vertex dimensions counted with their incident copies and test target dimensions. The number of slots per vertex need not be bounded. All prescribed affine-linear tests can be recovered from the entries of $N_J=C_{J2}$, hence linearly from the tensor via the original compression blocks.

\subsubsection{Consequences}\label{source:SecFive:s3}

For the first assertion apply Section~\ref{source:SecFive:s2} to the \hyperref[source:AllFields]{64-subspace pencil in arbitrary characteristic}. This is a fixed graph of total dimension $O(k)$ with finitely many solutions before the moving test, so all of them can be made graphs by a single choice of complements. The projection condition of Section~\ref{source:SecFive:s1} excludes all other parameters for either locus, while the graph construction gives border rank membership for every solution. Choose $k=\Theta(r)$ sufficiently small and pad as in \hyperref[source:SecQuadratic]{the quadratic degree proof}. The upper bound there uses only the sum-of-simple-tensors parametrization and projection, and holds also in this format.

For the second assertion use the branches of Section~\ref{source:AllFields:s3}. Again the graph is fixed with total dimension $O(k)$. The scheme identification of Section~\ref{source:SecFive:s2} allows exactly the same finite-incidence and zeroth Fitting argument as in \hyperref[source:SecQuiverGenerators]{the local generator proof}. Membership on each parameter graph follows first on the nonempty graph chart at the origin and then everywhere by closedness. Thus both the product of ideals inclusion and the vanishing on every graph persist. The dimension count and weighted Hamiltonian cycle extraction apply unchanged. The choices of scalar labels and $\gamma$ are constants and the entries are still affine-linear in the input parameters.

For the third assertion apply Section~\ref{source:SecFive:s2} to the circuit incidence in \hyperref[source:SecCircuits]{the circuit proof}. Every vertex has dimension at most four, and the total number of vertices, arrows and tests is $O(s+1)$. Its incidence is finite, defined by precisely the output ideal. The Fitting argument gives inclusion of that ideal in both pullbacks. The explicit graphs over the quotient by this very ideal give the reverse inclusion by the Laurent ring argument in Section~\ref{source:SecCircuits:s3}. That argument works over any infinite field, since the linear combination for cancelling the first moment uses only a scalar distinct from zero and one, and the other operations use polynomial identities. Input coordinates are recovered from the tests, giving the embedding. This proves all assertions. $\square$

\section{The upper bound and what a pencil detects}\label{upper:section}

A special pencil gives a lower bound on the degree of every equation separating any one of its exterior points. For the matching upper exponent we need to construct a separator at \emph{every} exterior point of the secant cone. We give a dimension-sensitive estimate which accounts for the different orderings of a decomposition even in characteristics dividing the number of orderings.

Set $W=K^5\otimes K^r\otimes K^r$, and let $X\subset W$ be the cone of simple tensors, including zero. The degree of an affine variety is the degree of its projective closure. For a nonzero homogeneous cone it equals the degree of the projectivization. For a reduced proper closed subset $Y$ of an affine space let
\[
 d_{\rm set}(Y)=\min\{D:\ Y\text{ is cut out as a set by polynomials of degrees at most }D\}.
\]
Write $d_p(Y)$ for the least degree of an equation of $Y$ nonzero at $p\notin Y$. Then
\begin{equation}\label{upper:point}
 d_{\rm set}(Y)=\max_{p\notin Y}d_p(Y).
\end{equation}
A finite system of defining equations gives a uniform upper bound on the right. Conversely, take a basis of the space of all equations of degree at most the maximum. These equations suffice. Neither description limits the size of the basis.

\begin{theorem}\label{upper:thm}
For $r\ge 2$, put
\[
 \Delta_r=\binom{2r+2}{4}\binom{2r-2}{r-1}.
\]
Then
\begin{equation}\label{upper:chain}
 d_{\rm set}(\Bord_r)\le\deg\Bord_r\le\frac{\Delta_r^r}{r!}.
\end{equation}
In particular
\[
 \log_2 d_{\rm set}(\Bord_r)\le 2r^2+\tfrac52 r\log_2 r+O(r).
\]
The numerical estimate is independent of the field.
\end{theorem}

Two different projections enter~\eqref{upper:chain}. In the first we choose a center avoiding the variety and keeping a prescribed exterior point outside its image. In the second the map is fixed by addition of summands. Its center meets the projective variety of ordered lists. Here we count isolated points away from the center. This distinction matters if one tries to compute the degree exactly.

\subsection{Separating a prescribed point}

The geometric degree bound used below is classical in effective algebraic geometry, see Heintz~\cite{UHeintz}. We include the proof to clarify how inseparable maps enter the argument.

\begin{lemma}\label{upper:projection}
Let $Y\subsetneq K^M$ be an irreducible closed cone of positive dimension. For each $p\notin Y$ some homogeneous polynomial of degree at most $\deg Y$ vanishes on $Y$ and is nonzero at $p$.
\end{lemma}

\begin{proof}
Write $Z=\mathbb P(Y)$, $z=\dim Z$ and $q=[p]$. If $Z$ is a hypersurface its defining form suffices. Otherwise choose a projective linear space $L$ of dimension $M-z-2$ through $q$ missing $Z$. Indeed projection of $Z$ from $q$ to $\mathbb P^{M-2}$ has closed image of dimension at most $z$. A general $(M-z-3)$-plane in this target misses the image. Its inverse linear span with $q$ gives $L$.

Take a hyperplane $\Lambda$ in $L$ avoiding $q$. Linear projection from $\Lambda$ gives a morphism
\[
              \pi:Z\longrightarrow\mathbb P^{z+1}.
\]
Each fiber is a projective closed set in a linear space with one hyperplane removed. It has dimension at most zero since every positive-dimensional projective variety meets every hyperplane. Thus the projection is finite onto its image by properness and quasi-finiteness. The image $Z'$ is an irreducible hypersurface. The ambient projection takes $q$ outside $Z'$ since the fiber through $q$ lies in $L$.

To see the degree bound, let $a=[K(Z):K(Z')]$. We have $\deg Z=a\deg Z'$. Indeed, the pullback of the hyperplane bundle is $\mathcal O_Z(1)$ and the direct image of $\mathcal O_Z$ has generic rank $a$ on $Z'$. After a twist, $a$ global sections linearly independent at the generic point give an injection from a sum of line bundles with cokernel supported in smaller dimension. Only the line bundles contribute to the leading coefficient of the Hilbert polynomial. The projection formula for the finite map gives the identity. The integer $a$ includes the inseparable degree. Pulling back the defining form of $Z'$ proves the assertion.
\end{proof}

The projection depends on $p$. For example, if the cone has codimension two, a single choice of center generally returns a hypersurface containing an entire family of exterior points. The freedom to vary the center is exactly what is needed in~\eqref{upper:point}.

\subsection{Degree before adding the summands}

Consider $X^r\subset W^{\oplus r}$ with its standard grading in which each scalar coordinate of each summand has degree one. Its projectivization parametrizes lists up to one common scaling. The relative weights of the terms remain available for addition.

\begin{lemma}\label{upper:join}
The dimension of $X^r$ is $r(2r+3)$ and its degree is $\Delta_r^r$.
\end{lemma}

\begin{proof}
The projectivization of $X$ is the Segre embedding of
$\mathbb P^4\times\mathbb P^{r-1}\times\mathbb P^{r-1}$. Its degree-$u$ coordinate functions span all monomials of multidegree $(u,u,u)$ by grouping the factors of each monomial into triples. Its Hilbert function is therefore
\[
        \binom{u+4}{4}\binom{u+r-1}{r-1}^{\!2}.
\]
This polynomial has degree $2r+2$ and leading coefficient $1/(4!(r-1)!^2)$. Multiplying by $(2r+2)!$ gives $\Delta_r$.

The coordinate ring of $X^r$ is the tensor product over $K$ of the coordinate rings of the factors. Its Hilbert series for total degree is the product of their Hilbert series. Each series has pole order $2r+3$ at $1$, with leading coefficient $\Delta_r$ in powers of $(1-t)^{-1}$. Multiplication gives both assertions. These computations with dimensions take place over the rational numbers in every characteristic.
\end{proof}

\subsection{Recovering the orderings}

Addition gives a map
\[
 \alpha:X^r\longrightarrow W,\qquad
 (x_1,\ldots,x_r)\longmapsto x_1+\cdots+x_r
\]
with dense image in $\Bord_r$. We use the following special case of uniqueness of trilinear decompositions, a subject developed in particular by Kruskal~\cite{UKruskal}. Two slices suffice for the recovery here.

\begin{lemma}\label{upper:fiber}
Over a dense open subset of $\Bord_r$, each fiber of $\alpha$ consists of exactly $r!$ ordered lists of nonzero simple tensors as a set of geometric points.
\end{lemma}

\begin{proof}
Write the slices as $A_0,\ldots,A_4$. Impose the open conditions that $A_0$ is invertible and $A_1A_0^{-1}$ has $r$ distinct eigenvalues. They hold somewhere in the image, by taking the first two slices to be the identity and a diagonal matrix with distinct entries, and all remaining slices zero. Since the image is constructible and dense in an irreducible variety, its intersection with this open set contains a dense open subset of $\Bord_r$.

In any decomposition of a tensor in this subset, every first coefficient is nonzero. Otherwise $A_0$ is a sum of fewer than $r$ rank-one matrices. Absorb each first coefficient into its rank-one matrix and write that matrix as column times row. This gives
\[
    A_0=UV,\qquad A_j=U D_j V\quad(1\le j\le4),
\]
where $U,V$ are invertible and each $D_j$ is diagonal. The spectral projectors $R_i$ of $A_1A_0^{-1}$ are, up to ordering, the matrices $U E_{ii} U^{-1}$. Summand $i$ has slices
\[
                   R_i A_0,\ R_i A_1,\ldots,R_i A_4.
\]
All summands are recovered without choosing a scale for an eigenvector. They are distinct already on the first slice. Every permutation gives a different list and the recovery proves these exhaust the fiber.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{upper:thm}]
The fiber dimension theorem and Lemmas~\ref{upper:join} and~\ref{upper:fiber} give $\dim\Bord_r=r(2r+3)$. This is strictly smaller than $5r^2$ for $r\ge2$. The first inequality of~\eqref{upper:chain} follows from Lemma~\ref{upper:projection}.

Put $b=\dim\Bord_r$. Intersect $\Bord_r$ with a general affine linear space of codimension $b$. The section has $\deg\Bord_r$ distinct points, all in the open subset of Lemma~\ref{upper:fiber}. Indeed the complement of this subset and the locus at infinity in the projective closure both have dimension less than $b$. A general complementary linear space misses both. On the smooth locus a general complementary section is transverse. For a fixed smooth point, failure of complementarity of tangent directions has positive codimension among the linear spaces through that point. Varying the point in dimension $b$ still leaves a proper exceptional locus, since containment of the point already costs $b$ conditions.

Pull the $b$ linear equations back under $\alpha$. These are affine linear equations in the coordinates of $W^{\oplus r}$. Their common zeros on $X^r$ consist of exactly $r!\deg\Bord_r$ points. Their number is bounded by $\deg X^r$. To see this, intersect the projective closure successively with the homogenized hyperplanes. At each stage keep the reduced irreducible components. A component contained in the next hyperplane retains its degree. For each other component the sum of the degrees after the cut is at most its degree by hypersurface intersection. Removing repeated or contained components only decreases the sum. Each isolated affine point contributes one at the end. This allows excess components at infinity caused by cancellation among the summands.

We obtain $r!\deg\Bord_r\le\Delta_r^r$. Here $r!$ counts distinct lists, so no division by a field element occurs. Finally the central binomial coefficient estimate and Stirling's formula give
\[
 \log_2\Delta_r=2r+\tfrac72\log_2 r+O(1),\qquad
 \log_2(r!)=r\log_2 r+O(r).
\]
Substitution proves the stated estimate.
\end{proof}

\subsection{Comparing line sections and degree}

The degree of a secant variety and the degrees of equations in its ideal measure different aspects of the embedding. For background on these questions see Ciliberto and Russo~\cite{UCR} and Landsberg and Manivel~\cite{ULM}, respectively. A line meeting the variety in a finite scheme compares them without computing generators.

Let $Y$ be a proper closed reduced affine variety. For an affine line $\ell$ not contained in $Y$, identify $\ell$ with $\mathbb A^1$ and denote by $g_\ell$ the monic generator of the restriction of $I(Y)$ to $K[t]$, taking $g_\ell=1$ for an empty intersection. Then
\[
       \#(\ell\cap Y)\le\deg g_\ell\le d_{\rm set}(Y).
\]
The first quantity counts geometric points and the second is the length of the scheme-theoretic intersection. Choose a point of $\ell$ outside $Y$ and an equation separating it of degree at most $d_{\rm set}(Y)$. Its restriction is a nonzero multiple of $g_\ell$. This argument does not require set-theoretic equations to generate $I(Y)$.

\begin{corollary}\label{upper:length}
For the five-slice secant cone the maximum finite cardinality of a line section, the maximum finite length of a line section, the set-theoretic defining degree and the degree of the cone are each $2^{\Theta(r^2)}$.
\end{corollary}

\begin{proof}
The pencil constructed above gives the lower bound for the first quantity, the smallest of the four by the inequalities just proved. Theorem~\ref{upper:thm} bounds the last.
\end{proof}

The two maxima could a priori be attained on different lines. On the parabola $v=u^2$ the line $v=0$ gives a single point of length two, whereas $v=u$ gives two distinct points over every field. Counting solutions on the first line would lose a factor of two. The transversality argument for the auxiliary Schubert problem permits a lower bound by \emph{distinct} points in our setting. It does not require the pencil to be transverse to the secant cone.

\begin{remark}
With $a\ge3$ slices and $r\ge2$ the same argument gives the bound
\[
 \frac1{r!}
 \left(\frac{(a+2r-3)!}{(a-1)!(r-1)!^2}\right)^r
\]
on the degree of the border rank at most $r$ locus in format $a\times r\times r$. The two-slice recovery is unchanged and the Hilbert polynomial acquires the factor $\binom{u+a-1}{a-1}$ in place of $\binom{u+4}{4}$. For $a=2$ the two-slice recovery fills a dense open subset of the ambient space. For $a>5$ the lower bound persists by adjoining zero slices and projecting back. The argument by addition controls the secant cone. No upper bound for the cactus locus follows merely from containment of the secant cone.
\end{remark}

\section{Universal circuit incidence and affine scheme sections}
\label{sec:06}

\noindent We first build a finite scheme of subspaces whose coordinate ring is the quotient by the circuit-output ideal. Gate equations are linear tests on selected subspaces, and the construction is linear in the circuit description size. The five-slice compression then turns this finite incidence into an affine-linear tensor section. The ring calculation below is what prevents a loss of nilpotents when passing from the incidence equations to the reduced ambient tensor varieties.

\subsection{Affine sections of nine-slice secants realize arbitrary arithmetic circuits at linear cost}
\label{source:SecCircuits}

Work over $\mathbb C$. Let $f_1,\ldots,f_b$ be polynomials in variables $x_1,\ldots,x_n$ given by a division-free arithmetic circuit with binary gates and sharing. Let $s$ count inputs, gates, wires and outputs. No degree bound is imposed.

\textbf{Theorem.} There are $r=O(s+1)$ and an affine-linear embedding $\Phi$ into the space of $9\times r\times r$ tensors for which
\[
                  \Phi^* I(V_r)=\Phi^* I(C_r)=(f_1,\ldots,f_b).
\]
Here $V_r$ is the reduced border rank at most $r$ locus, $C_r$ the reduced closure of spans of length at most $r$ schemes on the Segre, and pullback means the ideal generated by the substituted equations. Any larger $r$ also works. In particular every affine scheme of finite type over $\mathbb C$ occurs, with its full scheme structure. No radical is taken on the right.

For example $s$ repeated squarings and one output test realize the ideal $(x^{2^s})$ with matrix sides linear in $s$. More generally the construction handles arbitrary shared computations and simultaneous tests without expanding the polynomials into monomials. Compare \href{https://hexagonmath.org/pdf/2612.02199v1}{Ganz's universal linear sections}. Here the point is the simultaneous combination of a constant slice count, linear cost in circuit size, arbitrary degrees, and preservation of nonreduced structure.

\subsubsection{A circuit as a family of subspaces}\label{source:SecCircuits:s1}

Use a directed graph with a vector space at each vertex and fixed linear maps on the arrows. Seek lines at the vertices carried into one another along the arrows, imposing additional linear equations on the lines with coefficients affine-linear in $x$. We work over the entire polynomial ring and require lines to be subbundles. All assertions below are compatible with arbitrary base change.

Associate to each circuit value a line of coordinates $(a,b)$ in a two-dimensional space. Inputs and constants $z$ have the test $b=za$. For a binary gate with parent lines $\ell_1,\ell_2$ add a vertex carrying a line in $\mathbb C^2\otimes\mathbb C^2$. Use four arrows, the two coordinate contractions in each direction, with targets the corresponding parent vertices. This forces the line to be $\ell_1\otimes\ell_2$. Indeed in local bases starting with these lines the mutual conditions leave just one coordinate, and a line subbundle inside it equals it.

Use one further arrow from the tensor vertex to the output line, given for multiplication and addition respectively by
\[
 (a_1a_2,b_1b_2),\qquad
 (a_1a_2,b_1a_2+a_1b_2)
\]
on simple tensors. Subtraction works with a minus sign. The first coordinate stays a local unit on line generators by induction. Thus every line is uniquely determined over the base, with normalized generator $(1,z)$ for the computed value $z$, or the corresponding tensor product generator. Finally impose $b=0$ at each output. The resulting relative incidence scheme is exactly the closed subscheme with ideal $(f_1,\ldots,f_b)$. In particular each solution lives in the chart over the first coordinate, including the first tensor product coordinate for a pair vertex. The number of vertices and arrows is $O(s+1)$, all vertex dimensions are at most four, and the total test target dimension is $O(s+1)$. Include a vertex for every input variable even if unused.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Latex,font=\small,
 v/.style={draw=blue!55!black,rounded corners,fill=blue!3,align=center,inner sep=6pt}]
\node[v] (p) at (0,0) {pair line in $K^2\otimes K^2$\\$[1:v:u:uv]$};
\node[v] (l) at (-4.65,1.9) {first parent\\$[1:u]$};
\node[v] (r) at (4.65,1.9) {second parent\\$[1:v]$};
\node[v] (s) at (0,-2) {product line\\$[1:uv]$};
\draw[->,thick] (p.west) -| node[pos=.23,below] {$1\otimes e_0^*$} (l.south);
\draw[->,thick] (p.north west) -- node[above,sloped] {$1\otimes e_1^*$} (l.east);
\draw[->,thick] (p.east) -| node[pos=.23,below] {$e_0^*\otimes 1$} (r.south);
\draw[->,thick] (p.north east) -- node[above,sloped] {$e_1^*\otimes 1$} (r.west);
\draw[->,very thick,blue!60!black] (p) -- node[right] {keep first and last coordinates} (s);
\end{tikzpicture}
\caption{The five arrows of a multiplication gate. Arrows show linear maps, so four point towards the inputs. The two contractions on the left give $(1,u)$ and $v(1,u)$. The first already spans the parent even when $v$ is nilpotent. The arrow to the output changes for an addition gate.}
\label{fig:gate}
\end{figure}

To check the directions in Figure~\ref{fig:gate}, arrange the four
coordinates of a local generator in a matrix $Q=(q_{ab})_{0\le a,b\le1}$.
The two left-hand arrows require $q_{1b}=u q_{0b}$, and the other
two require $q_{a1}=v q_{a0}$. Thus $q_{11}=uvq_{00}$ by either
route. All entries lie in the principal ideal generated by $q_{00}$.
A generator of a line summand is unimodular, so $q_{00}$ is a unit.
This check uses no division by a circuit value. In particular, taking
the same parent twice and imposing a zero output gives the equation
$u^2=0$ even over the dual numbers. With the base ring
$K[\varepsilon]/(\varepsilon^2)$ the choice $u=\varepsilon$ gives
a genuine solution with nonzero input.

\subsubsection{Eight indices for the alternating array}\label{source:SecCircuits:s2}

We refine \hyperref[source:SecQuadratic]{the prescribed dimension construction}, which uses \hyperref[source:SecLinear]{the graph criterion}. The following details keep the slice count independent of the graph and will also explain why a large system of arrows need not cost a large number of tensor slices.

At each vertex take $Y_s$ the first coordinate and $X_s$ the remaining coordinates. Take a base copy and a copy for each incident arrow. As in that construction the distinguished operator $N_J$ uses separate source and target copies to implement all arrows. Complete the unmatched pieces using $X_0,Y_\infty$ and include the linear test targets in $X_0$. Use distinct scalar labels for each vertex and the two ends, identical on all copies of a vertex. The sum of the dimensions of the resulting spaces is $O(s+1)$, since there are two incident copies per arrow and all vertex dimensions are bounded. All these operations are independent of $x$.

Use only the following indices.

\begin{itemize}
\item The two normalizing indices $1,2$ and the distinguished index $J$.
\item Two auxiliary operators acting as forward and backward shifts on each list of copies, starting with the base copy, by identity maps between successive copies and zero at the ends. They are zero on the end spaces $X_0,Y_\infty$. Their lower right blocks commute with $a$ because each list carries one label.
\item One auxiliary operator carrying the base copies to the test targets in $X_0$, zero elsewhere.
\item The two matrix-unit operators of the doubling construction.
\end{itemize}

In particular omit the indices $p,q$ and take no extra rows or columns. In the necessity argument their only role was to prescribe end conditions. The characteristic polynomial argument uses neither index and automatically imposes these conditions. Indeed $D=\operatorname{diag}(d_0,a)$ preserves the plane and the restricted characteristic polynomial must equal $\chi_a$ after removing the doubling. The label at $0$ has multiplicity zero and the one at $\infty$ has multiplicity $\dim Y_\infty$.

Here are the scheme details for these changes. Use the ambient incidence of Section~\ref{source:SecQuiverGenerators:s2}, omitting the two end conditions involving $p,q$. On the parameter family its operator on $W\oplus W$ is
\[
                          (w,v)\longmapsto (Dw,Dv-N_Jw).
\]
Consequently $D$ preserves $W$, including on nonreduced bases. Splitting by its spectral projectors, which are constant polynomials in $D$, separates all vertex lists and the two ends. The characteristic polynomial condition imposes just the prescribed ranks on these summands, as it is a constant polynomial on each fixed-rank locus. On each list the two shifts generate the full matrix algebra on the copy index. Indeed if $F$ moves forward and $B$ backward, $I-FB$ projects to the first copy and $F^i(I-FB)B^j$ gives all units with zero-based indices. Thus there is the same subbundle independently in each copy. Its rank is one because the label multiplicity is the list length, after removing the doubling. The shift and spectral projectors work on the quotient bundles as well, giving actual subbundles. The other conditions are precisely the designated arrows and linear tests.

The tensor constructed by the transfer therefore has nine slices, counting the identity, and is affine-linear in $x$. Only the single test operator varies, and its upper blocks occur linearly in the array with lower right blocks fixed. The input variables can be read from its entries in $C_{i2}$, where $i$ is the test index. Every alternating array entry can itself be read by a fixed linear map from the matrix blocks $D_j$ in the construction of \hyperref[source:SecLinear]{the compression proof}. This gives an affine embedding. The threshold $r=N+h$, where $h$ is the doubled realization dimension, is $O(s+1)$ since the number of indices is constant. Use the arbitrary padding allowed in that proof for larger $r$ and zero-pad the matrix sides to $r$.

By Section~\ref{source:SecCircuits:s1} the incidence over the parameter space is finite, with cyclic module presented by the output ideal. Its zeroth Fitting ideal is that ideal. The Fitting argument applies at every parameter, so
\[
               (f_1,\ldots,f_b)\subseteq\Phi^* I(C_r)
                                    \subseteq\Phi^* I(V_r).
\]
The second inclusion follows because the cactus locus contains the secant.

\subsubsection{Compression over arbitrary coefficient rings}\label{source:SecCircuits:s3}

To prove the other inclusion, membership on geometric points alone would lose the nilpotents. We record the requisite strengthening of sufficiency in \hyperref[source:SecLinear]{the compression proof}.

\textbf{Lemma.} Over any commutative $\mathbb C$-algebra $R$, a realization $C_{ij}=P_iQ_j-P_jQ_i$ by matrices of the specified sizes makes all equations of $V_{N+h}$ vanish in $R$ on the compressed tensor.

\textbf{Proof.} Enlarge the middle space as in that proof. The products $\beta_{ij}=D'_iB'_j$ are symmetric by the realization formula. Use the two factorizations of the block matrix $\beta$ from that proof. For the rank-one expansion over $R$, any matrix is a sum of at most the smaller of its two dimensions many outer products by using its rows or columns. All weight vectors and the first-moment cancellation constants can be chosen over $\mathbb C$.

To justify the basis change over a ring, put $U=E^{\oplus d}$ and $V=F^{\oplus d}$ for $d$ indices, extending the spaces to free modules. Write the middle module as $U\oplus V\oplus L''$ with the first two summands the reserved dummy coordinates. For the original factorization perturb in these coordinates using an indeterminate $\delta$. Over $R[\delta,\delta^{-1}]$ the maps are
\[
         B=(\delta I,0,B_0)^{\mathsf T},\qquad
         D=(0,\delta I,D_0)
\]
in block notation. The tilded factorization using the extra terms with one zero factor has this form with $\delta$ replaced by $1$, by choosing coordinate vectors for the dummy terms. These maps have a common normal form. Indeed use the change of basis
\[
       (u,v,w)\longmapsto Bu+(0,\delta^{-1}(v-D_0 w),w).
\]
It is invertible by its diagonal blocks, sends the standard inclusion to $B$, and after applying $D$ gives $\beta u+v$. This proves equivalence over the Laurent ring.

The explicit simultaneous eigenbasis in the compression proof is invertible over the further extension by $\epsilon,\epsilon^{-1}$. It is triangular with identity diagonal blocks, and the verification uses only the first-moment identity. Thus after returning by the basis change and restricting to the original matrix sides the perturbed tensor is actually a sum of $N+h$ simple tensors over this ring. Every polynomial equation of the reduced complex secant vanishes on such sums over any $\mathbb C$-algebra, since substitution of the universal sum into the equation gives a polynomial identity over $\mathbb C$.

First set $\epsilon=0$, which is valid because the perturbed entries before the eigenbasis calculation have no negative powers of $\epsilon$. The resulting tensor is the compressed one with the dummy perturbation, polynomial in $\delta$, so now set $\delta=0$. These specializations of identities are valid even over rings with zero divisors, since adjoining inverse indeterminates is injective on the polynomial ring. This proves the lemma. $\square$

Finally take $R=\mathbb C[x]/(f_1,\ldots,f_b)$. The normalized circuit lines of Section~\ref{source:SecCircuits:s1} give graph subbundles over this very ring. With the prescribed ends, copies and doubling they provide a graph map $A$ satisfying the identities of the graph criterion. The explicit block formulas there give an actual realization over $R$ because they are polynomial identities. By the lemma every pullback from $I(V_r)$ vanishes in $R$, also after zero padding. This is precisely the remaining inclusion and proves the theorem. $\square$

\section{When all the points of the pencil coincide}\label{collision:main}

There are two different ways for a line section to have large length. Its support may consist of many distinct points, or it may have very high order at a single point. In the construction above these behaviors occur in one finite flat family. In particular the quadratic exponent is attainable for the contact order at \emph{one} point, with exactly the same five slices. The apparent loss of information on specializing the last test to zero can be avoided by restricting the ambient equations before making the specialization.

\begin{theorem}\label{collision:theorem}
Over any algebraically closed field, for every sufficiently large $r$ there is a line $\ell$ in format $5\times r\times r$ with coordinate $t$ such that
\[
 I(\Bord_r)\mathcal O(\ell)
   = I(\Cact_r)\mathcal O(\ell)=(t^B), \qquad B=2^{\Theta(r^2)} .
\]
There is a second line with the same direction on which the two restricted ideals agree and have $B$ distinct simple zeros. The two lines occur in an affine plane in which the common section is a reduced union of $B$ distinct lines through a point.
\end{theorem}

Here $B$ can be taken to be the entire intersection number of the 64 Schubert conditions. We first record the algebraic argument that recovers the exponents.

\subsection{Eliminating a finite list of witnesses}

Let $R=K[u,t]$ and let $\beta_1,\ldots,\beta_B$ be distinct nonzero scalars. Consider an affine map $\Psi:\mathbb A^2\to M$ to an ambient affine space and a reduced closed subset $Y\subset M$. Suppose an open neighborhood of the image carries a projective incidence morphism $\rho:\mathcal I\to M$ (with the target restricted to this neighborhood) having the following properties.
\begin{enumerate}
 \item Its image contains $Y$ on this open set.
 \item The pullback of $\mathcal I$ to $\mathbb A^2$ is, as a scheme over the plane, the disjoint union of the $B$ graphs $t=\beta_i u$.
 \item Each of these graphs maps into $Y$.
\end{enumerate}
Then, writing $\Psi^*I(Y)$ for the ideal generated by the restrictions, we have
\begin{equation}\label{collision:product}
               \Psi^*I(Y)=\left(\prod_{i=1}^B(t-\beta_i u)\right).
\end{equation}

\begin{proof}
Every equation vanishes on every graph and hence is divisible by each of the distinct irreducibles $t-\beta_i u$. Unique factorization gives divisibility by their product. The factors need not generate pairwise comaximal ideals. In fact every graph contains the origin.

For the other inclusion fix a point of the parameter plane. The fiber of $\rho$ over its image is finite, possibly empty. Upper semicontinuity of fiber dimension and properness give a neighborhood on which $\rho$ is quasi-finite and proper, hence finite. Work over an affine open in that neighborhood, writing $A$ for its coordinate ring and $M_0$ for the finite module of functions on the incidence above it. If $A^b\to A^a\to M_0\to0$ is a presentation, the $a$-rowed minors of the first map generate $\mathrm{Fitt}_0(M_0)$. Their simultaneous zero set is the support of $M_0$, by reduction at residue fields. Thus they vanish on $Y$ there and belong to its ideal because $Y$ is reduced.

Tensor the presentation with the local ring of the parameter plane at the chosen point. This computes the functions on the base-changed incidence because $\rho$ is finite. The minors base change as well, since tensoring preserves the presentation and the determinant is polynomial in the entries. The resulting module is the localization of
\[
                     \bigoplus_{i=1}^B R/(t-\beta_i u).
\]
It has a square diagonal presentation with diagonal entries $t-\beta_i u$. Its zeroth Fitting ideal is generated by the product in~\eqref{collision:product}. This proves the other inclusion locally at every point, hence globally.
\end{proof}

The finite algebra of witnesses and the coordinate ring of the union in the plane differ at the origin. For example, for two slopes the witness fiber at $u=t=0$ has two independent constant functions, while the reduced union has just one value at its crossing. Using the zeroth Fitting ideal of the former gives an equation of the latter with exactly the required multiplicity on a transverse line.

\subsection{A two-parameter final test}

Fix transverse Schubert data and the additional $(k+1)$-space $F$ meeting the $B$ solutions $P_i$ in distinct lines. Choose $0\ne p_i\in P_i\cap F$. Fix forms $H,L$ on $F$ for which all $L(p_i)$ are nonzero and the ratios $\beta_i=H(p_i)/L(p_i)$ are distinct and nonzero. Such a choice avoids finitely many proper closed conditions. In the last line test replace $H-tL$ by
\[
                             uH-tL .
\]
The remaining arrow maps, vertex spaces, labels and choices of complements stay fixed. Both test parameters occur linearly and only in the test block. The determinant of the commutator is independent of this block. Thus the whole affine plane of tensors lies in the regular chart of the five-slice construction. The forms $H,L$ are independent since there are at least two different values. The recovery of the test entries from the array shows that the resulting map $\Psi$ is an affine embedding.

The relative incidence before the last test is the product of the plane with the $B$ reduced points. Indeed the auxiliary intersection subspaces are the unique kernels of constant-rank maps on the finite reduced Schubert fiber. The extra line is also uniquely determined on each point. On component $i$ the one remaining equation is the nonzero scalar $L(p_i)$ times $\beta_i u-t$. This describes the full scheme, including the fiber at the origin. In particular the components of the incidence remain disjoint there because their central planes differ.

The regular Grassmannian incidence in the ambient chart supplies $\rho$. It contains witnesses above both reduced loci by the necessity argument. Its pullback is exactly the incidence just computed by the recovery of the copy subbundles and their ranks. Finally, all the finitely many solutions were placed in graph charts before choosing $u,t$. On the graph $t=\beta_i u$ the corresponding solution gives border rank at most $r$ by sufficiency, and hence also membership in $\Cact_r$. Thus~\eqref{collision:product} applies to both loci with the same product.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\draw[->,gray] (-2.6,0)--(4.65,0) node[right,black] {$u$};
\draw[->,gray] (0,-2.45)--(0,2.55) node[above,black] {$t$};
\foreach \a in {-.51,-.22,.15,.46}{
 \draw[blue!65!black,thick] (-2.5,{-2.5*\a})--(4.25,{4.25*\a});
 \fill[blue!65!black] (3.25,{3.25*\a}) circle (2pt);
}
\draw[orange!80!black,very thick] (3.25,-2.23)--(3.25,2.25) node[above] {$u=1$};
\draw[orange!80!black,very thick] (0,-2.2)--(0,2.16);
\fill[blue!65!black] (0,0) circle (3pt);
\draw[->,thin] (-1.85,1.72) node[above,align=center] {one point\\of length $B$} --(-.09,.09);
\node[below,orange!80!black] (z) at (-.7,-1.9) {$u=0$};
\draw[orange!80!black] (z.east)--(0,-2.04);
\node[anchor=west,align=left] at (5.15,1.18) {$u=1$\quad $\displaystyle\prod_i(t-\beta_i)=0$};
\node[anchor=west,align=left] at (5.15,-1.17) {$u=0$\quad $t^B=0$};
\end{tikzpicture}
\caption{The two parallel sections of the test plane. Four slopes illustrate the configuration. Each branch contributes one linear factor before specialization. At $u=0$ all the factors become $t$.}
\label{collision:fig}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{collision:theorem}]
The polynomial in~\eqref{collision:product} is monic of degree $B$ in $t$. Division with remainder gives a free $K[u]$-module with basis $1,t,\ldots,t^{B-1}$ for the coordinate ring of either section. In particular the family is finite flat of degree $B$. Extending the ideal along $u\mapsto1$ yields the squarefree polynomial $\prod_i(t-\beta_i)$. Extending along $u\mapsto0$ yields $(t^B)$. The Schubert count and the linear size of the construction give the lower bound on $B$, and Theorem~\ref{upper:thm} bounds it above.
\end{proof}

\subsection{What remains visible on infinitesimal tests}

Write the special line as $T_0+tT_1$. For either of the two ambient varieties $Y$ we obtain the exact equivalence
\[
 T_0+\varepsilon T_1\in Y(K[\varepsilon]/(\varepsilon^q))
                   \quad\Longleftrightarrow\quad 1\le q\le B
 \qquad(q\in\mathbb Z_{\ge1}).
\]
Indeed the equations have image ideal $(\varepsilon^B)$ in the indicated test ring. In particular $T_1$ is a tangent direction and the same straight line passes every order test up to the displayed threshold. No assertion is made here about higher-order curved arcs with first derivative $T_1$.

There is a useful warning about witnesses in this example. After specializing $u=0$ the disjoint union of witness graphs is a union of $B$ separate copies of $\Spec K$ over $t=0$. For $2\le q\le B$ the line over $K[\varepsilon]/(\varepsilon^q)$ has no lift to that incidence. The test ring is local, so a lift would choose a single component and force $\varepsilon=0$. Thus closedness of the image supplies witnesses over geometric points while a lift over a nonreduced base requires a separate argument. In the circuit construction the normalized lines over the quotient ring are what supply such a lift.

\section{Fitting ideals and local generator complexity}
\label{sec:07}

\noindent The local ideal argument has three components. A finite relative witness scheme records all branches, a Fitting ideal transfers its product of linear branch ideals to the tensor section, and weighted specialization extracts a Hamiltonian-cycle coefficient from any nonzero direction in the resulting quotient. The external arithmetic circuit theorem is invoked only after the geometric quotient and coefficient extraction are established.

\subsection{Products over Boolean witnesses as linear sections of a Segre secant}
\label{source:SecProduct}

Let $k$ be algebraically closed, $X$ a list of indeterminates and $b=(b_1,\ldots,b_h)$ Boolean inputs. Consider an arithmetic branching program $g(X,b)$ with edge weights affine-linear in its inputs. Write $v$ for its size counting vertices, edges, variables and all terms in the edge weights. Let $R=k[X,t]$. Define
\[
             P(X,t)=\prod_{b\in\{0,1\}^h}(t-g(X,b)).
\]
Repeated factors are retained. Let $V_r$ be the reduced variety of tensors of border rank at most $r$ in $k^r\otimes k^r\otimes k^r$. Write $C_r$ for the reduced closure of spans of length-at-most-$r$ schemes on the Segre.

\textbf{Theorem.} There is an explicit affine-linear embedding $T$ from the $(X,t)$ space to the tensor space, with $r=O((v+1)^2)$, for which
\[
           T^*I(C_r)=T^*I(V_r)=(P)
\]
as ideals of $R$. The first $r-1$ slices have rank one, all $r$ slices are independent, and $t$ occurs in a single entry of the last slice. At every parameter with $P=0$ the tensor has ordinary rank $r$. Everywhere else rank, border rank and border cactus rank are $r+1$.

The distinction between an equality of ideals and a statement about sets matters here. There can be exponentially many witnesses at one point, and even a single factor can occur with exponentially high multiplicity.

The construction builds on Ganz~\cite[Sections~2--6]{GanzUnit}. We use his isolated-point extension with two different matrix factors. The additional steps are to compactify a branching program with free Boolean choices, and to use a Fitting ideal even where the length of the rank-one section jumps far above $r$. They give the product of all branches without enumerating them. See also the \hyperref[source:Transfer]{circuit transfer}.

\subsubsection{A finite relative witness scheme}\label{source:SecProduct:s1}

Temporarily adjoin independent variables $z_1,\ldots,z_h$ to $R$ and replace $g$ by $g+\sum_i z_i b_i$. The resulting functions $g_b$ of $X,z$ are pairwise distinct. Denote the new ring by $S$.

Use projective coordinates with anchor $u$, Boolean coordinates $b_i$, and one coordinate per additional gate in the computation. Variables $X,z,t$ are base parameters, not projective coordinates. Use
\[
 b_i^2=u b_i .
\]
Write the program in topological order using the unit source, additions, multiplication by affine-linear forms in the base variables, and multiplication of a computed value by a Boolean input. Indeed, split each weighted edge into the term independent of the bits and one term for each bit present. For a gate $y=L$ where $L$ is a linear combination of earlier coordinates with affine-linear coefficients impose
\[
                 u y=u L,\qquad y^2=y L.
\]
For a gate $y=p b_i$ with earlier coordinate $p$ impose
\[
                 u y=p b_i,\qquad y^2=y p .
\]
At the output coordinate $o$, use $u o=t u^2$. Insert unused gates computing each $X_j,z_i$ from copies of $u$ so the tensor will separate the base variables. Split fan-out by binary trees of unit copies, including copies of the Boolean inputs and the unit source. When a bit is copied the multiplication gate uses that copy. Use at most two inputs at a linear gate. The count of coordinates and equations is $O(v+1)$.

There are no geometric points at $u=0$, since the bits and then each gate vanish successively by their square equations. Thus $u=1$ covers the projective scheme. In this chart the gate definitions eliminate all additional coordinates, the second gate equations are consequences of the first and bit equations, and the resulting scheme is exactly
\[
                   \coprod_{b\in\{0,1\}^h}\operatorname{Spec} S/(t-g_b).
\]
Indeed the Boolean algebra is a product of copies of $S$ by the Chinese remainder theorem. In particular different choices remain disjoint inside the witness space even when their output values coincide.

\subsubsection{An affine-linear three-tensor}\label{source:SecProduct:s2}

Let $a$ be the number of projective coordinates. Use the linear space of matrices
\[
             G(M)=\operatorname{diag}\big(M,\widehat q_1(M),\ldots,\widehat q_e(M)\big)
\]
where $M$ is a symmetric $a$ by $a$ matrix, and the $q_i$ are the preceding homogeneous quadrics with each monomial replaced by its corresponding matrix entry, without factors of two. Its projective rank-one section is the scheme above. In a chart where one diagonal entry of $M$ is normalized to one, the minors make $M$ the square of the pivot column and kill each extra diagonal entry. These charts cover because $M=0$ forces the entire matrix zero and a nonzero rank-one symmetric matrix has a nonzero diagonal entry.

Let $H=G(E_{uu})$ and take as kernel basis the images under $G$ of all other symmetric coordinate matrices, denoted $D_j$, counting an off-diagonal pair as a single basis element. The $D_j$ have affine-linear entries independent of $t$. Each is supported on a bounded number of rows and columns, with positions fixed by the program. In fact any monomial other than $u^2$ involves a coordinate different from $u$, which occurs in its defining equations and at most two uses, with a possible extra output or bit equation. Thus 20 rows and 20 columns suffice.

Use the two-sided extension of Ganz~\cite[Theorem~3.1 and Section~6.3]{GanzUnit}, with $\ell=6$ and $s=a(a+1)/2-1$. Indeed $2(\ell-1)(\ell-2)\ge20$. Write each $D_j$ as the product of a matrix of its indicated columns and the transpose of the constant coordinate inclusion, padding to 20 columns. This ensures affine-linear dependence in that construction. After adding $3\ell s$ rows and columns, it supplies $2\ell^2s$ independent rank-one matrices. Their span meets the original graph in the span of the $D_j$, each $D_j$ being a fixed signed sum of its lifts. The projective rank-one section after adjoining the zero-padded $H$ is, over $S$, the disjoint union of the $2\ell^2s$ specified copies of the base and the original section. Here the extension works in families as explained in §6.3 of the cited paper. Its private auxiliary blocks are constant, and its two mixed blocks are linear functions of those blocks over $S$.

Use these matrices followed by $H$ as the
\[
                        r=2\ell^2s+1
\]
slices, padding the matrix size to $r$. We can assume $a\ge2$ by adding a dummy gate. With $e\le 2a+1$ checks, $a+e+3\ell s\le r$. The affine embedding follows because the graph matrices are recovered by fixed linear combinations, and their check entries include the base variables up to sign. In particular $t$ occurs only on the indicated diagonal of $H$. Over each graph $t=g_b$ the rank-one witness has $uu$ entry one, so it equals $H$ plus a combination of the $D_j$. Replacing $H$ by that witness gives a basis of $r$ rank-one slices after a shear.

\subsubsection{The Fitting ideal at arbitrary collisions}\label{source:SecProduct:s3}

Consider the universal projective rank-one section of the slice space on the open set where the $r$ slices are independent. Near every point of our family this section is finite over the ambient tensor space. Indeed its fiber there is finite, so choose a hyperplane in projective slice coordinates missing that fiber. The projection of the intersection with this hyperplane is closed by properness. On the complementary neighborhood the morphism is both affine and proper.

On that neighborhood let $A$ be the finite module of functions of the universal section. We have
\[
                         \operatorname{Fitt}_{r-1}(A)\subseteq I(C_r).
\]
In fact every point on $C_r$ there has fiber length at least $r$. For an actual tensor in the span of a length-at-most-$r$ Segre scheme, the matrix linear forms restricted to the scheme via the first two factors have image of dimension at least $r$. A form in their kernel annihilates every slice by multiplication by the third factor coordinates. Thus this dimension equals the length $r$, the kernel is precisely the annihilator of the slice space and the projected scheme lies in its rank-one section. Multiplying by a linear form nonvanishing on the support gives dimension at least $r$ in every higher degree of the section. These bounds on the graded quotient by the restricted minors persist by closure, since in each degree they are upper rank bounds on the matrix of multiples of the minors. In large degree the quotient dimension equals the length for a finite section. This proves the fiber bound. The indicated Fitting ideal vanishes at those points by its presentation minors, proving the inclusion since $C_r$ is reduced.

Fitting ideals commute with arbitrary base change, and formation of the section and its algebra commutes with base change here. On our family the module is
\[
                   S^{r-1}\oplus\bigoplus_b S/(t-g_b).
\]
Its $(r-1)$st Fitting ideal is exactly $(\prod_b(t-g_b))$, by the diagonal presentation. Thus locally at every closed point, hence globally, the pulled-back ideal of $C_r$ contains this product. Conversely every equation of $V_r$ vanishes after substitution on every graph $t=g_b$ by the shear in Section~\ref{source:SecProduct:s2}. Since these linear-in-$t$ factors are distinct primes, it restricts to a multiple of the product. Use $V_r\subseteq C_r$ to conclude both equalities over $S$.

Finally set $z=0$. Equality of ideals persists under substitution, even if factors coalesce. Off the zero set, border cactus rank exceeds $r$, while moving $t$ to any root changes a single entry, so ordinary rank is at most $r+1$. The slice independence proves the rank assertions on the zero set as well.

\subsubsection{A permanent specialization}\label{source:SecProduct:s4}

Take $X=(X_{ij})$ of size $n$ and
\[
                 g_b(X)=\prod_{j=1}^n(2b_j-1)
                       \prod_{i=1}^n\Big(\sum_j b_j X_{ij}\Big).
\]
This is a branching program of size $O(n^2)$ after replacing each product $b_jX_{ij}$ by a path of length two. Thus $r=O(n^4)$. All branches are homogeneous of degree $n$ in $X$. Summing over the bits gives the permanent by inclusion-exclusion on missing columns. The pulled-back generator has $t$ degree $2^n$, and the coefficient of $t^{2^n-1}$ is the negative permanent. This last identity alone does not bound the circuit size of arbitrary polynomial multiples.

\subsubsection{Linear size in the sparse permanent case and Hamiltonian cycles in all characteristics}\label{source:SecProduct:s5}

If each row has at most three permitted positions, including the restricted permanent families of OpenAI~\cite[Corollary~3.5]{OpenAIHC}, the same program has size $O(n)$ and the side length is $O(n^2)$. This gives $2^n$ degree in one coordinate and the sparse permanent as the first nonleading coefficient simultaneously.

For all characteristics one may instead obtain the directed Hamiltonian cycle polynomial on any loopless simple directed graph with $n\ge2$ and at most three incoming and three outgoing edges per vertex. Use one bit per edge and a Boolean circuit of $O(n\log n)$ gates. Require exactly one incoming and one outgoing selected edge per vertex. Give each vertex a binary position from zero to $n-1$ with vertex one at zero. Require successive positions modulo $n$ on every selected directed edge. These tests use $O(\log n)$ gates per vertex or edge by ripple increment and binary comparisons. A selected cycle must have length divisible by $n$, so successful edge sets are exactly the tours. Their position assignments are unique.

Use additional Boolean variables for gate outputs and include a test for acceptance. Every local relation in this circuit has bounded arity. Its indicator on Boolean inputs is the sum, over the permitted local patterns, of the products of the bits or their complements specifying that pattern. Multiply all these indicators together and then by
\[
               \prod_i \sum_{j: \ i\to j} X_{ij} b_{ij}.
\]
This expression has a branching program of size $O(n\log n)$, by concatenating programs for its factors. The successful witnesses are unique for each tour, and all other witnesses give zero. The tag argument permits precisely those repeated zeros. Hence the first nonleading coefficient of the product, up to sign, is the directed Hamiltonian cycle polynomial. The side length is $O(n^2\log^2 n)$ and no division, counting modulo an auxiliary prime, or extraction of roots is used.

\subsubsection{Local circuit lower bounds at every sufficiently large side length}\label{source:SecProduct:s6}

\textbf{Corollary.} Fix any characteristic, and work over an algebraically closed field of that characteristic. For every sufficiently large $r$, at an explicit point $Q_r$ of $V_r$, every polynomial family generating $I(V_r)$ in the completed local ring of the ambient space has a member of border arithmetic circuit size at least
\[
                \exp\left(c\,\frac{(\log r)^2}{(\log\log r)^2}\right)
\]
for some absolute $c>0$. The same conclusion holds independently for $I(C_r)$ at the same point. We count binary addition, subtraction and multiplication gates with scalar inputs free. Border size uses Zariski closure of circuit outputs, allowing arbitrary degrees. These assertions use the unrestricted circuit theorem of OpenAI cited in Section~\ref{source:SecProduct:s5} as an external mathematical input.

\textbf{Proof.} Use the Hamiltonian cycle specialization with the complete directed graph on $n$ vertices and no loops. The edge and position test still has polynomial size. Use a binary tree to check at least one and at most one selected incidence at each required vertex, keeping the count truncated at two. This and all position tests take $O(n^2\log n)$ gates. The construction yields side $r_0=O(n^4\log^2 n)$. Take $n=\lfloor r^{1/6}\rfloor$. For large $r$ add $r-r_0$ new diagonal rank-one slices on disjoint fresh row and column positions. This preserves the proof exactly. Each new slot contributes one reduced point to the rank-one section over the entire base, since a pivot in any one block kills the other blocks by two-rowed minors. The module in Section~\ref{source:SecProduct:s3} acquires one free summand for each such point.

Set $Q_r=T(0,0)$. All the $g_b$ are homogeneous of degree $n$ or zero. The product $P$ is homogeneous of weight $D=n2^h$ assigning weight one to $X$ and $n$ to $t$. By the proven ideal equality, if all generators pulled back to multiples $P H$ with $H(0,0)=0$, then their combinations with local series coefficients could not produce $P$. Hence one member pulls back to $P H$ with $H(0,0)=a\ne0$.

Apply the following two specializations successively to its circuit output after composition with $T$:
\[
 \frac{(PH)(sX,s^n t)}{a s^D}\longrightarrow P(X,t),\qquad
 \frac{1-P(zX,1)}{z^n}\longrightarrow \sum_b g_b(X).
\]
These are algebraic limits in all characteristics. Each coefficient is regular at the indicated zero of the scaling parameter, and the nonzero scalars are Zariski dense. For fixed circuit size the output degrees are bounded, so substitutions for nonzero scalars act by regular coefficient maps in finite-dimensional spaces. Starting with an element of a circuit closure therefore gives the same statement for the next circuit closure. Both transformations together cost polynomially many additional gates in $r$, since all powers of the scaling parameters are scalar inputs. The sum is the directed Hamiltonian cycle polynomial. Its unrestricted degree-component border bound in OpenAI~\cite[Theorem~1.1]{OpenAIHC}, gives the conclusion after reducing the constant in the exponent. This argument does not require distinct summands, division by the number of witnesses, or closure under extraction of high-degree factors.

In particular every global generating family has a hard member. This proves no such assertion for an arbitrary list with the same radical. For a single equation the proof applies when its pullback has the least possible weighted order $D$.

\subsection{From the local ideal of a slice to arithmetic circuit lower bounds}
\label{source:Transfer}

Work over $\mathbb C$. Two distinctions are important. Membership hardness by itself does not force large arithmetic circuits for a separating equation. And even an exponential degree leaves open the possibility of a short repeated-squaring circuit. The argument here recovers coefficients of the permanent from equations of unrestricted degree by using how a family of branches meets at one point.

\subsubsection{A local transfer theorem}\label{source:Transfer:s1}

Let $V\subseteq\mathbb A^M$ be a reduced closed set, $I=I(V)$ its vanishing ideal, and $\Phi$ a polynomial map into $\mathbb A^M$ with input variables $X=(X_{ij})_{1\le i,j\le n}$, optionally further variables $Y$, and one variable $t$. Let $g_b(X,Y)$ be a finite list of distinct polynomials, indexed by $b\in B$, each weighted homogeneous of the same positive weight $d$ for positive integer weights on the input variables other than $t$. Zero is allowed. Give $t$ weight $d$. Write
\[
                   P=\prod_{b\in B}(t-g_b),\qquad D=d|B|.
\]

Assume the following.

\begin{enumerate}
\item The image of each graph $t=g_b$ lies in $V$.
\item In the formal power series ring at the input origin, $P$ belongs to the ideal generated by all pullbacks of elements of $I$.
\item After specializing $Y$ to constants, the degree-$n$ homogeneous part in $X$ of $\sum_b g_b$ is a nonzero scalar multiple of $\operatorname{per}_n(X)$.
\end{enumerate}

\textbf{Theorem.} Let $C$ be the number of binary arithmetic gates needed to compute all entries of $\Phi$ together, and $v=n^2+\dim Y+1$. For any family generating $I$ locally at $\Phi(0)$, one of its members $F$ satisfies
\[
             \underline L(F)+C+O(v+1)\ \ge\
             \underline L^{[n]}(\operatorname{per}_n).
\]
Here $\underline L$ permits coefficientwise limits of polynomials computed by circuits of the indicated size, and $\underline L^{[n]}$ requires convergence only in degree $n$. Binary addition, subtraction and multiplication count, with arbitrary scalar inputs. The conclusion is for polynomial generators, even if generation is required only after localization or completion. The same bound holds individually for every $F\in I$ whose pullback has weighted order exactly $D$.

By OpenAI~\cite[Theorem~1.1]{OpenAIHC}, November 24, 2026, the right side is at least
\[
                \exp\left(c\,\frac{(\log n)^2}{(\log\log n)^2}\right)
\]
for some $c>0$ and all sufficiently large $n$. We use this arithmetic theorem as an external input. No Boolean complexity separation is needed. For families with $C,v$ polynomial in $n$ this gives the same form of bound with a smaller constant. One can replace $n$ in the displayed lower bound by a growing ambient parameter at most polynomial in $n$, with a further adjustment of the constant.

\textbf{Proof.} Every pullback is divisible by every monic linear polynomial $t-g_b$, by polynomial division and the graph condition. The distinct factors are relatively prime in the unique factorization sense, so their product divides the pullback. In view of assumption 2 the completed pullback ideal is exactly $(P)$.

Write $\Phi^*F=P H_F$. In a generating family some $H_F(0)$ must be nonzero. Otherwise every combination over the power series ring would lie in $P$ times the maximal ideal. For this member, or for any other member with the same order, let $a=H_F(0)$. Scaling each input of weight $w$ by $\epsilon^w$ and multiplying the output by $a^{-1}\epsilon^{-D}$ gives $P$ in the coefficientwise limit as $\epsilon\to0$. This costs at most one multiplication per input plus one at the output, in addition to computing $\Phi$ and $F$.

Now set $t=1$, scale each remaining variable of weight $w$ by $\rho^w$ and take the limit
\[
             \lim_{\rho\to0}\rho^{-d}
                 \left(1-\prod_b(1-\rho^d g_b)\right)=\sum_b g_b .
\]
Specialize the extra inputs and rescale the result as in assumption 3. This proves the bound. All large powers of the scaling parameters are scalar constants. There is no extraction of an exponential-order coefficient by interpolation. For each fixed instance and circuit budget the degrees of outputs are bounded by a finite number, so these iterated coefficient limits lie in the same closed circuit class by taking the limits in order. Equivalently, take a diagonal approximating sequence. The argument uses no polynomial degree hypothesis on the circuits.

\textbf{Degree separately.} If the map is affine in $t$, every equation nonzero at a point of the image has degree at least $|B|$ provided its restriction to the corresponding $t$-line is nonzero and the $|B|$ values there are distinct. In fact divisibility in the polynomial ring already forces $t$-degree at least $|B|$ for every nonzero pullback even when some specialized values coincide. This degree argument requires only assumption 1. It applies to equations defining $V$ just as a set. The circuit conclusion uses ideal generation or the order hypothesis.

\subsubsection{How to obtain the local product}\label{source:Transfer:s2}

The following tests for assumption 2 are useful when the input point $a_0=\Phi(0)$ is singular in $V$.

\textbf{Analytic test.} Let $R$ be the ring of holomorphic germs in the ambient space at $a_0$. Suppose one produces a germ $L$ vanishing on $V$ near $a_0$ such that $\Phi^*L$ is $P$ times a unit. Then assumption 2 holds.

Indeed the ideal of the reduced complex variety generates the ideal of its analytic germ. To recall the justification, the completion of the algebraic local ring of $V$ is reduced by excellence of finite type complex algebras. The analytic local ring obtained by quotienting $R$ by $IR$ has the same completion, so embeds into a reduced ring by the Krull intersection theorem. Thus $IR$ is radical, and the local analytic Nullstellensatz gives $L\in IR$. Taking Taylor series and pulling back proves the assertion. This also works for several germs generating the required product together after pullback.

One way to obtain $L$ is to use a closed incidence with projective auxiliary variables. If at $a_0$ there are finitely many solutions, near each of which some of the equations determine the variables by the implicit function theorem, evaluate a remaining equation on that local solution. Compactness keeps all nearby solutions in the chosen charts. If points of $V$ in a dense subset have solutions and the residual functions restrict to the individual $t-g_b$ times units, once per branch, their product works. Multiplicity matters here. Two copies of the same branch can be discarded only when the retained tests still cover the nearby dense subset.

\textbf{Finite-module test.} Suppose a finite module over the ambient analytic local ring has fiber dimension at least $s+1$ on a dense subset of $V$ near $a_0$. Suppose its pullback to the power series ring $A$ at the input origin is
\[
                       A^s\oplus\bigoplus_b A/(t-g_b).
\]
Then the $s$th Fitting ideal vanishes on $V$ as germs, by the rank test in any finite presentation. It pulls back to $(P)$ by base change and the diagonal presentation of the displayed module. Apply the preceding argument. Over an algebraic neighborhood one may work with the ordinary local Nullstellensatz instead.

\subsubsection{A common branch family}\label{source:Transfer:s3}

For $n\ge1$ index by subsets $S$ of $[n]$ and set
\[
        g_S=(-1)^{n-|S|}\prod_{i=1}^n\sum_{j\in S}X_{ij}.
\]
The terms are distinct, since a column in one subset but not another supplies a monomial using just that column. Their sum is the permanent by inclusion-exclusion on the missing columns of a function $[n]\to[n]$, also known as Ryser's identity. Thus the transfer applies with all $X$-weights one and $d=n$.

The method also transfers other explicit circuit bounds whenever one has an appropriate branch sum. For algebraic arguments over other fields use algebraic Zariski closure in the circuit model, replacing scaling limits by specialization of polynomial families after cancellation. For nonzero characteristic the permanent input requires characteristic different from two. No analytic criterion is needed when the ideal identity is proved directly over the field.

\textbf{Algebraic variant.} More precisely, over any algebraically closed field, one may replace assumption 1 by $\Phi^*I\subseteq(P)$ and drop distinctness, provided assumption 2 still holds. One may also replace the permanent in assumption 3 and the conclusion by the directed Hamiltonian cycle polynomial. The proof in Section~\ref{source:Transfer:s1} uses only the resulting ideal equality and the two scalings. Each scaling yields a regular polynomial family at zero after cancellation, with membership in the Zariski closed circuit class for nonzero scalars. The specialization at zero therefore belongs to the same class. The external Theorem 1.1 cited there gives the Hamiltonian cycle bound in every characteristic.

\subsection{Exponentially many independent equations of high circuit complexity}
\label{source:HardGenerators}

All varieties and circuits in this note are over $\mathbb C$. We combine the large spaces of minimal generators with the permanent extraction. A count of generators alone would say nothing about the complexity of any one member.

\textbf{Theorem.} Use the following parameter $s$ and exponent $a$.

\begin{center}
\begin{tabularx}{\textwidth}{@{}Xll@{}}\toprule
Variety & Parameter $s$ & $a$ \\ \midrule
Determinant orbit closure and the border determinantal locus on degree-at-most-four polynomials in $2s+1$ variables & matrix size & $5$ \\
Matrix multiplication orbit closure and full matrix algebra law closure & matrix size & $5$ \\
A fixed simple graph with a cycle at critical physical dimensions & common bond & $5$ \\
Border rank or border cactus rank at most $s$ in format $s\times s\times s$ & threshold & $5/2$ \\ \bottomrule
\end{tabularx}
\end{center}

For every sufficiently large $s$ there is a point of the variety at which \textbf{every} polynomial generating family for the local defining ideal contains at least
\[
                     \exp(\Omega(s^a))
\]
linearly independent members, each of border arithmetic circuit size at least
\[
               \exp\left(\Omega\left(\frac{\log^2 s}{(\log\log s)^2}\right)\right).
\]
Each such member also has degree at least $\exp(\Omega(s^2))$ in the first three rows or $\exp(\Omega(\sqrt{s}))$ in the last. The circuit bound uses OpenAI~\cite[Theorem~1.1]{OpenAIHC}, as specified in \hyperref[source:Transfer]{the transfer argument}. The parameter in the determinant row is the matrix size, even for the orbit in the full coefficient space.

\subsubsection{Detecting an entire quotient}\label{source:HardGenerators:s1}

Let $Z$ be an $n\times n$ matrix of variables and use the distinct homogeneous polynomials
\[
         G_b(Z)=(-1)^{n-|b|}\prod_{i=1}^n \sum_{j=1}^n Z_{ij}b_j,
                          \qquad b\in\{0,1\}^n.
\]
They are distinguished by their monomials supported in one column, and sum to the permanent by inclusion-exclusion. Let $\beta$ range over $B$ distinct scalars. Put $D=B2^n$. Use vectors $T,X,Y$ of length $M$. We need an affine-linear map $\Phi(T,X,Y,Z)$ satisfying two properties.

\begin{enumerate}
\item Every graph $T=\beta X+G_b(Z)Y$ maps into the variety.
\item At the origin the completed pullback ideal contains all products obtained by choosing, independently for every pair $(\beta,b)$, a coordinate of $T-\beta X-G_b(Z)Y$.
\end{enumerate}

All maps below have polynomially many nonconstant or nonzero entries and polynomial evaluation cost in $s$, and $n$ grows at least as a positive power of $s$.

For any equation $F$, restrict to $T=t v$, $X=xv$, $Y=yv$ for a constant vector $v$. The restriction is divisible by
\[
                    \prod_{\beta,b}(t-\beta x-yG_b(Z)),
\]
since these are distinct monic linear factors in $t$. Hence on $X=Y=Z=0$ all pulled-back equations vanish to order at least $D$ in $T$, by varying $v$. Their initial degree-$D$ terms span the full space of forms of degree $D$ by property 2. This holds for any local generating family because multipliers act by their constants on that quotient.

Whenever this degree-$D$ term is nonzero take $v$ where it is nonzero. The quotient after division by the product then has nonzero constant term. Give $t,x$ weight $n+1$ and $y,Z$ weight one. The weighted limit in \hyperref[source:Transfer]{the transfer proof} recovers the product at polynomial overhead. Set $x=0,y=1,t=1$ and replace $Z$ by $\rho Z$. Subtract the result from one, divide by $B\rho^n$ and pass to the limit. This recovers the permanent. It follows that \textbf{every} equation mapping nontrivially to the quotient has the stated lower bound. Thus even the span of all equations of smaller circuit size misses at least $\binom{D+M-1}{M-1}$ independent directions. In particular if these equations are adjoined to any other family to generate locally, the other family must supply at least that many members.

\subsubsection{Determinants}\label{source:HardGenerators:s2}

In \hyperref[source:DetGenerators]{the determinant generator construction} use the same parameter $k$, hence $B=\exp(\Omega(k^2))$ distinct $\beta$ from the Schubert intersection, and $M=k^3$. Add disjoint scalar wires from \hyperref[source:DetSections]{the arithmetic section} computing $G_b$ using $O(n^2)$ operations including Boolean sign factors $\prod_j(2b_j-1)$. Take $n=\lfloor\sqrt k\rfloor$. Do not impose the scalar output test. Keep the output line $[o_0:o_1]=[1:G_b(Z)]$.

Replace the graph label called $B$ in that construction by a space of triples $(u,v,w)$ of $k$-vectors, prescribing first-color dimension $k$, vertical second-color space $u=0$, and the corresponding dual label. Keep the test for $v=\beta u$. With the output line and a full first-color label impose the analogous vector equation
\[
                              o_0 w=o_1 u .
\]

The last trilinear test now uses $T_{ijl}u_i-X_{ijl}v_i-Y_{ijl}w_i$ in place of the old coefficient in the same sum. The unused side of these tests vanishes by the full first-color labels. The total size is $O(k)$. Before the last test the choices are exactly the pairs $(\beta,b)$ up to swap, with zero tangent kernel at fixed parameters. Indeed the two original systems are independent before the graph tests, and those tests determine the new graph uniquely also to first order. Complementarity holds. This gives property 1. The implicit solutions in the proof of the generator construction agree on the parameter space with these explicit branches. In coordinates $u$ on their graphs the omitted trilinear coefficients give all entries of the required residual. If the basis in the implicit charts is different, apply the invertible holomorphic change of basis along the section, extending its entries to the ambient space using linear parameter readout. Multiplying one residual for each oriented choice as in that proof gives property 2.

\subsubsection{Matrix multiplication and networks}\label{source:HardGenerators:s3}

Use $r=4k+1$ and the same $B,M$ estimates as in \hyperref[source:MatrixGenerators]{the matrix generator construction}. Keep the column $Q$ encoding the scalar ratio $\beta$. Introduce a separate circuit for $G_b(Z)$ as in \hyperref[source:MatrixProducts]{the projective construction}, with the same $n$ as above, sharing the identity anchors. Use the primary output column wire with normalized coordinates $(1,G_b(Z))$. Since the circuit has bounded types, its ordinary slots can all be placed in positions $3k+1,\ldots,r-1$ for large $k$. All unused positions for a node may be forced zero with \textbf{one} test. Use the positive slot followed by the list of unused positions against the prescribed positive vector followed by zeros. This keeps the size linear.

For the output column wire with coordinates $(o_0,o_1)$ reserve three more rows in positions $1,3,r$ equal respectively to
\[
                    -o_1 e_1^{\mathsf T},\quad
                     o_0 e_1^{\mathsf T},\quad
                     o_0 e_2^{\mathsf T}
\]
by the signed copy tests. This does not affect any circuit edge since its row node is zero at these slots. Replace the matrix $H$ of the generator construction by
\[
          H=\sum_{i=1}^k e_i(a e_{3i-2}+b' e_{3i-1}+c e_{3i})^{\mathsf T}
                         +a e_{k+1}e_r^{\mathsf T}.
\]
Use three projection tests grouping equal coefficients as in that construction. Give its products with $Q$ and the output wire the common projective target $E_{k+1,2}$. The resulting equations give $b'=\beta a$ and $c o_0=a o_1$, hence $a\ne0$. The products have nonzero distinguished entry. Use the $k$ array columns as before with rows in triples holding $T,-X,-Y$, and the same last unit pivot. The final residuals are exactly the required ones with $a=1$.

The linear slot tests allowing zero products are handled by the perturbations in the projective construction. Perturb the circuit coordinates and the three coefficients of $H$ to avoid zeros, maintaining all signed copies exactly. The distinguished entries in the two linking products and the final array tests have nonzero limits. Thus the forward construction still applies. Before those final array tests the fiber is reduced and indexed by $(\beta,b)$, since the additional constraints determine $H$ by linear equations with invertible pivots. The implicit solution argument of the generator construction gives property 2. For graphs apply \hyperref[source:GraphEquations]{the induced cycle retraction} to this very family.

\subsubsection{Segre secants}\label{source:HardGenerators:s4}

Use $k$ independent auxiliary bits and the subset sum $z$ in \hyperref[source:SegreGenerators]{the Segre generator construction}, giving $B=2^k$ distinct $\beta$. Keep the array side $k^2$, hence $M=k^4$. Adjoin the branching program for $G_b(Z)$ on separate bits with $n=\lfloor\sqrt k\rfloor$ and output coordinate $o$ as in \hyperref[source:SecProduct]{the finite section proof}, omitting the output check. Share the unit coordinate $u$. Use the matrix check
\[
                          A_{uu}T-A_{uz}X-A_{uo}Y .
\]
There are $O(k)$ projective coordinates and scalar checks. Only two non-anchor basis elements require unbounded column support, of size $k^2+O(1)$. Use lift parameter $k+O(1)$ for those and a sufficiently large fixed constant for all others. The total side cost remains $O(k^2)$ including isolated slices. The finite relative witness section has exactly the disjoint components indexed by $(\beta,b)$ with equations $T-\beta X-G_b(Z)Y=0$, by the same chart elimination. The rank-one basis argument gives property 1, and the block Fitting presentation gives property 2.

In each case choose $k$ as large as a sufficiently small constant times $s$ in the first three rows or $\sqrt{s}$ in the last, respecting divisibility and padding as in the respective constructions. Finally
\[
     \log\binom{D+M-1}{M-1}\ \ge\ (M-1)(\log D-\log(M-1))
\]
gives the asserted exponents.

\section{An explicit exterior tensor}
\label{sec:08}

\noindent The Schubert proof uses general flags, but a paper-level exterior witness needs a reproducible choice of input data. We first specify the fixed star incidence and its bit complexity. We then implement it through the five-slice construction and prove its separator-degree consequence. A separate hyperplane estimate controls individual equations in the sum-of-products-of-powers model, including limits and unbounded powers.

\subsection{An explicit tensor point with exponential separator cost}
\label{source:DetSegre}

\textbf{Theorem.} For all sufficiently large $r$ there is a polynomial-time constructible integral tensor in format $13\times r\times r$ with border rank greater than $r$ such that any polynomial separating it from the complex border rank at most $r$ locus satisfies
\[
                            s+L\ge 2^{\Omega(r)}
\]
if it is a coefficientwise limit of sums of $s$ products of arbitrary powers of polynomial bases of total degree $L$ in the sense of \hyperref[source:DetBorder]{the debordering theorem}. The point also requires separator degree $2^{\Omega(r)}$. The conclusions persist in cubic format by zero extension.

The proof adapts \hyperref[source:SecLinear]{the invariant-subspace pencil}, recording two linear observations of a vector from each invariant plane. We specify the point explicitly, even though the observations used in its proof can be generic.

\subsubsection{Specifying the endomorphism}\label{source:DetSegre:s1}

Use the notation and construction of Section~\ref{source:SecQuadratic:s3}, with $k=\lfloor c r\rfloor$ for a sufficiently small absolute $c>0$. In $H_1=X_1\oplus Y_1$ take the $2k$ vectors
\[
                        v_j=(1,j,\ldots,j^{2k-1})^{\mathsf T},
                     \qquad 1\le j\le 2k.
\]
Let $M v_j=jv_j$, let $U:H_1\to H_2$ interchange the coordinate blocks, and put $V=M U^{-1}$. The lower left block of $V$ is $M_{YY}$, invertible. Indeed $M$ shifts each coordinate to its predecessor and computes the last output by the coefficients expressing $z^{2k}$ modulo $\prod_{j=1}^{2k}(z-j)$. The coefficient at $z^k$ is nonzero since all roots are positive.
 The corresponding lower left block of $U$ is the identity. Give the four distinct scalar labels in the pencil the values $0,1,2,3$ in order $0,*,2,\infty$, using the star label for summand $1$. Take identity maps on the first two identifications $X_0\to Y_*$ and $X_*\to Y_\infty$ for the desired lower left blocks, with the other two given by $U,V$ as above.

The invariant $k$-planes $Z$ of $M$ are exactly the spans of $k$ eigenvectors. Projection to either coordinate block is invertible on each such plane by Vandermonde, so both $Z$ and $UZ$ have the graph properties of the pencil. Set $y_0=(1,0,\ldots,0)^{\mathsf T}\in Y_1$, and write $w_Z=(x_Z,y_0)$ for its unique lift in $Z$. In the eigenbasis this vector has support exactly the subset defining $Z$. Indeed the coordinates for a subset $J$ are the coefficients for interpolating evaluation at zero from the $k$ nodes of $J$, divided respectively by $j^k$. None vanish.

No affine line contains more than $2k$ of the $x_Z$. Lift such a line by appending $y_0$ and take eigenbasis coordinates. If the line contains at least two of the lifted vectors the union of their supports has size greater than $k$. Each point of support $k$ must therefore have a zero in some coordinate not identically zero on the line. Each of these coordinates accounts for at most one point.

\subsubsection{The section and the exterior point}\label{source:DetSegre:s2}

Keep the auxiliary map $(x,b)\mapsto(x,by_0)$ and replace the last scalar test of the pencil by
\[
                        (x,b)\longmapsto Tb-X\ell(x)-Y\ell'(x)
\]
with output in $X_0$. Here $T,X,Y$ are scalar parameters and $\ell,\ell'$ are arbitrary covectors on the $k$-space.
 The map still has lower right block zero. The alternating array and the resulting tensor depend affinely on the three parameters, since the varying $e_i,f_i$ in this one auxiliary operator occur only linearly in the array formulas, with all $h_j$ fixed. The counting argument of the pencil, unchanged through the determination of $W_*=\langle (x_Z,1)\rangle$, now gives membership exactly on the planes
\[
                       T=\ell(x_Z)X+\ell'(x_Z)Y.
\]
The point $(1,0,0)$ is outside and independent of both covectors. All required changes of basis to realize the displayed lower left blocks use invertible matrices of polynomial dimension and polynomial bit length. In detail, one may take the $X$ coordinates of the four paired blocks as the common $K$ coordinates. Identify each corresponding $Y$ block with these coordinates by the inverse of its desired lower left map times the difference of the corresponding $Y$ and $X$ labels. Then $a-d_0$ gives precisely the desired map. The coefficients of $M$ have $O(k\log k)$ bits by the product formula. The rational changes of coordinates, their inverses and the array operations have polynomial bit complexity by the determinant formula. Clear all denominators by a single nonzero scaling of the tensor family, preserving membership since the locus is a cone.

For general $\ell,\ell'$ the $\binom{2k}{k}$ pairs of slopes are distinct and no line contains more than $2k$ of them. Indeed a general linear projection preserves distinctness and the affine independence of every noncollinear triple in a finite configuration. Thus no line in the three-dimensional parameter space lies in more than $2k$ of the planes, since the projective normals are represented by these slope pairs in an affine chart.

\subsubsection{Lower bound}\label{source:DetSegre:s3}

A separating polynomial restricts to a nonzero polynomial vanishing on all these planes, so its degree is at least $\binom{2k}{k}$. For an exact sum of products of powers of cost $(s,L)$ the hyperplane lemma of \hyperref[source:DetProducts]{the determinant separator bound} gives here
\[
                      \binom{2k}{k}\le L+k L^2+2s^3L .
\]
Indeed the only change is that a curve in a pairwise intersection of different irreducible bases can be contained in up to $2k$ planes. This changes the Bézout count to at most $2k\sum_{i<j}d_i d_j\le k L^2$. The derivative and component arguments are unchanged, since they use only pairwise coprimality and degree preservation on the remaining planes. The polynomial overhead of the debordering theorem proves the stated lower bound for limits.

\subsubsection{Optimal quadratic exponent with a larger constant number of slices}\label{source:DetSegre:s4}

\textbf{Stronger theorem.} For an absolute constant $m$ and all sufficiently large $r$ there is a polynomial-time constructible integral point of format $m\times r\times r$ outside the border rank $r$ locus, at which \textbf{every} separating equation requires degree $\exp(\Omega(r^2))$ and satisfies $s+L\ge\exp(\Omega(r^2))$ even for limits as above. The result again persists in cubic format.

Use Section~\ref{source:SecQuadratic:s2}. Its affine dependence on the final linear equations permits multiple parameters. In fact the arrays depend affinely on all entries of those equations jointly, with the arrow maps fixed. We arrange for these entries to depend polynomially on auxiliary parameters $u,H$ and affinely on $T,X,Y$ for fixed $u,H$.

Start with the center $P$ and 64 sources $P_i$ in the polynomial spaces of \hyperref[source:DetExplicit]{the explicit Schubert construction}, with $k$ a positive multiple of 32. Use the 64 inclusion arrows to the center. Write $U=\mathbb C[z]_{<2k}$ and $D_u(p)=p^{(k-1)}(u)$. Add the following vertices, each of prescribed subspace dimension one.

\begin{itemize}
\item A line in $U\oplus\mathbb C^2$ with coordinates $(p,a,b)$, with projection arrow to the center given by $p$. On the line impose the equations
\end{itemize}
\[
         p^{(j)}(u)=0\quad(0\le j< k-1),\qquad
         a=D_u(p),\qquad b=H(p)
\]
where $H\in U^*$.
\begin{itemize}
\item A line in $\mathbb C^2$ receiving $(a,b)$ by projection from the preceding line.
\item A line in $\mathbb C^3$ with coordinates $(c_0,c_1,c_2)$, with two arrows to the preceding $\mathbb C^2$ given by projection onto consecutive pairs. On this line impose
\end{itemize}
\[
                     Tc_0-Xc_1-Yc_2=0 .
\]

Take $u$ outside the 64 flags. For each of the $N\ge\exp(\Omega(k^2))$ central planes, the first added line is forced since $p=0$ would imply $a=b=0$, and the intersection with the specified jet space has dimension one. On its nonzero vectors $a\ne0$ by \hyperref[source:SchubertLines]{the Schubert lemma}. Thus the second and third lines are forced to be $[1:\beta]$ and $[1:\beta:\beta^2]$ with $\beta=H(p)/D_u(p)$. For general $u,H$ these $\beta$ are all distinct. The last equation imposes exactly $T=\beta X+\beta^2Y$.

Use the transverse spaces of \hyperref[source:DetExplicit]{the explicit construction} for the $X$ parts of the center and the 64 sources in the quiver theorem. For the first new line use $\ker D_0$ on the polynomial coordinate, allowing both scalar coordinates, and for the remaining lines use the kernels of their first coordinates. Use any coordinate complements in the monomial and shifted monomial bases there. These choices are transverse for all solutions at $u=0$ before the last equation and hence also for general $u,H$, since there are only finitely many central planes. Thus the resulting parameter section contains every one of the $N$ planes for general $u,H$. At
\[
                     u=0,\quad H=0,\quad (T,X,Y)=(1,0,0)
\]
the last equation is impossible, and the necessary quiver conditions exclude this point from the secant.

All arrow maps are fixed independently of the parameters. The quiver constructions therefore use fixed matched pairs, splittings and labels. Choose successive integer labels, use rational elimination on the fixed arrow blocks to split kernels and images, and take coordinate complements to the images. The matrices have polynomial dimensions and polynomial bit sizes by the monomial and jet formulas and the determinant bounds for rational elimination. The array formulas and compression use polynomially many operations with a bounded number of matrix product and basis-change stages. Thus coefficients have polynomial bit size. As in Section~\ref{source:DetSegre:s2} clear denominators of the entire family by one integer. With the graph fixed, take $k=\Theta(r)$ small enough and pad as in the quiver theorem.

A separator at the displayed specialization restricts to a nonzero polynomial in $T,X,Y$ for general $u,H$ by polynomial dependence. The $N$ distinct plane factors give the asserted degree, and \hyperref[source:DetProducts]{the hyperplane bound} with \hyperref[source:DetBorder]{the limit argument} gives the asserted cost.

\subsection{An explicit integer point requiring large separating equations}
\label{source:DetExplicit}

Let $X_d$ be the complex determinant orbit closure from \hyperref[source:DetDegrees]{the degree theorem}.

\textbf{Theorem.} For every sufficiently large $d$ there is a deterministic polynomial-time construction of a sparse integral form outside $X_d$ at which every equation of $X_d$ of degree below $\exp(c d^2)$ vanishes, for an absolute $c>0$. This holds also for the underlying polynomial of degree at most four in $2d+1$ variables against the size-$d$ border determinantal complexity locus. The latter input can be written densely in polynomial time. In both cases the nonzero coefficients can be taken to have polynomial bit length.

The argument uses \hyperref[source:SchubertLines]{the Schubert intersection lemma}, with its row of 64 conditions. Put $k$ a positive multiple of 32, $h=k/2$, $w=k/32$, $U=\mathbb C[z]_{<2k}$ and $E_j(u)=\{p\in U: \operatorname{ord}_u p\ge j\}$. These polynomial spaces describe linear-algebra data only. The matrix variables in the determinant construction are separate.

Use the following subspaces on the first color side of the trilinear construction in Sections~\ref{source:DetDegrees:s1} and~\ref{source:DetDegrees:s3}.

\begin{itemize}
\item A $k$-plane $P$ in $U$.
\item For $1\le i\le64$, an $h$-plane $P_i$ in $U_i=E_{k-h+w}(i)$, required to be contained in $P$.
\item A line $R$ in another copy of $U$, required to be contained in $P$, with every polynomial $p\in R$ satisfying
\end{itemize}
\[
        p^{(j)}(s)=0 \quad(0\le j<k-1),\qquad
        p^{(k-1)}(s)-\theta H(p)=0.
\]
Here $s,\theta\in\mathbb C$ and $H\in U^*$ are external parameters.

Implement each inclusion in $P$ by the bilinear evaluation test with the annihilator of $P$. Use the paired labels for every prescribed dimension. On the second color side the fixed subspaces in the primal labels are as follows.

\begin{enumerate}
\item Use $E_k(0)$ at $P$.
\item Use $E_{k+w}(i)$ at $P_i$.
\item Use the kernel of $p\mapsto p^{(k-1)}(0)$ at $R$.
\end{enumerate}

On the dual labels take the corresponding annihilators of these fixed spaces. The Schubert lemma gives complementarity for the first two choices at every solution of the 64 conditions. Indeed the second fixed space has dimension $k-w$, exactly the codimension of $P_i$ in $U_i$, and its intersection with $P$ is zero. For the third choice we have complementarity at $s=0$ for every solution of the 64 conditions with $R=P\cap E_{k-1}(0)$. Since there are finitely many such $P$, the same holds for general $s$ and $R=P\cap E_{k-1}(s)$.

The construction therefore gives, for general $s,H$, exact determinants at the $N\ge \exp(\Omega(k^2))$ parameters of the Schubert lemma, by sufficiency in the degree theorem. At $s=\theta=0,H=0$ the first-color conditions alone are impossible. The border implication of the degree theorem rules out membership there. Since the trilinear coefficients are polynomial in $s,H,\theta$ and affine in $\theta$, the same holds for the constructed polynomial and its homogenization. The specialization argument of the Schubert lemma proves vanishing of all equations of degree below $N$ at this explicit outside point.

Only $O(k)$ label dimensions are used. There are 66 variable subspaces of dimension and ambient dimension at most $2k$, with dual labels. There are $O(k)$ linear and bilinear tests, each using a bounded number of fresh labels, including all tests for the fixed second-color subspaces. Order all labels and index their markers by successive positive integers. Choose the largest admissible $k$ fitting inside size $d$ and use extra pairs for the remaining capacity. This yields $k=\Omega(d)$.

For the explicit specialization use monomial bases in $U$, shifted monomial bases $(z-i)^j$ with $k-h+w\le j<2k$ in $U_i$, and dual bases throughout. All indicated subspaces fixed on the second color are coordinate subspaces. The tests use coordinate selections, inclusions with binomial expansions, derivatives up to order $k-1$, and the integer markers and their reciprocals. All entries have polynomial bit length and the construction uses only polynomially many such operations. Clearing denominators by a common scalar independent of the parameters preserves the argument, since both loci are cones and exact determinants permit row scaling. Homogenization to degree $d$ changes no coefficient. This proves the theorem.

\subsection{Exponential lower bounds for every separator written as a sum of products with powers}
\label{source:DetProducts}

A separating equation can have exponential degree yet a short presentation using powers. Here we allow arbitrary exponents over $\mathbb C$ and count the number of terms and the total degree of the \textbf{distinct} bases. We obtain simultaneous lower bounds on a single explicit point.

\textbf{Theorem.} For all sufficiently large $d$ one can construct in deterministic polynomial time a sparse integral point outside the size-$d$ determinant orbit closure $X_d$ with the following property. Suppose a polynomial in the coefficient variables vanishes on $X_d$ and is nonzero at this point. Write it as
\[
                  G=\sum_{i=1}^s a_i\prod_{j=1}^r F_j^{e_{ij}},
  \qquad a_i\in\mathbb C,\qquad e_{ij}\in\mathbb Z_{\ge0}.
\]
Put $L=\sum_j\deg F_j$. Then
\[
                    s+L\ge\exp(\Omega(d^2)).
\]
The same conclusion holds for the corresponding polynomial of degree at most four in $2d+1$ variables and the border determinantal complexity locus at size $d$.

In particular even if arbitrary powers of affine linear forms are free and shared, a sum of products of these powers requires exponentially many summands or distinct forms. Taking the $F_j$ to be the coefficient variables shows an exponential lower bound on the number of monomials, since even the full ambient coefficient count is $\exp(O(d\log d))$. These conclusions concern \textbf{every} separating equation for the chosen point, without a degree cutoff or ideal-generation assumption. Unrestricted arithmetic circuits with nested sums and products are a different model.

\subsubsection{A bound for many hyperplanes}\label{source:DetProducts:s1}

For distinct $\beta\in\mathbb C$ let
\[
                  H_\beta=\{(T,X,Y):T=\beta X+\beta^2Y\}.
\]

\textbf{Lemma.} If a nonzero polynomial of the displayed type in three variables vanishes identically on $N$ such planes, then
\[
                N\le L+L^2+2s^3 L .
\]

Discard zero terms and absorb constant bases into the coefficients. Factor the bases once into distinct irreducibles $P_j$ over $\mathbb C$, rewriting the exponents. The new degrees $d_j$ sum to at most $L$.

Except for at most $L+L^2$ parameters the restrictions $P_j|_{H_\beta}$ retain their degrees and are pairwise coprime. Indeed a degree drops only if the highest homogeneous part is divisible by the plane equation. This excludes at most $L$ values. Two different irreducibles meet in at most $d_i d_j$ curve components by Bézout, using projective closures. A common restricted factor requires a whole such curve to lie in the plane. No curve lies in three of these planes since their three normals are independent by Vandermonde. Summation excludes at most another $L^2$ values.

\paragraph{A derivative estimate for one minimal dependence}

Fix a remaining parameter. Denote the restricted bases by $p_j(X,Y)$. Take any minimally linearly dependent subset of the restricted products over $\mathbb C$, with $q$ members. None is zero. Divide out their common powers of the $p_j$, leaving products $f_1,\ldots,f_q$ with exponents $b_{ij}$ whose minimum over $i$ is zero for each $j$.

We give a polynomial Wronskian argument of the type used in generalized Mason inequalities. Use the derivation
\[
                         \delta=\partial_X+Y\partial_Y
\]
on $\mathbb C(X,Y)$. It does not raise degree on polynomials, and its constant field is $\mathbb C$. Indeed if a nonzero reduced fraction is constant for $\delta$, numerator and denominator divide their derivatives and are eigenvectors for the same eigenvalue.
 A polynomial eigenvector for eigenvalue $c$ has coefficient of $Y^j$ satisfying $a_j'=(c-j)a_j$, so only $j=c$ occurs with a constant coefficient.

The Wronskians with rows $\delta^\ell$ for $0\le\ell\le q-2$ on any $q-1$ of the products are nonzero and proportional. Proportionality follows by the minimal dependence. Nonvanishing follows by the Wronskian criterion in a differential field, which here is elementary. Divide an independent list by its first member, changing the Wronskian by a nonzero scalar in the field by the Leibniz triangular identity. The first column is then that of $1$, so one reduces to the Wronskian of the derivatives of the remaining ratios. These derivatives are independent over the constant field since a dependence would integrate to a constant combination of the ratios. Induction proves the claim.

Write $Q=(q-1)(q-2)/2$. For a given $j$ use the Wronskian omitting a column with $b_{ij}=0$. Each derivative of order $\ell$ decreases a power of $p_j$ by at most $\ell$. Thus every determinant term is divisible by $p_j$ to power at least $\max(0,\sum_i b_{ij}-Q)$. Since these bases are pairwise coprime, any one of the proportional Wronskians has degree at least
\[
                    \sum_i\deg f_i-Q L.
\]
Omitting a column of maximal degree gives the upper bound $\sum_i\deg f_i-\max_i\deg f_i$. Consequently $\max_i\deg f_i\le Q L$. In particular, for any two original exponents in this dependence,
\[
                  \sum_j d_j |e_{ij}-e_{i'j}|\le 2Q L .
\]
Here the exponents are those after irreducible factorization before restricting to the plane. Preservation of the degrees of the bases is used in this estimate.

\paragraph{Returning to all parameters}

Join indices whose displayed distance is at most $s^2 L$. This graph is independent of the parameter. At every good parameter each minimal linear dependence lies within a single component. Since all linear dependences are spanned by the minimal ones, by elimination of one coefficient at a time, the sum of terms in \textbf{each} component vanishes on every good plane on which the original polynomial vanishes.

Choose a component whose sum before restriction is nonzero. Divide out the common powers of its $P_j$. Every remaining term has degree at most $s^3 L$. Indeed the contribution of exponent $j$ after removing the minimum is at most its range times $d_j$. The sum of these weighted ranges is at most the sum of the distances on a spanning tree, by following paths from minimum to maximum separately in each coordinate. The tree has at most $s-1$ edges. The removed factors do not vanish identically on any good plane. Thus a nonzero polynomial of degree at most $s^3 L$ is divisible by every good plane equation in the list. Adding the exceptional count proves the lemma.

\subsubsection{An affine three-parameter construction}\label{source:DetProducts:s2}

Use the 64-condition instance of \hyperref[source:DetExplicit]{the explicit Schubert construction}. Keep the first $k-1$ jet conditions at $s_0$ on the extra line $R$ there, and omit its last moving test. The symbol $s_0$ denotes the evaluation point, unrelated to the number of terms above. For each of the $N\ge\exp(\Omega(k^2))$ solutions there is a unique such $R$. Define linear forms on its ambient label space by
\[
                       D(p)=p^{(k-1)}(s_0),\qquad H(p)
\]
with $H$ allowed to vary. For each solution $D$ is nonzero on its line when $s_0$ avoids the 64 flags. By \hyperref[source:SchubertLines]{the Schubert lemma} the ratios $\beta=H(p)/D(p)$ are all distinct for general $s_0,H$.

Introduce one more line with coordinates $[a:b:c]$ as a first-color subspace, using a dual label and second-color spaces given by $\{a=0\}$ and its annihilator. Impose
\[
         D(p)b-H(p)a=0,\qquad D(p)c-H(p)b=0,\qquad
                         Ta-Xb-Yc=0 .
\]
The first two are bilinear tests, each using a different singleton of the first color. The third is a linear test using two more such singletons. The line is forced to be $[1:\beta:\beta^2]$. It complements its fixed second-color partner. The last test is exactly the equation of $H_\beta$. The construction of \hyperref[source:DetDegrees]{the degree theorem} now depends polynomially on $s_0,H$ and affinely on $T,X,Y$ for fixed $s_0,H$. It still uses $O(k)$ size, so take $k=\Theta(d)$ as before.

Consider the point
\[
           s_0=0,\qquad H=0,\qquad (T,X,Y)=(1,0,0).
\]
It is outside the closure by the necessary subspace conditions since $a$ cannot vanish. The bit bounds and common integral rescaling in the explicit construction apply unchanged. For general $s_0,H$, all $N$ planes belong to the pullback of the orbit closure by the sufficient conditions, with the same conclusion in the affine version.

If $G$ separates the explicit point, its restriction is a nonzero polynomial in $T,X,Y$ for general $s_0,H$ by polynomial dependence. Affine substitution in $T,X,Y$ cannot increase the degree of any base, and every plane from the preceding paragraph is a zero plane for the restriction. The lemma therefore gives
\[
                  \exp(\Omega(d^2))\le L+L^2+2s^3 L,
\]
proving the theorem.

\subsubsection{Matrix multiplication and algebra laws}\label{source:DetProducts:s3}

For the size-$n$ matrix multiplication orbit closure and the size-$n$ matrix algebra law closure, the three-parameter section in Section~\ref{source:MatrixGenerators:s4} gives $N=\exp(\Omega(n^2))$ distinct planes of exactly the kind in the lemma, with the point $(T,X,Y)=(1,0,0)$ outside both varieties. Hence the same lower bound $s+L\ge\exp(\Omega(n^2))$ holds for every polynomial separating this point from either variety. This case uses generic rational input data.

\subsection{Limits of sums of products of powers}
\label{source:DetBorder}

We count the number of summands and the sum of degrees of the distinct polynomial bases, allowing arbitrary nonnegative integer exponents. Passing to limits costs at most a polynomial in these two parameters. In particular the exponential lower bounds on \textbf{every} separator in \hyperref[source:DetProducts]{the three-plane argument} survive approximation.

\subsubsection{Statement and conventions}\label{source:DetBorder:s1}

Take $s$ summands over $\mathbb C$,
\[
                    \sum_{i=1}^s c_i\prod_j F_j^{e_{ij}},
       \qquad \deg F_j\le d_j,\qquad \sum_j d_j=L.
\]
The scalars and bases may vary along a sequence converging coefficientwise to a polynomial $G$. We require no convergence of the bases or scalars separately. Fix the exponent table along the sequence. This includes Zariski closure for each table by constructibility of the parameterized image and Euclidean density in its closure. One can also allow a finite collection of tables, of arbitrarily large entries, by passing to a subsequence.

\textbf{Theorem.} The polynomial $G$ has an exact expression of this type with at most $s$ summands and total base degree at most
\[
                L+1+ 8s^5(L+1)^2 .
\]
The estimate is uniform in the number of variables and independent of the exponent magnitudes. The theorem charges an arbitrary degree-$b$ residual polynomial a cost of $b$. It does not give an efficient circuit to compute such a residual polynomial in many variables.

For related applications of differential equations to debordering under different size measures, see \href{https://eccc.weizmann.ac.il/report/2026/245/}{Bhat, Dutta and Shringi, TR26-245}. Our argument uses the orders of vanishing of Wronskians along \textbf{nested limiting subspaces}, recording one new order for each product added to a list.

\subsubsection{Reduction to homogeneous bases}\label{source:DetBorder:s2}

Assume $G\ne 0$. Absorb constant bases into coefficients. Introduce a homogenizing variable $z$. Homogenize each base to its assigned degree and use $z$ as one extra base, raising each term to the common degree $D=\max_i\sum_j d_j e_{ij}$ by multiplication by a power of $z$. This operation homogenizes the output to degree $D$, so preserves convergence. At the end put $z=1$. Write $M=L+1$ for the new degree budget. We include $z$ in the notation $F_j,e_{ij},d_j$ from now on.

Index the sequence by $\nu$. For each $\nu$ choose a maximal independent subset of the products
\[
                      f_{i,\nu}=\prod_j F_{j,\nu}^{e_{ij}}.
\]
Pass to a subsequence where the chosen indices are fixed, and discard other columns, absorbing their contribution into scalar coefficients. Discard unused bases. Normalize each base to norm one, again adjusting scalars. Take limits on the product of unit spheres to get nonzero homogeneous bases $F_{j,0}$. Let $p$ range over the distinct nonconstant irreducible factors of all $F_{j,0}$, up to proportionality. Put
\[
            a_{i,p}=\operatorname{ord}_p\prod_j F_{j,0}^{e_{ij}}.
\]
Thus $\sum_p a_{i,p}\deg p=D$ for every retained index, and $\sum_p\deg p\le M$.

For every subset $I$ of retained indices, take a further common subsequence so that the spans of $\{f_{i,\nu}:i\in I\}$ converge in the Grassmannian of $|I|$-dimensional subspaces of degree-$D$ forms. Denote the limit by $V_I$. These subspaces are nested for nested index sets since inclusion is closed. The homogenized output lies in $V_{\rm all}$. Individual limit products may be dependent even though $\dim V_I=|I|$.

\subsubsection{Reduction to one variable}\label{source:DetBorder:s3}

Fix a basis of each $V_I$. Substitute a general polynomial curve $\gamma(t)$ of degree at most $s$ in the full space of variables including $z$. We use three properties.

\begin{enumerate}
\item Restriction is injective on $V_{\rm all}$. Indeed at most $s$ point evaluations suffice to span its dual and a polynomial curve of degree at most $s-1$ can interpolate their locations at distinct parameter values. Injectivity is open.
\item Each $p\circ\gamma$ has degree $s\deg p$, has only simple roots, and shares none with any other such factor.
\item For each chosen basis polynomial $h$ and each $p$, the residual $h/p^{\operatorname{ord}_p h}$ does not vanish at any point of the curve where $p$ vanishes.
\end{enumerate}

To check the last two assertions, full degree holds by a general leading coefficient. The curve avoids any fixed codimension-two closed set by counting the parameter $t$ and imposing at least two conditions on $\gamma(t)$. This handles intersections, residual factors and the singular locus of each reduced hypersurface. At a smooth point of $p=0$, tangency likewise imposes two conditions since the value and first derivative of the curve at fixed $t$ are independent parameters. All requirements are finite and simultaneous.

Restriction of the approaching spans converges to the corresponding restricted $V_I$ since the restriction is injective on the limit. For example, restrict bases converging to a basis of $V_I$, which exist by a Grassmannian chart.

\subsubsection{The additional order in a nested pair}\label{source:DetBorder:s4}

Fix a prime $p$ in our list and a root $\alpha$ of $p\circ\gamma$. Write $W_I$ for the univariate Wronskian of any basis of the restricted $V_I$, well-defined up to nonzero scalar. Put $W_\varnothing=1$. Set $q=|I|$ and $Q=\binom q2$. We claim
\[
           \left|\operatorname{ord}_\alpha W_I-
                      \sum_{i\in I} a_{i,p}\right|\le QsM.
\]

Indeed in the Wronskian of the approaching products restricted to the curve, factor out
\[
            B_\nu=\prod_j(F_{j,\nu}\circ\gamma)^{
                          \max(0,\sum_{i\in I}e_{ij}-Q)}.
\]
Each Leibniz term differentiates the factors $Q$ times in total, so this simultaneous extraction is valid even for bases with common factors. The residual has degree at most $QsM$ by counting the remaining undifferentiated or differentiated factors in each term, at most $Q$ per base with degrees at most $sd_j$ each. The extracted factor tends to a nonzero polynomial $B_0$. Normalize the residuals to norm one and take a convergent subsequence. The product of the limits represents $W_I$ up to nonzero scalar since the Wronskian depends projectively and continuously on the subspace. This last assertion uses multilinearity, alternation and nonvanishing for independent univariate polynomials in characteristic zero.

At $\alpha$, extraction loses at most $Q\sum_j\operatorname{ord}_p F_{j,0}\le QM$ from the sum of the orders, and the residual can add at most $QsM$. This proves the claim.

Let $S_I$ consist of the distinct orders at $\alpha$ of nonzero polynomials in the restricted $V_I$. Elimination of leading Taylor coefficients gives a basis with strictly increasing orders, so $|S_I|=q$. The lowest Taylor term of its Wronskian has coefficient equal to the product of the leading coefficients times the Vandermonde of the orders, since successive falling factorials are monic of successive degrees. Hence
\[
              \sum_{b\in S_I} b=\operatorname{ord}_\alpha W_I+Q.
\]
For $i\in I$ the set $S_{I\setminus\{i\}}$ lies in $S_I$ and misses exactly one order $b$. Subtracting the two formulas gives
\[
             |b-a_{i,p}|\le (q-1)^2sM+q-1\le B,
                     \qquad B=s^3 M.
\]
Adding indices in any order therefore pairs all orders in $S_I$ with indices so that each discrepancy is at most $B$.

\subsubsection{Splitting before extracting common factors}\label{source:DetBorder:s5}

Start with all retained indices in one group. For one prime $p$, sort by $a_{i,p}$ and split at every consecutive gap greater than $2B$. For the resulting groups the possible order sets at $\alpha$ are disjoint by Section~\ref{source:DetBorder:s4}. Their limiting subspaces therefore add directly, since at the smallest order in any putative dependence only one group contributes. Their dimensions add up to the dimension of the parent subspace, so their direct sum is precisely that subspace. Repeat inside each group with the next prime until all primes have been used. This proof avoids any assumption that the original products remain independent after specialization.

In each final group $I$ the range of each $a_{i,p}$ is at most $2(s-1)B$. Every chosen basis element of $V_I$ is divisible by
\[
                  C_I=\prod_p p^{\max(0,\min_{i\in I}a_{i,p}-B)}.
\]
Indeed Section~\ref{source:DetBorder:s4} bounds its restricted order from below and the third property of the curve identifies this order with the original multiplicity. Divisibility extends to all of $V_I$. Comparing with any member's degree-$D$ product gives
\[
                     D-\deg C_I\le (2s-1)BM.
\]
Write the output according to the direct sum. Each component is $C_I$ times one residual form of the displayed bounded degree. The primes together cost at most $M$, and the at most $s$ residual forms cost at most $2s^5M^2$ in total. Dehomogenizing proves the asserted bound.

\subsubsection{Consequence for separating polynomials}\label{source:DetBorder:s6}

Apply the theorem to a coefficientwise limit that separates the point in \hyperref[source:DetProducts]{the exponential lower bound}. The approximants need not vanish on the variety. The exact expression obtained has cost polynomial in $s+L$. Consequently $s+L=\exp(\Omega(d^2))$ or larger for the determinant constructions, and likewise $\exp(\Omega(n^2))$ or larger for the matrix constructions. No separate upper bound on the exponents as a function of $d$ or $n$ enters this conclusion.

\subsection{A deterministic integral five-slice exterior tensor}\label{sec:explicit-five}

The pencil argument permits general choices of flags and tests. Over $\mathbb C$ one can make an exterior tensor completely explicit without changing the quadratic exponent. We use the fixed star with the three additional lines specified in Section~\ref{source:DetSegre}. Its transverse spaces, bases, projections, and arrow maps are independent of the pencil parameters and have total dimension $O(k)$. The linear tests depend polynomially on auxiliary parameters $u,H$ and affinely on $T,X,Y$ once those auxiliaries are fixed. For general $u,H$ the incidence has graph solutions on at least $\exp(\Omega(k^2))$ distinct planes
\[
                         T=\beta X+\beta^2Y.
\]
At $u=H=0$ and $(T,X,Y)=(1,0,0)$ the incidence has no solution, even when the graph requirement is dropped. These assertions are proved by the explicit basis and projection calculation in Section~\ref{source:DetSegre}, not assumed as a genericity oracle.

Apply the five-slice construction of Section~\ref{source:SecFive} to this fixed incidence system. Use successive positive integers as vertex and copy labels. Split each fixed lower-left arrow block by rational elimination as in the matched-pair construction, and write $a$ for the order of the resulting commutator $[N_J,N_i]$. The determinant is a polynomial in the cyclic-shift scalar $\gamma$ of degree $a$ and has nonzero leading coefficient. The block triangularity in the five-slice proof makes the determinant independent of the linear test parameters. Evaluate at the exterior specialization and take the first integer in $\{1,\ldots,a+1\}$ where the determinant is nonzero. At most $a$ choices fail, so the procedure terminates and the chosen value works for the entire affine family.

The matrices have dimension polynomial in $k$. Fixed jet and basis entries have polynomial bit length. Rational elimination and determinant tests preserve polynomial bit length by standard minor bounds, and only a bounded number of basis-change and matrix-product stages occur. Take $k$ a suitable multiple of $32$ proportional to $r$ and pad the matrix sides as in Section~\ref{source:SecFive}. Clear all denominators of the exterior tensor with one positive integer, scaling the entire family by the same number. Both rank loci are cones, so this does not affect membership.

If an equation separates the exterior point, its restriction to the family is not identically zero, since it is nonzero at the explicit exterior specialization. For general auxiliary parameters it vanishes on every indicated plane by graph sufficiency. The distinct linear forms defining those planes therefore divide its restriction, giving degree at least $\exp(\Omega(r^2))$. The hyperplane estimate of Section~\ref{source:DetProducts} and its limiting version in Section~\ref{source:DetBorder} yield the same exponential lower bound in the border sum-of-products-of-powers model. The plane normals lie on a nonsingular conic, which is the geometric condition needed there. This produces a deterministic polynomial-time family of integral exterior tensors in format $5\times r\times r$ for all sufficiently large $r$.

\section{Four-slice comparison}
\label{sec:09}

\noindent Four slices support a different construction based on a moving plane and repeated spectral collisions. It yields superpolynomial separator-degree lower bounds, with an improved square-root exponent after packing. This comparison clarifies the role of the fifth identity slice in the sharp quadratic-exponent theorem. It does not determine the optimal defining degree for four slices.

\subsection{Four matrix slices already require superpolynomial separating degree}
\label{source:FourSlices}

\textbf{Theorem.} Over any algebraically closed field and for every sufficiently large $r$, an affine line in format $4\times r\times r$ meets the border rank at most $r$ locus in a finite set of at least
\[
                              \exp(\Omega(r^{1/3}))
\]
distinct points. Its intersection with the border cactus rank at most $r$ locus is the same. Every equation of either variety separating any exterior point on the line has at least this degree.

We use three alternating-array indices and the identity slice. In place of a constant invariant subspace we obtain a moving subspace of bounded degree. Many spectral collisions force at least one specialization to give the desired incidence conditions.

\subsubsection{A moving plane}\label{source:FourSlices:s1}

We retain the conventions of commutator compression in Sections~\ref{source:SecLinear:s1} and~\ref{source:SecLinear:s2}. Let $X,Y$ be copies of an $h$-space and $H=X\oplus Y$. Fix matrices
\[
 D=\begin{pmatrix}d_0&0\\0&a\end{pmatrix},\quad
 N=\begin{pmatrix}e&f\\a-d_0&b\end{pmatrix},\quad
 M=\begin{pmatrix}a&b-e\\0&d_0\end{pmatrix},\quad
 T_0=\begin{pmatrix}0&I\\0&0\end{pmatrix}.
\]
Let $L:X\to F_+$ and $R:E_+\to Y$ be fixed. Use arrays from $H\oplus E_+$ to $H\oplus F_+$. On the main blocks take
\[
                    C_{21}=I,\quad C_{J1}=M,\quad C_{J2}=N.
\]

Use extra rows $(0,L)$ and $(-L,0)$ for $C_{J1},C_{J2}$ and extra columns $\binom R0,\binom0R$ for $C_{1J},C_{2J}$ respectively. Complete by zero and alternation. Apply compression with realization dimension $h$.

A constant graph $(Ay,y)$ invariant under $N,D$, killed by $L$ on its first component and containing $0\oplus\operatorname{im}R$, suffices for membership. Indeed use the graph formulas
\[
 P_1=\binom I0,\quad P_2=\binom A I,\quad
 Q_1=(0,I),\quad Q_2=(-I,A),\quad
 P_J=\binom{A a-e}{d_0},\quad Q_J=(-a,Aa-b)
\]
on the main space. Add $L$ to the extra rows of $P_J$ and $R$ to the extra columns of $Q_J$, all else zero. The products give the required array by $d_0 A=Aa$, $f=A(a-d_0)A+Ab-eA$ and $LA=AR=0$.

Conversely membership for either locus gives, over the rational function field in $\xi$, an $h$-plane $Z(\xi)$ invariant under $N+\xi D$ with
\[
              0\oplus\operatorname{im}R\subseteq Z(\xi)
                    \subseteq \ker L\oplus Y,
\]
represented by polynomial Plücker coordinates of degree at most $2h$. To see this, use the \hyperref[source:SecQuiverGenerators]{cactus necessity argument} and normalize $C_{21}$ on its invertible main block as in the graph criterion. The normalization is regular on the chart and fixes the given data.

For exact normalized realizations $P_1,P_2$ have independent column spaces summing to $H$, and $Q_1,Q_2$ vanish on the extra columns. We have $Q_1P_2=I$, $Q_2P_1=-I$ and $Q_iP_i=0$ for $i=1,2$. Thus $Q_2+\xi Q_1$ kills $P_2+\xi P_1$. It follows that the main block of $C_{J2}+\xi C_{J1}$ preserves the image plane of $P_2+\xi P_1$, the extra rows kill it and the extra columns land in it. Its Plücker coordinates are polynomials of degree at most $h$.

These properties persist on the closure by projectivizing the entire list of coefficients of those polynomials. Decomposability, preservation and the two extra incidences are homogeneous closed conditions on the Plücker coordinates at each $\xi$ (using the affine cones of the incidence relations, thus allowing zero). Equating coefficients and projecting from the projective coefficient space gives a closed condition. The limiting polynomial vector is not identically zero, so gives a plane generically. Apply $I-\xi T_0$ to it, increasing the Plücker degree by at most $h$. The desired conditions follow from
\[
\begin{aligned}
 (I-\xi T_0)(N+\xi M)(I+\xi T_0)&=N+\xi D,\\
 (-L,\xi L)(I+\xi T_0)&=(-L,0),\\
 (I-\xi T_0)\binom{\xi R}{R}&=\binom0R.
\end{aligned}
\]
In applying these incidences to varying arrays, the cone statement can also be seen by embedding the Grassmannian by Plücker coordinates and imposing the incidence equations on each standard chart, homogenizing with an extra power of that chart's pivot to make them vanish off the chart.

\subsubsection{The star and the weights}\label{source:FourSlices:s2}

Use \hyperref[source:AllFields]{the general transverse intersection} on $U$ of dimension $2k$, with $k$ a multiple of 32, $u=k/2$, $w=k/32$, and 64 sources $F_i$ of dimension $k+u-w$ included in $U$. Add the source $F$ of dimension $k+1$ included in $U$, with the one linear test $(H_1-t L_1)p=0$ on its vectors, using the separating forms of that intersection. The desired dimensions are $k$ at the center, $u$ on each $F_i$ and one on $F$. Denote each vertex space by $V_s=X_s\oplus Y_s$ with $\dim Y_s$ the desired dimension. Choose each $X_s$ transverse to the finitely many prescribed solutions before the final test.

Choose integer weights $t_s$ as follows. Use one for $F$, the same $b$ between $k+2$ and $k+4$ for each $F_i$, and $bc$ for $U$ with $200k\le c\le200k+2$. Choose them prime to the characteristic if positive. Suppose subspaces of dimensions $z_s$ meet all arrow inclusions and have
\[
                   \sum_s t_s z_s=\sum_s t_s\dim Y_s .
\]
Reduction modulo $b$ gives $z_F=1$, and division by $b$ forces $z_U=k$ because all 64 other dimensions together vary by less than $c$. Thus $\sum_i z_{F_i}=64u$.

For general $F_i$ we must have
\[
                  \sum_i z_{F_i}(z_{F_i}-u+w)\le k^2.
\]
Indeed the dimension count in the transverse intersection proof works with $z_{F_i}$ in place of $u$ for the auxiliary dimensions, including when a summand in this estimate is negative. There are only finitely many dimension lists. The left side is $64uw+\sum_i(z_{F_i}-u)^2$, so all dimensions are as prescribed.

\subsubsection{Many simultaneous spectral collisions}\label{source:FourSlices:s3}

Choose $l$ of order $k^3$ with a sufficiently large constant factor, prime to the characteristic if positive. Put $d_s=l t_s$. For each vertex use a pencil $B_s(\xi)$ of order $d_s$ with the following properties.

\begin{itemize}
\item Its characteristic polynomial over $K(\xi)$ is irreducible and separable, distinct for different vertices. The coefficient of $\xi$ in the matrix is diagonal with distinct eigenvalues, also disjoint across vertices.
\item At $l^2$ distinct finite values of $\xi$, all pencils have a common eigenvalue $\lambda$, simple in each pencil, and the spectrum of each individual pencil is simple. The left and right eigenvectors there for $\lambda$ have every coordinate nonzero.
\end{itemize}

Here $K$ denotes the ground field. Start with the plane curves
\[
                 \lambda^{d_s}+\alpha_s x^{d_s}-(1+\alpha_s)=0
\]
for general nonzero $\alpha_s\ne -1$. They are irreducible since their projective closures are smooth plane curves. Realize these as determinants of $\lambda I-xD_s-C_s$ with $D_s$ diagonal on the distinct roots of $z^{d_s}+\alpha_s$, and $C_s$ a weighted cyclic permutation with product of edge weights $1+\alpha_s$. Choose the $\alpha_s$ to make the root lists disjoint. The curves contain the common grid $\lambda^l=x^l=1$.

Substitute $x=\xi+\eta\lambda$ for general $\eta$ and left multiply each pencil by $(I-\eta D_s)^{-1}$ to restore monicity. The new $\xi$ coordinates of the grid are distinct, since each pair excludes at most one scalar. The new diagonal slopes are the original ones transformed by $z\mapsto z/(1-\eta z)$. At $\eta=0$ all the individual spectra at the grid are simple, and all coordinates of the indicated left and right eigenvectors are nonzero by the cyclic equations. These open conditions therefore hold for general $\eta$ as well. Irreducibility persists by the linear change and Gauss's lemma. This proves the assertions.

\subsubsection{Building the array}\label{source:FourSlices:s4}

Use $d_s$ copies of $V_s$ with diagonal block $B_s(\xi)\otimes I_{V_s}$ of $N+\xi D$. For each source use one copy to map by its inclusion to one private copy of the central vertex. Thus these arrow blocks belong to $N$. Impose the final test from one copy of $F$ into a new one-dimensional component of $X_0$ on which the plane must be zero. The test goes into the upper blocks $e,f$ of $N$ and is affine-linear in $t$.

We specify the padding needed to fit Section~\ref{source:FourSlices:s1}. As in \hyperref[source:SecQuadratic]{the prescribed dimension argument}, each arrow has a lower left block from its source $X_s$ copy to a target $Y_U$ copy. Split off a complement to the kernel and match that piece by the block to its image. Use a fresh $Y_\infty$ piece for each unused $X$ piece, including the test target. Supply every unused $Y$ piece from a fresh $X_0$ piece. Use distinct new slope labels on the two ends, avoiding all ordinary slopes, and put arbitrary isomorphisms on the added pairs in the lower left block of $N$. Use zero for the other unspecified entries.

Both totals $X,Y$ now have dimension $h=O(lk^3)$, with a constant independent of $l$. Identify them pairwise so that the lower left block is $a-d_0$. Indeed the identification for each pair is the indicated isomorphism divided by the target slope minus the source slope. Take $L$ projecting onto $X_0$ and $R$ including $Y_\infty$. This achieves the required form with $l^2>2h$ for our choice of $l$.

A solution of the star gives a constant graph by putting the same chosen subspace in each copy of its vertex, the full space at $\infty$ and zero at the other end. It is invariant under $D$ and $N$. Thus Section~\ref{source:FourSlices:s1} gives membership.

\subsubsection{Recovering a solution}\label{source:FourSlices:s5}

Suppose conversely that the compressed tensor belongs to either locus. From the moving plane remove the full $Y_\infty$ summand and the forbidden $X_0$ summand, retaining a plane $W$ on the ordinary copies of dimension $\sum_s d_s\dim Y_s$. Its Plücker degree is at most $2h$, by reading coordinates containing a fixed basis of $Y_\infty$. It is invariant under the ordinary blocks of $N+\xi D$, lower triangular in source and center order. Its projection to the sources satisfies the final test.

Project $W$ onto the sum of source spaces and intersect $W$ with the central space. The projection and intersection are invariant under their respective diagonal pencils. Over $K(\xi)$ the projection splits by vertex because the source characteristic polynomials are pairwise coprime. In each vertex the corresponding subspace has dimension $d_s z_s$ for some integer $z_s$, since it is a vector space over the degree-$d_s$ field given by its irreducible polynomial. This applies also to the central intersection. In particular the $z_s$ satisfy the weighted equality of Section~\ref{source:FourSlices:s2}.

Choose a nonzero Plücker coordinate using the maximum possible number of source rows, namely the generic projection rank. At some grid value this coordinate is nonzero since its degree is less than $l^2$. Thus $W$ specializes there with no drop in projection rank. Its projection and central intersection specialize as subspaces of unchanged dimensions, by elimination on the pivot minor. The splitting by source vertices persists since their coordinate projections preserve the projected space generically, hence also at this point. The ranks of the summands are unchanged by idempotent splitting. Within each vertex the characteristic polynomial of the restricted operator is the irreducible pencil polynomial raised to $z_s$ before specialization, so the same formula holds after specialization by regularity. In particular the eigenspace at the common $\lambda$ has dimension $z_s$, by simplicity on the copy index.

Write these eigenspaces as the copy eigenline tensored with subspaces $Z_s\subset V_s$ of dimensions $z_s$. For a projected vector supported at a single source and in that eigenspace, lift it to $W$ and apply the ordinary pencil minus $\lambda I$. The result belongs to the central intersection. Apply the central left eigenvector to the copy index. This kills the contribution from the lift's central component and maps the intersection into $Z_U$. The remaining term is the inclusion of the given source vector in $V_U$ times the product of two nonzero eigenvector coordinates, by construction of the private arrow. Thus the inclusions hold. The linear test on $F$ follows directly from its chosen nonzero copy coordinate. Section~\ref{source:FourSlices:s2} now gives all desired dimensions. We have recovered a solution of the star.

The tensor family is affine-linear in $t$ and has the same finite nonempty intersection as the star's test, hence is a line. Both matrix sides and the threshold are $O(k^6)$ by Section~\ref{source:FourSlices:s1} and \hyperref[source:SecLinear]{compression}. Choose $k$ a multiple of 32 of order $r^{1/6}$ with sufficiently small constant and increase the middle space to make the threshold exactly $r$. Zero-pad the matrix sides to $r$ as in the compression proof, with cactus necessity after projection as in Section~\ref{source:FourSlices:s1}. The $2^{\Omega(k^2)}$ intersection points give the asserted bound.

\subsection{A square-root exponent for four matrix slices}
\label{source:FourImproved}

Over every algebraically closed field, for every sufficiently large $r$, an affine line in format $4\times r\times r$ meets the border rank at most $r$ and border cactus rank at most $r$ loci in the same finite set of at least
\[
                           \exp(\Omega(\sqrt r))
\]
points. In particular, any polynomial separating any other point on this line from either locus has at least this degree.

We refine \hyperref[source:FourSlices]{the moving-plane proof}. The change is to give the moving line a larger Schubert codimension. This allows constant weights on the 64 other sources while forcing all the same dimensions at a spectral collision.

\subsubsection{The altered intersection}\label{source:FourImproved:s1}

Take $k$ a large multiple of 32, $u=k/2$, $w=k/32$ and $D=9w$. Let $b_i=u-1$ for $1\le i\le9$ and $b_i=u$ for $10\le i\le64$. In $U$ of dimension $2k$ choose general subspaces $F_i$ of dimension $k+b_i-w$ and $F$ of dimension $k+1-D$. Consider $k$-planes $P$ satisfying
\[
                   \dim(P\cap F_i)\ge b_i,\qquad
                   \dim(P\cap F)\ge1 .
\]
The total codimension is $\sum_i b_iw+D=k^2$.

Exactly as in \hyperref[source:AllFields]{the characteristic-independent transversality argument}, the incidence with the specified subspaces of these intersections is smooth irreducible of the dimension of the parameter space of flags. Its differential to that space is invertible at a point. Indeed write $U=P\oplus Q$, split $P$ into two $u$-spaces and $Q$ into 32 spaces of dimension $w$. For each pair use the flag space given by the chosen part of $P$ plus all other parts of $Q$. For the first nine pairs in the first half of $P$, omit a common coordinate line from that part of $P$, using the same coordinate complement each time. Use for $F$ the omitted line plus all the $Q$ parts except those nine. The derivative conditions on $\operatorname{Hom}(P,Q)$ now delete the same nine missing row segments by the single condition from $F$. Thus every coordinate is constrained exactly once. As in the cited proof the general fiber is finite, nonempty and reduced, all intersections are exact, and the number of planes is the corresponding top Schubert product.

\subsubsection{Counting the solutions}\label{source:FourImproved:s2}

Use Schur polynomials in $k$ variables with the rules in \hyperref[source:SchubertLines]{the 64-flag count}. Put $\lambda=(w^u)$ and $\rho=(D^u)$. The product of the first nine classes contains the rectangular class $(D^{u-1})$ by the highest weight summand. Multiplication by the line class $(D)$ then gives $\rho$ by Pieri's rule. Another nine ordinary classes give $\rho$ by the same highest weight rule. Thus our count is at least
\[
                         \int \big(\sigma_\rho \sigma_\lambda^{23}\big)^2.
\]
All terms in $s_\rho s_\lambda^{23}$ fit in the square, since $D+23w=k$. Both rectangles are self-complementary in their respective full-height strips. Consequently this integral is the sum of squares of the Schur expansion coefficients, by complement duality.

Here is the dimension estimate with the altered widths. For a rectangle $(b^u)$ Weyl's formula and the four-quarter Jensen bound of the cited count give
\[
 \log s_{(b^u)}(1^k)\ge
 \frac{k^2}{16}\left(\log(1+4b/k)+2\log(1+2b/k)
                                     +\log(1+4b/(3k))\right).
\]
For $b=w$ this is greater than $0.55 k^2/32$ as there. For $b=D$ it exceeds $0.12 k^2$, since the product inside the combined logarithm is
$(17/8)(25/16)^2(11/8)>7$ and $\log 7>1.92$.
Hence the logarithm of the product dimension exceeds $0.51 k^2$. Each summand without its multiplicity has log dimension at most $k^2/2$ by the same square bound. The number of shapes is at most $\binom{2k}k$, proving a count of at least $\exp(\Omega(k^2))$. All these are computations of integer Chow coefficients.

\subsubsection{The lines are distinct}\label{source:FourImproved:s3}

We verify that for general flags no two solutions have the same line in $F$. Fix distinct $P,P'$ with $\dim(P\cap P')=j\ge1$. Such ordered pairs vary in dimension $2k^2-j^2$, by choosing their common intersection and then two disjoint planes modulo it.

For any one ordinary flag with prescribed dimension $b=b_i$, let $A=P\cap F_i$, $A'=P'\cap F_i$, both of dimension $b$ by exactness. Write $c=\dim(A\cap A')$. Since $A\cap P'=A\cap A'$, we have $c\ge j-k+b$. Choosing their common part and then the two subspaces gives dimension at most
\[
                   c(j-c)+2(b-c)(k-b).
\]
The condition of containing their sum has codimension $(2b-c)(k-b+w)$ on the flag space. Thus compared with the separate cost $2bw$ the saving is at most
\[
                   c(j-k+b+w-c).
\]
For $F$ the cost of containing a common line is at least $(k-1+D)-(j-1)=k+D-j$, allowing for the choice of line. Subtracting the flag parameter dimension, the resulting pair incidence therefore has dimension excess at most
\[
            -j^2-k+D+j+\sum_i c_i(j-k+b_i+w-c_i).
\]

If $j\le 3k/5$, each saving is bounded by $(j-15k/32)_+^2/4$ by completing the square. The sum is at most $j^2$ since $4(j-15k/32)_+\le j$ in this range. Thus the excess is negative.

If $j>3k/5$, put $a_i=j-k+b_i$. Then $a_i\ge w$ for large $k$. The saving is at most $a_i w$, since $c_i\ge a_i$ and the quadratic decreases on this interval. The sum is at most
\[
                    2k(j-k/2)-D.
\]
The excess is at most $-(k-j)^2-(k-j)<0$ since the planes are distinct. There are only finitely many integer choices in these estimates. This proves the assertion for general flags.

Consequently the moving scalar test $(H_1-tL_1)p=0$ on $P\cap F$ distinguishes all solutions for general linear forms $H_1,L_1$.

\subsubsection{Forcing dimension by codimension}\label{source:FourImproved:s4}

Use integer weight $1$ on $F$, weight $b=2$ on each $F_i$ (use $3$ in characteristic two), and weight $bc$ on $U$ for $200k\le c\le200k+2$ prime to the characteristic when necessary. Suppose subspaces on this star satisfy all inclusions and the weighted sum of their dimensions equals the prescribed sum.

The central dimension must equal $k$ since all source dimensions together, with weights, can change by less than $bc$. Write the chosen dimension at $F$ as $1+bv$ by reduction modulo $b$, where $v\ge0$ is an integer. At $F_i$ write it as $b_i+x_i$. Thus $\sum x_i=-v$.

For general flags the sum of the incidence costs must be at most $k^2$. Indeed requiring an intersection of dimension at least $z$ with a flag of dimension $k+b_i-w$ costs at least $z(z-b_i+w)$ by the incidence count, even when this expression is negative. For $F$ it costs at least $z(z-1+D)$. The dimension lists are finite, so all such inequalities hold simultaneously. Subtracting the prescribed total $k^2$ gives
\[
  0\ \ge\
    bv(1+D+bv) -(u+w)v
            + \sum_{i=1}^9 x_i(x_i-1)+\sum_{i=10}^{64}x_i^2 .
\]
The last sums are nonnegative for integers and $bD\ge18w>u+w$. Thus $v=0$. The last sums vanish and $\sum x_i=0$, forcing every $x_i=0$. This proves the required dimension recovery.

\subsubsection{Four slices}\label{source:FourImproved:s5}

Apply Sections~\ref{source:FourSlices:s1} and~\ref{source:FourSlices:s3}--\ref{source:FourSlices:s5} with this star, the weights above and a common multiplier $l$ of order $k^2$ with sufficiently large constant, prime to the characteristic if positive. The copy counts are $l$ times the respective weights. All source weights are bounded and the central weight is $O(k)$, so the total ordinary space and the padded realization dimension $h$ are $O(lk^2)$. Thus $l^2>2h$ as needed for a spectral collision of full projection rank. The recovery argument gives a solution of this star by Section~\ref{source:FourImproved:s4}. The converse uses simultaneous graph charts for the finite solution set of Section~\ref{source:FourImproved:s1}. The last test is affine-linear as before and selects the distinct values of Section~\ref{source:FourImproved:s3}.

Both matrix side and threshold are now $O(k^4)$. Choose $k$ a multiple of 32 of order $r^{1/4}$ with a sufficiently small constant and pad to threshold $r$ as in the moving-plane proof. The $\exp(\Omega(k^2))$ distinct parameters give the asserted bound. $\square$

\subsection{Individual separators for four slices in the product-of-powers model}
\label{source:FourRestricted}

Over $\mathbb C$, for every sufficiently large $r$, in format $4\times r\times r$ there is a tensor outside the border cactus rank at most $r$ locus such that every polynomial separating it even from the smaller border rank at most $r$ locus satisfies
\[
                              s+L\ge \exp(\Omega(\sqrt r))
\]
if it is a coefficientwise limit of sums of $s$ products of arbitrary powers of polynomial bases of total degree cost $L$ in the sense of \hyperref[source:DetBorder]{the debordering theorem}. Every such separator also has ordinary degree at least $\exp(\Omega(\sqrt r))$. The point here uses general constants. The circuit assertion concerns this restricted model.

\subsubsection{A star with two extra sinks}\label{source:FourRestricted:s1}

Use the flags of \hyperref[source:FourImproved]{the square-root exponent construction} with $k$ divisible by 32. Before the last scalar test the solutions have distinct lines $\ell=P\cap F$ in the extra source $F$. Choose forms $L_1,H_1$ such that $L_1$ does not vanish on these lines and the ratios $\beta=H_1(p)/L_1(p)$ for generators $p$ of the lines are all distinct. There are $N\ge\exp(\Omega(k^2))$ such values.

Retain all the old inclusion arrows and omit the last scalar test. Add two sink vertices of ambient dimension two, each receiving the arrow $(L_1,H_1)$ from $F$. Add one source vertex of ambient dimension three with coordinates $(a,b,c)$ and arrows $(a,b)$ to the first new sink and $(b,c)$ to the second. At each of the three new vertices the desired dimension is one. Impose the linear equation
\[
                              T a-X b-Y c=0
\]
on the new source, with scalar parameters $T,X,Y$.

Each solution on the old vertices forces both new sink lines to be $(1,\beta)$, and these in turn force the new source line to be $(1,\beta,\beta^2)$ since $b=\beta a$, $c=\beta b$. Thus on the parameter space the solution set is the union of the planes
\[
                             T=\beta X+\beta^2Y.
\]
There are only finitely many subspace choices before the test, so choose simultaneous transverse complements as in the star construction.

For the integer weights in the moving-plane construction multiply all old weights by $5^3$ and give the three new vertices weights $1,5,25$ in any order. In the weighted dimension equality, reduction modulo $5^3$ forces the three new dimensions separately since all three ambient dimensions are less than five. Division by $5^3$ after removing their terms gives the original equality, which forces all the old dimensions by \hyperref[source:FourImproved]{the dimension argument}. The maximum weight on the old center is still $O(k)$ and all other weights are bounded.

\subsubsection{Recovering the incidence at a common collision}\label{source:FourRestricted:s2}

Apply \hyperref[source:FourSlices]{the moving-plane construction} with this enlarged bipartite graph. Use one diagonal block pencil with irreducible characteristic polynomial for each vertex, choosing slopes disjoint as there, with orders equal to the common multiplier $l$ times the new weights. Every arrow goes from a source to a sink. Give each arrow a private source copy and a private target copy at its two ends, possible for large $l$. Therefore all lower left blocks can still be matched independently, even for arrows leaving the same source. Put the linear test on one source copy with values in the forbidden end space. The resulting tensor depends affinely on $T,X,Y$. Total padded dimension is $O(lk^2)$, so $l$ of order $k^2$ with large enough constant again provides more grid points than the moving Plücker degree.

For clarity, project the moving subspace onto all sources and intersect it with the sum of all sinks after removing the end summands. Both resulting spaces split by vertex over the rational function field by coprimality, and also at the chosen collision of unchanged projection rank, by specialization of the coordinate projector conditions. At the common eigenvalue the restricted multiplicities recover the weighted dimension equation exactly as in the original proof. Given a source eigenvector in the projection, lift it and apply the ordinary pencil minus the common eigenvalue. The result belongs to the sink intersection. Applying the left eigenvector at \textbf{one chosen sink}, ignoring the other sinks, kills the contribution from the lift and retains the desired arrow times nonzero copy coordinates. There is at most one arrow from any given source to any given sink. This gives every inclusion separately. The scalar test follows from nonvanishing of the source copy coordinate. Conversely each solution by graphs gives membership by the constant-graph argument. Thus the inverse image of either locus is precisely the union of the displayed planes.

Choose $k=\Theta(r^{1/4})$ with a sufficiently small constant and pad to threshold $r$ as in the square-root exponent construction. The tensor at $(T,X,Y)=(1,0,0)$ is exterior to both loci. A separator pulls back to a nonzero polynomial divisible by all $N$ distinct plane factors. This proves the degree assertion. The slope pairs $(\beta,\beta^2)$ have no three collinear by Vandermonde. Affine substitution preserves the product-of-powers cost bounds. The \hyperref[source:DetProducts]{hyperplane estimate} bounds the number of these factors polynomially in the cost for exact sums, and the \hyperref[source:DetBorder]{limit argument} has polynomial overhead. Therefore $s+L$ is at least a fixed positive power of $N$ up to constants, yielding the claimed estimate. $\square$

\subsection{Symbolic powers, reductions and individual separators}
\label{source:SecSlack}

We work over $\mathbb C$. Two extensions of the \hyperref[source:Transfer]{local circuit transfer} are useful. The first is uniform in the order of vanishing, including unbounded orders. The second gives a dichotomy for individual separating polynomials on a family of explicit exterior points. The tensor applications use the \hyperref[source:SecProduct]{Segre construction} and the matrix multiplication construction. We use the degree-component border lower bound for the permanent in OpenAI~\cite[Theorem~1.1]{OpenAIHC}.

Write
\[
               G_b(X)=(-1)^{n-|b|}\prod_i\sum_j X_{ij}b_j,
               \quad D=2^n,\quad
               P(X,t)=\prod_{b\in\{0,1\}^n}(t-G_b(X)).
\]
Here $n\ge1$. Distinct subsets give distinct polynomials, including the zero polynomial at the empty set. Their sum is $\operatorname{per}_n$ by inclusion-exclusion. In all statements the lower bound called superpolynomial below is
\[
             \exp\left(\Omega\left(\frac{(\log n)^2}{(\log\log n)^2}\right)\right)
\]
on border arithmetic circuit size. Inputs may include arbitrary scalars at no cost. Output and intermediate degrees are unrestricted.

\subsubsection{Uniform orders and reductions}\label{source:SecSlack:s1}

Let $V$ be an irreducible affine variety in a vector space with ideal $I$, and $\Phi(X,t)$ a polynomial map of polynomial arithmetic circuit size as a function of $n$. Suppose the graphs $t=G_b$ map into $V$ and
\[
                   \Phi^* I=(P)
\]
in the formal power series ring at the origin. This holds for the Segre secant, the determinant orbit closure and the matrix multiplication orbit closure in the constructions cited above and in the determinant construction.

\textbf{Uniform-orders theorem.} Fix any integer $m\ge1$, allowed to vary freely with $n$. Let $\mathcal F$ consist of polynomials in the symbolic power $I^{(m)}$, and $J$ be the ideal they generate at $\Phi(0,0)$. Suppose $I^m$ is integral over $J$ there, meaning every element $f$ of $I^m$ satisfies an equation
\[
                 f^k+\sum_{i=1}^k a_i f^{k-i}=0,
                 \qquad a_i\in J^i.
\]
Then some member of $\mathcal F$ has superpolynomial border circuit size. In particular this holds for generators of any ideal between $I^m$ and $I^{(m)}$, and for any reduction of $I^m$. It suffices that the integrality hold after completion.

\textbf{Proof.} For $F\in I^{(m)}$, every partial derivative of order below $m$ vanishes on $V$. In fact choose $g\notin I$ with $gF\in I^m$, differentiate and use the product rule inductively modulo the prime $I$. Consequently the derivatives in $t$ of $F\circ\Phi$ of order below $m$ vanish on every graph. Since the characteristic is zero, all branch factors occur at least $m$ times. They are distinct primes. Thus
\[
                       F\circ\Phi=P^m H_F
\]
with $H_F$ polynomial.

There exists $U\in I$ with pullback $P$ times a unit at zero, since these pullbacks generate $(P)$ there. If every $H_F$ vanishes at zero, pull the integral equation for $U^m$ back to the completed parameter ring. Divide by $P^{mk}$. The first term becomes a unit and all other terms belong to the maximal ideal, a contradiction. Hence $H_F(0,0)=a\ne0$ for some member.

Scale $X\mapsto\epsilon X$, $t\mapsto\epsilon^n t$ and divide by $a\epsilon^{nmD}$ to obtain $P^m$ in the limit. Then
\[
                 \lim_{\rho\to0}\frac{1-P(\rho X,1)^m}{m\rho^n}
                           =\operatorname{per}_n(X).
\]
These operations on the already obtained polynomial cost only polynomially many extra gates, independently of $m$, since the large powers used for normalization are scalar inputs. As in the local transfer, circuit closures allow the successive limits. This proves the theorem.

More generally this argument works with the differential vanishing condition on the specified graphs instead of symbolic powers. For ordinary powers only, the distinctness hypothesis can also be dropped because the pullback of $I^m$ already lies in $(P^m)$.

\subsubsection{Individual equations with excess degree}\label{source:SecSlack:s2}

Choose an integer $h\ge1$ polynomially bounded in $n$ and put $L=2^h$. Encode each $j$ from 1 to $L$ inclusive by one plus the integer represented by $h$ fresh bits. Use a new scalar variable $y$ and the graphs
\[
             t=j+yG_b(X),\qquad
             B(X,y,t)=\prod_{j=1}^L\prod_b (t-j-yG_b(X)).
\]
This branch family has an arithmetic branching program of size $O(n^2+h)$ by concatenation and addition. It is therefore available for the Segre tensor and matrix multiplication sections. Let $\Psi(X,y,t)$ be any such map of polynomial circuit size taking these graphs into $V$, and assume its pullback ideal is $(B)$ globally. The point
\[
                          Q=\Psi(0,0,0)
\]
lies outside $V$ since $B(0,0,0)\ne0$. In the Segre construction it has rank and border rank exactly $r+1$ at threshold $r$. In both constructions the $t$ direction changes just one entry.

\textbf{Degree-window theorem.} Let $F\in I^{(m)}$ with $F(Q)\ne0$. Then
\[
                  \deg_t F(\Psi(0,0,t))\ge mDL .
\]
If this univariate degree is \textbf{less than} $(mD+1)L$, then $F$ has superpolynomial border arithmetic circuit size. Thus for $m=1$ there is an additive window of $L$ consecutive degrees beginning at the minimum possible degree of the line restriction. This condition looks at the polynomial on one line only, without any bound on its degree elsewhere.

\textbf{Proof.} As before, $F\circ\Psi=B^m H$. This gives the first assertion. The univariate polynomial $H(0,0,t)$ is nonzero and has degree less than $L$ under the second hypothesis. Thus $H(0,0,j)\ne0$ for some $j$. Set $y=1$ only after the following rescaling. Replace
\[
 X\mapsto\epsilon X,\qquad
 y\mapsto\epsilon y,\qquad
 t\mapsto j+\epsilon^{n+1} t .
\]
The block with center $j$ gives the exact factor $\epsilon^{(n+1)mD}\prod_b(t-yG_b(X))^m$. All other blocks and $H$ tend to nonzero constants. Divide by their limiting constants and the indicated power of $\epsilon$ and take the limit. Specialize $y=1$ and apply the permanent extraction of the uniform-orders theorem. This proves the assertion. To see attainment on the line, take a polynomial combination of ambient equations after substitution giving $B$. At $X=y=0$ it gives the minimum-degree univariate polynomial in the restricted ideal. This last observation concerns the restricted ideal, and does not assert that a single ambient polynomial restricts to that minimum unless coefficients in $t$ lift to ambient coordinates.

In the two applications here $t$ does lift on the line by the designated varying entry. Hence one can lift the coefficients of that univariate combination to obtain a single polynomial in $I$ whose restriction to the line is $B(0,0,t)$. Its $m$th power attains the asserted lower endpoint in $I^{(m)}$. For instance choose $h=n^2$. Then the window length is $2^{\Omega(\sqrt r)}$ for the Segre side $r=O(n^4)$ and $2^{\Omega(N)}$ for matrix size $N=O(n^2)$, taking the indicated constructions without further padding.

\subsubsection{When the restriction to the entire line is zero}\label{source:SecSlack:s3}

The same circuit conclusion holds for $F$ with $F\circ\Psi\ne0$ if
\[
                      \deg_t(F\circ\Psi)<(mD+1)L
\]
even when the restriction to the particular line of the degree-window theorem vanishes identically. Write $H=y^a H_0$ with $H_0(X,0,t)\ne0$ as a polynomial. Over the field $\mathbb C(X)$ this has $t$-degree below $L$, so choose $j$ with $h_j(X)=H_0(X,0,j)\ne0$. Now scale only $y\mapsto\epsilon y,\ t\mapsto j+\epsilon t$. Dividing by $\epsilon^{mD+a}$ and the nonzero limits of the other blocks gives
\[
                     y^a h_j(X)\prod_b(t-yG_b(X))^m.
\]
Set $t=1$ and denote this polynomial by $K(X,y)$. Then for any nonzero constant $\rho$ the circuit closure also contains $\rho^{-a}K(X,\rho)$ at constant additional cost, interpreted at each separate instance. Taking the limit as $\rho\to0$ gives $h_j(X)$. Next subtract this limit from $\rho^{-a}K(X,\rho)$, divide by $-m\rho$ and take the limit. This gives $h_j(X)\operatorname{per}_n(X)$.

Pick $c$ with $h_j(c)=u\ne0$. Evaluate the last two polynomials at $c+X$, and multiply the shifted product by
\[
                   \frac1u\sum_{i=0}^n(1-h_j(c+X)/u)^i .
\]
The result agrees through degree $n$ with $\operatorname{per}_n(c+X)$. Its degree-$n$ component is thus the permanent. This uses at most a constant multiple of the original circuit budget plus polynomial overhead, also on closures, by using separate copies and supplying $u^{-1}$ as a scalar. The degree-component lower bound proves the claim.

The degree hypothesis in these individual results is essential to the proof. An equation vanishing to excess order at all $L$ centers can lie outside their scope, even when it separates $Q$.

\section{Further consequences and limits}\label{sec:10}

The five-slice construction has two complementary consequences. First, a small physical factor does not keep the defining degree small as the two matrix factors grow: a single pencil forces the quadratic exponential scale, and the abstract-join estimate shows that this scale is sharp for set-theoretic definition. Second, the reduced border-rank and cactus varieties admit affine-linear sections with arbitrary circuit-presented scheme structure. The collision family makes the distinction visible in the simplest possible parameter space: the same exponential length appears either as many simple points or as one point with high contact order.

The proofs separate geometric and arithmetic inputs. Schubert calculus gives an integer intersection number. Direct transversality and a weighted coefficient argument carry the lower bounds through every characteristic. The local ideal and circuit-section assertions require finite incidence, Fitting ideals, and an explicit reverse inclusion over the quotient ring; merely identifying the zero set would not suffice. The arithmetic circuit lower bound is an external input used for circuit complexity of generators, while the degree and scheme conclusions are independent of it.

The bounds proved here do not give an unrestricted circuit lower bound for every individual separator at an exterior tensor. They also do not determine the optimal four-slice exponent. These are separate questions from the sharp five-slice defining-degree statement. The explicit integral witness provides a deterministic negative instance for degree and for the stated restricted border sum-of-products-of-powers model.

\appendix

\section{Related orbit-closure and secant transfer constructions}
\label{sec:crossovers}

The same incidence principles reappear in determinant orbit closures, matrix algebra degenerations, cyclic networks, and local secant equations. We give the constructions needed for the comparisons in the main text. The claims in this appendix concern their own stated formats and do not enlarge the five-slice theorem.

\subsection{Equations for the determinant orbit closure require degree exponential in the square of the matrix size}
\label{source:DetDegrees}

Work over $\mathbb C$. Let $X_d$ be the closure of the orbit of the determinant under $\mathrm{GL}_{d^2}$ acting on degree-$d$ forms in $d^2$ variables.

\textbf{Theorem.} For every sufficiently large $d$ there exists an affine line $F_\theta=F_0+\theta F_1$ defined over $\mathbb Q$ in this space such that
\[
              2^{\Omega(d^2)}\le |\{\theta:F_\theta\in X_d\}|<\infty .
\]
The line consists of homogeneous forms divisible by $w^{d-4}$, obtained by homogenizing polynomials of degree at most four in $2d+1$ variables, with unused variables appended. The direction can be taken to have bounded monomial support independent of $d$. At each point of intersection the form is an exact linear substitution in the determinant.

In particular every equation vanishing on $X_d$ and nonzero at \textbf{any} fixed outside point on this line has degree at least $2^{\Omega(d^2)}$. Every set-theoretic defining family, hence also any ideal generating set, must contain an equation of this degree or higher. Since the number of ambient coefficients is $\binom{d^2+d-1}{d}=\exp(O(d\log d))$, the bound is superpolynomial even in that number. The same lower bound holds for the equations needed to define the degree-at-most-four slice of border determinantal complexity at most $d$ in $2d+1$ variables.

The proof encodes subspace incidences by determinants, counts solutions by Schubert calculus, then tests the solutions with one pencil of hyperplanes. We first give the encoding, including its behavior under limits.

\subsubsection{Subspaces encoded by a quartic}\label{source:DetDegrees:s1}

Take finitely many labels $i$ with vector spaces $L_i$ of dimension $m_i\ge1$. On some triples of distinct labels prescribe a trilinear form $T_{ijk}$ on $L_i,L_j,L_k$, at most one form per unordered triple. Write
\[
             d=1+3\sum_i m_i+h,\qquad h\ge0 .
\]
We construct a polynomial $f$ of degree at most four, affine linear in the data, with these properties.

\begin{itemize}
\item If $L_i=V_i\oplus W_i$ for every $i$, and every $T_{ijk}$ vanishes both on $V_i\times V_j\times V_k$ and on $W_i\times W_j\times W_k$, then $f$ is a size-$d$ determinant of affine linear forms.
\item If $f$ is a coefficientwise limit of such determinants, then there are subspaces satisfying these vanishing conditions and
\end{itemize}
\[
                  \dim V_i+\dim W_i=m_i.
\]
We will not need complementarity in the second statement.

\paragraph{Markers}

Work with three-dimensional marker spaces having basis $e_0,e_1,e_2$. Give each label a distinct positive integer $\lambda_i$. Put
\[
 A=E_{01}+E_{12},\qquad B=E_{10}-E_{21},\qquad
 P_i=tA+s\lambda_i B,\qquad D_i=I+P_i.
\]
Here $t,s$ are two variables. Direct multiplication gives $P_i^3=0$, so $\det D_i=1$ and $D_i^{-1}=I-P_i+P_i^2$. Set
\[
 a_i=e_0/\lambda_i,\qquad b_i=e_2,\qquad c_i=e_1,\qquad
 \gamma_i=D_i^{-1}c_i=c_i-P_i c_i.
\]
Then $D_i^{-1}a_i=a_i-s\gamma_i$ and $D_i^{-1}b_i=b_i-t\gamma_i$.

For each prescribed triple choose a cyclic ordering. For each cyclic shift $(i,j,k)$ form marker tensors, writing juxtaposition in the prescribed slots,
\[
 U_i=(a_i b_j+b_i a_j)c_k-(a_i b_k+b_i a_k)c_j,\qquad
 H_i=D_j^{-1}D_k^{-1}U_i.
\]
The last expression means applying the two inverses in their own slots. Substitution gives
\[
 H_i=(a_i b_j+b_i a_j)\gamma_k-(a_i b_k+b_i a_k)\gamma_j .
\]
Thus the three $H_i$ sum to zero and have degree at most one in $t,s$. Choose one of them as $H_{ijk}$. Its value at $t=s=0$ is nonzero and it is a linear combination with constant coefficients of any two of the three.

\paragraph{Polynomial and representation}

Take variables $x_i$ valued in $L_i\otimes\mathbb C^3$, $y_i$ in $L_i^*\otimes\mathbb C^3$, $h$ extra pairs $u_\ell,v_\ell$, and $z,t,s$. Put
\[
 f=z-\sum_i x_i^{\mathsf T}(I_{m_i}\otimes D_i^{-1})y_i
       -\sum_{\ell=1}^h u_\ell v_\ell
       +\sum_{ijk} (T_{ijk}\otimes H_{ijk})(x_i,x_j,x_k).
\]
Marker tensors act by ordinary coordinate pairing, and the last sum takes one term per prescribed triple. There are $2d+1$ variables. Each entry of a prescribed form affects only a bounded number of coefficients.

For the first assertion use bases of $L_i$ adapted to the splits and dual bases on the $y$ sides. Each basis label now indexes a block of size three of color $V$ or $W$. Every nonzero trilinear entry involves both colors.

Stack column vectors $\alpha,\beta$ with block pair $(x,y)$ in color $V$ and $(y,x)$ in color $W$, using the corresponding three entries of the variables. Stack the extra pairs as $(u_\ell,v_\ell)$. Let $D$ have diagonal blocks $D_i$ in color $V$, $D_i^{\mathsf T}$ in color $W$, and identity on the extra coordinates. Use a matrix $C$ of linear forms supported only in color-$V$ rows and color-$W$ columns. Since $CD^{-1}C=0$ and $\det(D+C)=1$, we have
\[
 \det\begin{pmatrix} D+C&\beta\\ \alpha^{\mathsf T}&z\end{pmatrix}
     =z-\alpha^{\mathsf T}D^{-1}\beta+\alpha^{\mathsf T}D^{-1}CD^{-1}\beta .
\]
The first two terms already agree with the first three terms of $f$. For each nonzero trilinear entry, exactly two pairs among its three positions have different colors. Express $H_{ijk}$ using the two $H$'s whose untouched positions are opposite these pairs. For a pair $j,k$ of colors $V,W$ respectively and untouched position $i$, put into $C_{jk}$ the contraction of $U_i$ with the corresponding three $x$ variables at position $i$, ordered with $j$ in the row slot and $k$ in the column slot, times the required scalar. The resulting term has exactly the marker tensor $H_i$, since the two inverses acting on its coefficient slots are $D_j^{-1}$ and $D_k^{-1}$. This works in either ordering by arranging the slots as stated. These additions do not interact. This proves sufficiency.

\paragraph{Limits of representations}

Let size-$d$ affine determinants tend coefficientwise to $f$. At the origin $f=0$ with derivative $dz$. Restrict the approximants to the $z$ line and choose zeros tending to zero, possible by continuity of a simple root. Translate to these zeros and parametrize each tangent hyperplane by solving for $z$. The coordinate maps converge to the inclusion of $z=0$. Since each matrix at the chosen point eventually has corank one by smoothness, constant row and column operations put the matrix on its translated tangent in the form
\[
         \begin{pmatrix}I_{d-1}+M&b\\ a^{\mathsf T}&0\end{pmatrix}
\]
with homogeneous linear entries in $M,a,b$. The last entry vanishes by the tangent equation. Up to a common nonzero scalar the actual tangent quadratic and cubic are
\[
               -a^{\mathsf T}b,\qquad
          a^{\mathsf T}M b-\operatorname{tr}(M)a^{\mathsf T}b.
\]

The limiting quadratic has rank $2(d-1)$, so the entries of $a,b$ together are eventually linearly independent. Their common kernel is the quadratic radical and converges to the span of $t,s$. Both spaces $a=0$ and $b=0$ lie in the translated hypersurface, and on quotienting out the radical they are complementary. Differentiate the tangent cubic along two radical vectors tending to the $t,s$ directions. The resulting two quadratics descend to the quotient and are bilinear across the split. Consequently the two operators obtained by multiplying their polar matrices on the left by the inverse polar matrix of the tangent quadratic preserve both subspaces on the quotient. Identify all quotients using the complement $t=s=0$, possible by convergence.

In the limit, after negating both operators, the pair on the $y_i$ coordinates is $(A,\lambda_i B)$ with multiplicity $m_i$, on the $x_i$ coordinates it is the transposed pair with that same multiplicity, and it is zero on the extra coordinates. This follows immediately by differentiating the $x,y$ term of $f$, since the trilinear terms involving a marker variable have degree four. The algebra generated by the pair contains all matrix units on each of the separate three-dimensional types, acting identically in all copies of that type and by zero elsewhere. Indeed after reversing basis on the transposed type, the pairs have the form $(A,\mu B)$ with distinct nonzero $\mu=\pm\lambda_i$. The square $A^2$ supported across these types has image in the first coordinate on each type. The product $A\mu B$ acts on that coordinate by $\mu$, so interpolation applied on the left isolates a single type's $E_{02}$. Multiplying on both sides by powers of the second operator gives all matrix units of that type.

Pass to limits of the two subspaces in the Grassmannian. Both limits are invariant, so their projections to the $x_i$ coordinates are contained in the respective limits and have the forms $V_i\otimes\mathbb C^3,W_i\otimes\mathbb C^3$. This uses the individual type projections and all their matrix units. For every noncommutative polynomial in the two operators its trace on the whole quotient is the sum of traces on the two subspaces before taking limits. This identity passes to the limit by continuity in subspace charts. Apply it to the type projections on the $x$ side to obtain $3m_i=3\dim V_i+3\dim W_i$, even if the limits intersect.

The limiting subspaces in the complement lie on $f=0$ because the corresponding translated subspaces do. Set all coordinates to zero except three specified $x$ blocks. The sole trilinear term has a nonzero marker tensor at $t=s=0$, so evaluating on decomposable vectors proves each required vanishing. This finishes the encoding.

\subsubsection{A finite incidence problem with many solutions}\label{source:DetDegrees:s2}

For $a\ge1$ let $U,U'$ each have dimension $n=7a$. Take twelve general bilinear forms on $U\times U'$. There are finitely many pairs
\[
                P\in\operatorname{Gr}(a,U),\qquad Q\in\operatorname{Gr}(a,U')
\]
on whose product all twelve vanish. Their number $N$ is at least $2^{\Omega(a^2)}$. Different pairs have different first coordinates.

Indeed on the product of Grassmannians with tautological bundles $S,S'$ we are taking sections of $(S^*\otimes (S')^*)^{\oplus 12}$. The bundle rank $12a^2$ equals the dimension. The sections in question generate every fiber, so the universal zero incidence over the Grassmannians is a vector bundle and is smooth of dimension equal to that of the parameter space. Generic smoothness in characteristic zero gives a finite reduced zero scheme, possibly empty at this stage. Its cardinality is the top Chern number
\[
              \int\prod_{i,j=1}^a(x_i+y_j)^{12},
\]
where $x_i,y_j$ are the Chern roots of $S^*,(S')^*$. If two solutions shared $P$, then all $a$-planes in the sum of their two different second coordinates would give solutions, contradicting finiteness.

This is the two-vertex, twelve-arrow instance of a quiver count, with the second subspace taken by annihilator. See \href{https://arxiv.org/abs/math/0507393}{Derksen, Schofield and Weyman}. We give the growth estimate directly. Use the dual Cauchy identity
\[
          \prod_{i,j}(x_i+y_j)=\sum_{\lambda\subseteq a^a}
                  s_\lambda(x)s_{(\lambda^c)'}(y),
\]
where complement in the square includes a half-turn, prime denotes transpose and $s$ denotes a Schur polynomial. We use the ordinary Schubert calculus of the Grassmannian and the Littlewood--Richardson rule, as in W. Fulton, \emph{Young Tableaux}. The Schur classes in the dual tautological roots inside the $a$ by $6a$ rectangle give the Schubert basis. Terms outside vanish, and the top class integrates to one. All contributions to the integral are therefore nonnegative.

Keep the staircase $\lambda=(a-1,a-2,\ldots,0)$ in six factors and its complement in the other six. On the $x$ side, write $s_\lambda(x)^6=\sum_\mu c_\mu s_\mu(x)$. All labels have at most $a$ rows and at most $6a$ columns by the highest-weight bound. The sixth power of the complement has the same expansion with shapes complemented in the $a$ by $6a$ rectangle, by the dual character formula
\[
 s_{\lambda^c}(x)=(x_1\cdots x_a)^a s_\lambda(x^{-1}).
\]
Consequently the integral on that side is $\sum_\mu c_\mu^2$, by Schubert duality. On the $y$ side the two shapes are again complementary, so the integral there is at least one.

Weyl's dimension formula gives
\[
  \sum_\mu c_\mu s_\mu(1^a)=2^{3a(a-1)},\qquad
  \log s_\mu(1^a)
       \le \sum_{j=1}^{a-1}(a-j)\log(7a/j)
       \le a^2\left(\frac{\log7}2+\frac34\right).
\]
For the first equality the staircase contributes a factor two per pair of rows. For the inequality each numerator is bounded by $7a$, and the last bound follows by integrating the decreasing function $(1-u)\log(7/u)$ on $(0,1]$. Logs here are natural. Since $(\log7)/2+3/4<3\log2$ and there are at most $\binom{7a}{a}$ shapes, some $c_\mu$ grows at least exponentially in $a^2$. This proves the count.

Choose $a-1$ fixed linear forms on $U$ whose common kernel cuts each $P$ in a line $\ell_P$, with all these lines distinct. A general choice works, since each intersection of two different $P$'s has dimension at most $a-1$ and can be avoided projectively. Choose two more linear forms $g_0,g_1$ such that $g_1$ is nonzero on each line and the ratios $g_0/g_1$ at those lines are pairwise distinct. Then the existence of a solution with
\[
                   (g_0-\theta g_1)(\ell_P)=0
\]
cuts out exactly $N$ different values of $\theta$. All choices including the twelve forms may be made over the rationals by Zariski density, since each step imposes only finitely many nonempty open conditions. The solutions themselves need not be rational.

\subsubsection{Realizing the incidence problem}\label{source:DetDegrees:s3}

We specify trilinear tests for Section~\ref{source:DetDegrees:s1}, distinguishing the two subspace families as $V,W$ once and for all by a choice of names. Each one-dimensional label belongs wholly to one family, even in a limit. We call this its color. A nonzero product of three singleton coordinates forbids all three labels having the same color.

To require two singleton labels to have opposite colors, introduce three fresh singletons. Forbid monochromatic triples formed by the two labels and each fresh one separately, and also forbid the triple of the three fresh labels. If the two colors agree, all fresh labels must have the other color, impossible. If they differ, any nonmonochromatic choice on the fresh triple works. First make two reference labels opposite, then obtain any needed supply of distinct singletons of either color by opposition to the other reference. This uses at most a constant number of labels per requested singleton.

We can now impose a linear equation on a subspace of color $V$ by multiplying by two singleton variables of that color, and a bilinear equation on two different subspaces of color $V$ by multiplying by one such singleton. Likewise for $W$. Use fresh singletons in every test.

For any variable subspace $P$ of prescribed dimension $b$ in an $n$-space $U$, take two labels with spaces $U,U^*$. On their $V$ spaces impose vanishing of the evaluation pairing. Restrict their $W$ spaces to chosen fixed subspaces of dimensions $n-b,b$ respectively by linear equations. This forces the $V$ spaces to have dimensions at least $b,n-b$, hence exactly those dimensions by the pairing. They are $P$ and $P^\perp$, where $\perp$ denotes annihilator. The argument does not assume complementarity between colors. Conversely, for any finite list of possible $P$'s, the fixed spaces for $W$ can be chosen over the rationals so as to complement all the corresponding $V$ spaces simultaneously, by nonempty open conditions.

Implement $P,Q$ and a one-dimensional subspace $R$ of $U$ by three such pairs of labels. Impose the twelve tests on $P,Q$, impose $R\subseteq P$ by vanishing against $P^\perp$, and impose on $R$ the $a-1$ fixed equations and the one moving equation from Section~\ref{source:DetDegrees:s2}. All of these are tests on the $V$ side. Choose the fixed $W$ spaces as above for the finite list of solutions before the moving equation. Take a rational basis on the label of $R$ making $g_1$ a single coordinate. This last choice gives bounded monomial support for the direction of the pencil by Section~\ref{source:DetDegrees:s1}.

By necessity in Section~\ref{source:DetDegrees:s1}, membership in the border determinantal complexity locus forces $R=\ell_P$ at a solution of Section~\ref{source:DetDegrees:s2}, hence one of the $N$ parameters. By sufficiency each of the $N$ parameters gives an exact determinant. The sum of all label dimensions is $O(a)$ since the number of linear and bilinear tests is $O(a)$. Thus for every sufficiently large $d$ choose $a=\lfloor c d\rfloor$ for a sufficiently small fixed $c>0$, using nonnegative $h$ for the unused capacity.

\subsubsection{Equation degrees}\label{source:DetDegrees:s4}

Homogenize the resulting $f_\theta$ to degree $d$ with $w$ and include unused variables to reach $d^2$. This gives the asserted $F_\theta$. Homogenization of an affine determinant of size $d$ gives a linear substitution in the determinant, in $X_d$ by density of invertible substitutions. Conversely if $F_\theta\in X_d$, dehomogenizing at $w=1$ and setting unused variables to zero gives a coefficientwise limit of affine determinants of size $d$. This uses that the orbit is constructible and its Euclidean and Zariski closures agree over $\mathbb C$.

A polynomial in the coefficients vanishing on $X_d$ restricts on the line to a polynomial in $\theta$ with all $N$ roots, so if nonzero anywhere on the line it has degree at least $N$. There are rational points outside the finite intersection. This proves all asserted degree bounds. The same reasoning works for *any* family containing all exact representations in the line and excluding at least one other point, when tested by vanishing equations.

The result also rules out polynomial-size formulas in the ambient coefficient count, because a binary arithmetic formula of size $s$ computes a polynomial of degree at most the number of leaves. More generally any division-free circuit with binary product gates separating an outside point on this line has multiplicative depth $\Omega(d^2)$. Squaring allows circuits of linear depth to reach exponential degree. The degree argument alone makes no superpolynomial unrestricted circuit claim and gives no lower bound on the size of determinants representing the permanent.

\paragraph{Context}

The use of two complementary kernel spaces refines the linear-space obstruction in \href{https://arxiv.org/abs/2612.16495}{Ju}. The three-dimensional nilpotent matrices let the degree of the dehomogenization stay at most four while recording many distinct subspace constraints. The full orbit closure has equations at much smaller degrees, for instance via \href{https://arxiv.org/abs/1004.4802}{Landsberg, Manivel and Ressayre}. The bound concerns equations needed to define the \textbf{entire} closure, or to exclude the particular outside points above. For broader context on the complexity of equations see \href{https://arxiv.org/abs/1911.02534}{variety membership testing and algebraic natural proofs}.

\subsection{A local ideal for the determinant orbit closure encoding the permanent}
\label{source:DetCircuits}

Use $X_d$ and the quartic construction in \hyperref[source:DetDegrees]{the degree theorem}. Over $\mathbb C$, for an $n$ by $n$ matrix of variables $X$ and a bit vector $b\in\{0,1\}^n$ put
\[
        g_b(X)=(-1)^{n-|b|}\prod_{i=1}^n\sum_{j=1}^n b_j X_{ij},
        \qquad
        P(X,T)=\prod_{b\in\{0,1\}^n}(T-g_b(X)).
\]
Here $|b|$ counts the ones. For $n\ge1$ the $g_b$ are distinct by their variable supports. The empty subset gives zero. By inclusion-exclusion, summing $g_b$ gives $\operatorname{per}_n(X)$ since the surviving monomials select every column.

\textbf{Theorem.} There is a rational affine linear map $F(X,T)$ to degree-$d$ forms in $d^2$ variables, with $d=O(n)$, such that
\[
             (H(F(X,T)):H\in I(X_d))=(P(X,T))
                    \qquad\text{in }\mathbb C[[X,T]] .
\]
The same assertion holds with any larger $d$. One can use homogenizations to degree $d$ of polynomials of degree at most four in $2d+1$ variables. The identical ideal assertion holds in these latter coordinates for the locus of border determinantal complexity at most $d$.

Thus for \textbf{every} family generating the ideal some member restricts to the displayed product times a local unit. The \hyperref[source:Transfer]{circuit transfer} applies. It matters that the proof obtains the ideal with its multiplicities. A test of membership just on points would not imply this assertion.

\subsubsection{A reduced finite computation}\label{source:DetCircuits:s1}

We use the subspaces and trilinear tests of Sections~\ref{source:DetDegrees:s1} and~\ref{source:DetDegrees:s3}. We need each intended solution to be isolated with no first-order motions for fixed input. Also the assignment to the one-dimensional labels must be unique up to exchanging $V,W$.

Use six reference singletons split into two specified triples. Forbid every monochromatic triple among them except the two specified ones. Each color occurs at most three times, and the two color classes must be the specified triples. Choose the first triple to have color $V$ by naming the two subspaces. Force any new singleton to have a chosen color by forbidding its monochromatic triple with two references of the opposite color. For linear and bilinear tests on a particular color always use fresh singletons of that color, as in the degree theorem.

A scalar variable $u$ is stored as the $V$ line $\langle(1,u)\rangle$ in a two-dimensional label. Force dimension one and supply its annihilator line by the dual-label construction. Take the fixed $W$ space to be the line at infinity and its dual-label counterpart the span of the first coordinate functional. Thus for finite $u$ both color splits are complementary. Write a possible line as $[u_0:u_1]$ before finiteness is known. Use the following constraints.

\begin{itemize}
\item For each bit take two scalar variables $u,v$ and impose
\end{itemize}
\[
                 u_1v_0-u_0v_1=0,\qquad
                 u_1(v_1-v_0)=0
\]
by bilinear tests on $V$ with different fresh singletons. They force a common finite bit since equality at infinity violates the second equation. The solutions are reduced since $u^2-u$ has simple roots.

\begin{itemize}
\item Use one line in $\mathbb C^{2n+1}$ with coordinates $[q:r_1:\cdots:r_n:l_1:\cdots:l_n]$, using the dual label and the analogous fixed $W$ spaces $\{q=0\}$ and $\langle dq\rangle$. If $u$ stores bit $j$, impose $r_j u_0=q u_1$. Impose $l_i=\sum_j X_{ij}r_j$. These are bilinear and linear $V$ tests, respectively. They imply $q\ne0$, and scaling to $q=1$ gives $r=b$ and $l=Xb$.
\item Require a separate scalar variable for each $l_i/q$ by the corresponding bilinear test. Form scalars $2b_j-1$ also by bilinear tests. Their product times the product of the $l_i/q$ equals $g_b(X)$.
\item Multiply scalars by creating a fresh scalar line $w$ for each product $uv$, imposing the trilinear test
\end{itemize}
\[
                   u_1v_1w_0-u_0v_0w_1=0.
\]
This already vanishes on the three $W$ spaces at infinity. The output on $V$ is uniquely forced and finite for finite inputs. All factors use distinct labels, and a product chain uses distinct unordered triples. Write $w$ for the final output and impose the last linear $V$ test $w_1-Tw_0=0$.

Without this last test there are exactly $2^n$ solutions with the chosen orientation, at every $X$. Before the last test every solution has complementary splittings. Indeed all primal lines are finite, all dual spaces are their annihilators, and all $W$ spaces are forced to be the fixed ones. With the last test the same solutions survive precisely when $T=g_b(X)$. The constraints before that test have zero tangent kernel at each solution with fixed input. To see this, in a first-order motion the fixed $W$ spaces cannot move since their dimensions equal the dimensions of the imposed containers. The annihilator equations determine the dual spaces uniquely even to first order.
 In affine charts on the lines the bit equations have independent differentials and every subsequent equation determines a fresh variable with unit coefficient.

The sum of label dimensions, including all singleton labels, is $O(n)$. Apply Section~\ref{source:DetDegrees:s1}, with extra pairs if needed, to obtain $f(X,T)$ and its homogenization $F(X,T)$. These are affine linear in $X,T$, since different entries of the incidence data simply add. In particular each graph in the product $P$ lies in the pullback of $X_d$. Every polynomial pulled back from its ideal is divisible by $P$ by the distinct irreducible factors. The same holds in the quartic version.

\subsubsection{An analytic incidence over the coefficient space}\label{source:DetCircuits:s2}

Let $p=f(0,0)$. Use the ambient space of polynomials of degree at most $d$ in the $2d+1$ active variables. Near $p$ choose the zero on the $z$ axis close to zero by the analytic implicit function theorem. Translate there and parametrize the tangent by solving the linearized equation for $z$. These choices are analytic. Write $q_2,q_3$ for the new tangent quadratic and cubic. The restriction of $q_2$ to the fixed complement $E$ of the marker directions $t,s$ is nondegenerate at $p$ and hence nearby. Subtract the $q_2$-orthogonal projections onto $E$ from the two marker directions. Differentiate $q_3$ in each of the resulting directions and restrict to $E$. Take the negative inverse polar matrix of $q_2|_E$ times the respective derivative polar matrix to obtain two analytic endomorphisms $A',B'$ of $E$.

We remove any extra pairs \emph{before} taking a finite incidence. By the matrix units of the degree theorem choose a fixed noncommutative polynomial $J$ such that $J(A',B')$ at $p$ is the identity on all label blocks and zero on the extra pairs. Take the analytic spectral projector $\Pi$ of $J(A',B')$ for the eigenvalue cluster near one, by integrating its resolvent along a fixed small circle. Write $E_*=\operatorname{im}\Pi$ of dimension $2k=6\sum m_i$. Identify this space with its value at $p$ via $\Pi$ on that fixed space. Its quadratic restriction stays nondegenerate. Use the compressed operators $C=\Pi A'|_{E_*}$, $D=\Pi B'|_{E_*}$. For the whole slice $f(X,T)$ the operators and projector are constant, since changes in the trilinear tests do not affect the quadratic or the two derivatives of the cubic.

Over this neighborhood consider ordered pairs of $k$-planes $U,U'$ of $E_*$ subject to the following analytic equations.

\begin{enumerate}
\item Both planes are totally isotropic for $q_2$, invariant under $C,D$, and $q_3$ vanishes on each.
\item For each fixed noncommutative polynomial giving the projector onto one $x_i$ type at $p$, the trace of that polynomial in $C,D$ on $E_*$ equals the sum of the traces on the two planes.
\end{enumerate}

These trace equations are analytic in invariant subspace charts. One may use the chart projection onto each plane to define the restrictions off the invariant locus. The conditions form a closed incidence in the product with two compact Grassmannians.

Every nearby exact size-$d$ affine determinant has such a pair. Indeed by the tangent normal form of Section~\ref{source:DetDegrees:s1} the full tangent quadratic has rank at most $2(d-1)$, so its nondegenerate restriction to $E$ already reaches this bound. The adjusted marker directions span its radical. The two kernel spaces restricted to $E$ give complementary isotropic subspaces invariant under $A',B'$, annihilating $q_3$. Each is preserved by $\Pi$, since a subspace invariant under an operator is also invariant under its resolvent wherever defined. Thus their intersections with $E_*$ sum directly to $E_*$, have dimension $k$ each by isotropy and are invariant under $C,D$. They satisfy the trace conditions. By compactness the incidence therefore covers the nearby closure as well.

\subsubsection{Local branches}\label{source:DetCircuits:s3}

On the input slice the equations of invariance force both planes to split by the separate marker types. On each $x_i$ the subspaces are $V_i\otimes\mathbb C^3,W_i\otimes\mathbb C^3$, and on $y_i$ they are the corresponding annihilators tensored with $\mathbb C^3$. Indeed the type projections and matrix units are available as polynomials, and the quadratic pairs the two sides perfectly. Isotropy gives the annihilator inclusions and dimension forces equality in every block. The trace equations imply $\dim V_i+\dim W_i=m_i$. Restricting $q_3$ to each plane now gives exactly the trilinear tests on the indicated multiplicity spaces, since the constant marker tensor in each triple is nonzero and triples occur separately. Thus over $p$ there are precisely the pairs from Section~\ref{source:DetCircuits:s1} and their swaps.

Work near one such oriented pair indexed by $b$. Use graph charts from its two fixed planes to fixed complements, respecting the types and marker coordinates in the decompositions at $p$. Express each restricted cubic on the corresponding chart basis. In these charts omit, on the first plane, the cubic coefficients whose three slots belong to the three $x$ types of the final output test, one each. No other equation is omitted.

For fixed coefficients $p$ the remaining equations have injective differential in the plane variables. Here is a direct verification over the dual numbers $\mathbb C[\epsilon]/(\epsilon^2)$. Invariance still implies splitting by the same matrix units because the operators are fixed. The images of the type projections on the varying free modules are direct summands, free of unchanged ranks over this local ring. The same holds for diagonal marker units, and off-diagonal units identify the three copies. Quadratic isotropy then still identifies the $y$ subspaces with exact annihilators, by equality of ranks and equality after reduction modulo $\epsilon$. In the chosen charts the bases on a split deformation respect these types. Thus vanishing of the remaining cubic coefficients implies the trilinear tests other than the final one, also over the dual numbers, by choosing a nonzero entry of each constant marker tensor. Section~\ref{source:DetCircuits:s1} showed that these tests permit no nonzero first-order motion. This proves the differential assertion.

Select as many remaining equations as plane variables, with invertible differential in those variables. Their unique analytic solution near this pair, as a function of the ambient coefficients, follows from the implicit function theorem. On the slice $f(X,T)$ this solution agrees with the explicit pair for bit choice $b$ before the last test. Indeed that pair depends analytically on $X$ and satisfies every equation still imposed, including the second plane's cubic because the two singleton labels of the last test lie wholly on the first side.

Evaluate one omitted coefficient on that analytic solution, using a nonzero entry of the output marker tensor. This gives an analytic germ $R_b$ vanishing whenever an incident pair lies in this chart sufficiently near the chosen pair. On the slice it is
\[
                    R_b(f(X,T))=\text{unit}\cdot(T-g_b(X)).
\]
Indeed the first-coordinate denominators are units, the two singleton entries are nonzero, and the remaining contraction is exactly the output equation.

Take the product of these germs over $b$, using each orientation with the first reference triple on the first side just once. Every nearby point of the determinant closure has an incident pair in one of these neighborhoods up to swap. Otherwise by compactness a sequence approaching $p$ would give a pair over $p$ missed by all these neighborhoods and their swaps. Swapping an incident pair preserves the incidence, so the product vanishes on the whole closure germ.

\subsubsection{Passing to the ideal}\label{source:DetCircuits:s4}

The preceding product belongs to the analytic ideal generated by the polynomial vanishing ideal of the affine determinant closure at $p$. Here we use the standard facts that the analytification of a reduced complex algebraic variety is reduced and that the local analytic Nullstellensatz identifies the ideal of a reduced analytic germ with the germs vanishing on it. Equivalently one may use reducedness of the completion of a reduced local ring essentially of finite type over $\mathbb C$ and equality of the algebraic and analytic completions. Restriction to the slice and passage to Taylor series put $P$ times a unit in the pulled-back polynomial ideal.

Finally, pulling back polynomials by dehomogenization at the padding coordinate and restriction to the active variables carries the affine determinant closure's ideal into $I(X_d)$. Restricting polynomials from degree at most $d$ to degree at most four similarly gives equations on the quartic locus. This proves the two asserted ideal equalities.

For clarity, if a family generates either polynomial ideal, its restrictions generate $(P)$ in the local power series ring. Dividing by $P$ gives generators of the unit ideal, so one quotient must already be a unit. This is the input required by the circuit transfer. It gives no such conclusion for an arbitrary family with merely the same zero set.

\subsection{Exponentially many independent generators at one point of the determinant closure}
\label{source:DetGenerators}

Over $\mathbb C$ let $X_d$ be the determinant orbit closure for size $d$. Let $Y_d$ be the border determinantal complexity locus at size $d$ among polynomials of degree at most four in $2d+1$ variables. We take the reduced defining ideals.

\textbf{Theorem.} For every sufficiently large $d$, each of the two varieties admits an affine linear section with defining ideal
\[
                       (T_1,\ldots,T_M)^N,
       \qquad M=\Omega(d^3),\qquad N\ge\exp(c d^2)
\]
for an absolute $c>0$. One can take the same $M,N$ and use homogenization to degree $d$ with unused variables for the passage from $Y_d$ to $X_d$.

Consequently at the point $T=0$ every local ideal generating family needs at least
\[
           \binom{N+M-1}{M-1}\ \ge\ \exp(\Omega(d^5))
\]
members. For polynomial generators that many members must have degree at least $N$. The lower bound applies to the number of linearly independent degree-$N$ terms on the section. It also applies to the number of minimal homogeneous generators in degrees \textbf{at least} $N$ for $I(X_d)$, since such a global family generates locally. No such cardinality statement is implied for set-theoretic definitions.

The construction uses a large finite collection of unramified subspace choices. Each choice tests proportionality of two variable arrays by a different scalar. Forgetting one array causes all the branches to specialize to a single point with the indicated ideal.

\subsubsection{Finite choices with simple tangent behavior}\label{source:DetGenerators:s1}

Use the row of 64 conditions in \hyperref[source:SchubertLines]{the Schubert lemma}, with $k$ a positive multiple of 32 and $U=\mathbb C[z]_{<2k}$. Put $h=k/2$, $w=k/32$. Write $E_j(u)$ for vanishing to order at least $j$ at $u$. Let $s$ be general, distinct from $1,\ldots,64$, and choose a general $H\in U^*$. For each solution $P$ of the Schubert problem, take
\[
 P_i=P\cap E_{k-h+w}(i),\qquad R=P\cap E_{k-1}(s).
\]
These have dimensions $h,1$ respectively. Put $L(p)=p^{(k-1)}(s)$. The $N$ scalars
\[
                      \beta_P=H(p)/L(p),\qquad 0\ne p\in R
\]
are nonzero and pairwise distinct.

Use the label construction in \hyperref[source:DetExplicit]{the explicit point theorem} for $P,P_i,R$, \textbf{omitting the last moving equation} and using instead the scalar $\beta_P$ below. Use the six reference singletons and forced extra singletons of \hyperref[source:DetCircuits]{the local ideal argument} so that the assignment of colors is unique up to global exchange. Use the dual labels of \hyperref[source:DetDegrees]{the degree theorem} to impose dimensions, with the fixed complementary second-color spaces of the explicit construction.

There is no infinitesimal motion of the indicated subspaces for fixed input, before adding tests involving $\beta_P$. Indeed a first-order motion of $P$ supporting $P_i$ of the required ranks satisfies all corresponding Schubert minors over the dual numbers, since the maps from $P$ into the ambient quotients have kernels containing the rank-$h$ direct summands $P_i$. These are the rectangular Schubert conditions in their rank-exact charts.
 In a Grassmann chart, an invertible minor of size $k-h$ reduces each such condition to vanishing of the remaining Schur complement. Transversality in the Schubert lemma forces $P$ constant to first order. Then the exact dimensions of the intersections force every $P_i$ and $R$ constant as well. The fixed second-color spaces and forced annihilators also have no first-order motions.

\subsubsection{Repeating one scalar across a whole space}\label{source:DetGenerators:s2}

Let $m=k$. Introduce a new label $B=\mathbb C^m\oplus\mathbb C^m$ whose first-color subspace is required to have dimension $m$. Give it the usual dual label. On the second side prescribe the vertical subspace and its annihilator. Also add three labels $A_1,A_2,A_3$ each of dimension $m$ wholly on the first side, by forcing their second-color spaces to vanish with $m$ linear tests each.

On the labels for $R,B,A_1$ impose the trilinear test
\[
       \sum_{i=1}^m a_i\big(L(p)v_i-H(p)u_i\big)=0
\]
for $p\in R$, $(u,v)$ in the first-color subspace of $B$, and $a\in A_1$. This forces that subspace to be the graph of $\beta_P I_m$ since it has dimension $m$ and $L$ is nonzero on $R$. This reasoning also holds over the dual numbers, so the new spaces have no first-order freedom either. The graph complements the vertical subspace, as required for exact realizability.

Use arrays $T,X$ with $M=m^3$ entries each. On $B,A_2,A_3$ take the final single trilinear form
\[
                   \sum_{i,j,l} (T_{ijl}u_i-X_{ijl}v_i)b_j c_l.
\]
Here $b,c$ are vectors in $A_2,A_3$ respectively. The test on the second side is automatic. On the first side it gives exactly $T=\beta_P X$.

The sum of label dimensions is $O(k)$, including all auxiliary labels. Use $k=\Theta(d)$ small enough for the construction, adding extra pairs to fit any sufficiently large $d$. The affine linear map of $T,X$ obtained by the degree theorem is injective because each entry occupies a separate coordinate of the trilinear tensor and the constant marker tensor is nonzero. For either ambient variety write this map as $\Phi(T,X)$. We have the exact point condition
\[
           \Phi(T,X)\text{ belongs to the variety }
                      \quad\Longleftrightarrow\quad
                 T=\beta_P X\text{ for some }P .
\]
In particular the affine linear section $\Phi(T,0)$ is supported only at the origin.

\subsubsection{The ideal after specialization}\label{source:DetGenerators:s3}

Let $\mathfrak m=(T_1,\ldots,T_M)$ using a flattened indexing, and $J$ be the polynomial ideal obtained by pulling the defining ideal back under $T\mapsto\Phi(T,0)$. For any ambient equation $G$ consider
\[
                       G(\Phi(\theta X,X)).
\]
It vanishes for every $X$ when $\theta$ is any $\beta_P$. The part of degree $j$ in $X$ has degree at most $j$ in $\theta$ and is zero for $j<N$. Its coefficient of $\theta^j$ is exactly the homogeneous degree-$j$ part of $G(\Phi(X,0))$. This proves $J\subseteq\mathfrak m^N$.

For the reverse inclusion use the analytic incidence of Sections~\ref{source:DetCircuits:s2}--\ref{source:DetCircuits:s4} over $\Phi(0,0)$. The fiber consists of precisely the $N$ oriented choices just described and their swaps. Omit from the incidence in the chart of an oriented choice all first-side cubic coefficients for the final triple $B,A_2,A_3$. The remaining equations have injective derivative in the plane variables. Indeed their first-order solutions split by the constant marker matrix units exactly as in that argument, and the corresponding subspace tests before the final one have zero tangent kernel by Sections~\ref{source:DetGenerators:s1}--\ref{source:DetGenerators:s2}.

Solve a maximal square subsystem by the analytic implicit function theorem. Along $\Phi(T,X)$ this gives the fixed subspaces of the chosen branch, since the earlier tests are independent of $T,X$. The omitted coefficients on the implicit solutions therefore give analytic germs restricting to all entries of $T-\beta_P X$ after taking constant linear combinations. To see this, use the $u$ coordinates as basis coordinates on the graph in $B$ and fix one nonzero component of the marker tensor in the three slots. Ordinary changes of chart basis at this constant graph are invertible. These germs vanish whenever that branch chart contains a full incidence solution sufficiently close to the chosen pair.

For each $P$ select any one of these entry germs and take the product over the $N$ choices of $P$. By compactness and swap symmetry the product vanishes along the ambient variety near the base point. The analytic ideal and dehomogenization argument in the local ideal proof now puts its pullback in the completed ideal of the section. After setting $X=0$ we obtain every monomial of degree $N$ in the entries of $T$. Thus $J$ and $\mathfrak m^N$ agree after completion. Faithful flatness gives equality at the origin, and they agree trivially at all other maximal ideals by the support assertion. This proves the ideal identity globally.

Any generating family must therefore span $\mathfrak m^N/\mathfrak m^{N+1}$ after restriction, since coefficients of combinations act just by their constants in this quotient. A polynomial of degree below $N$ has zero image there because the substitution is affine linear. The required dimension is $\binom{N+M-1}{M-1}\ge (N/(M-1))^{M-1}$, giving the asserted lower bounds.

\subsection{Arithmetic circuits and products over all Boolean witnesses as affine linear sections}
\label{source:DetSections}

The local branch argument in \hyperref[source:DetCircuits]{the permanent transfer} gives global statements about scheme structure. All schemes are over $\mathbb C$. Sections use the ideal of the \textbf{reduced} orbit closure, with its restriction to the affine linear space taken before any radical operation.

\textbf{Theorem.} Let a division-free arithmetic circuit with binary gates, constants and reuse compute a list $f_1,\ldots,f_l$ in $n$ variables $x$. Count inputs, gates and outputs together as $s$. The affine scheme defined by these equations, including all nilpotents, is isomorphic to an affine linear section of the determinant orbit closure $X_d$ for $d=O(s)$ and any larger size. In fact one obtains the same conclusion using the locus of polynomials of degree at most four in $2d+1$ variables of border determinantal complexity at most $d$.

There is also a version with hidden choices. Let $g(x,b)$ be a single circuit output with $q$ additional input bits, counted in $s$. Suppose the polynomials $g(x,b)$ for $b\in\{0,1\}^q$ are distinct. The hypersurface
\[
                \prod_{b\in\{0,1\}^q}(T-g(x,b))=0
\]
is such an affine linear section, with the displayed principal ideal globally, including at collisions of arbitrarily many branches. This also applies with arbitrary affine specializations of $T$ and the inputs that retain the independent input coordinates. In particular repeated factors after specialization retain their multiplicities.

Both constructions use only rational arithmetic from the original circuit data. The section assertion concerns intersection with an affine linear space. It makes no assertion that the resulting singularities are also singularities of the ambient orbit closure.

\subsubsection{Constructing the coefficient map}\label{source:DetSections:s1}

First give each output its own new variable $T_i$ and require the graph equations $T_i=f_i(x)$, or the single output test $T=g(x,b)$ with hidden bits. Use the trilinear tests, reference colors, dual labels and prescribed lines of Section~\ref{source:DetCircuits:s1}. Each scalar wire is represented on the first side by a projective line $[u_0:u_1]$ storing $u=u_1/u_0$, with the other side fixed at infinity. Prescribe inputs by $u_1=x_i u_0$ for input $i$ and likewise for scalar constants. Supply one input label even for any unused variable. Hidden bits use the two bilinear tests of the permanent transfer. Equality between two scalar wires is a single bilinear test. Use copies so that each gate has distinct input and output labels, and no two gates reuse the same triple.

Use multiplication as before, and for $w=u\pm v$ impose
\[
                (u_1v_0\pm u_0v_1)w_0-u_0v_0w_1=0 .
\]
This also vanishes at the triple of infinity lines. In order along the circuit each new variable is forced finite, with its intended value. The final tests prescribe $u_1=T_i u_0$ at the respective outputs. All scalar input and output tests use distinct auxiliary singletons on the first side.

The construction in \hyperref[source:DetDegrees]{the degree theorem} is affine linear on the input parameters $x,T$ and is injective. Indeed the coefficient recording each input or output test belongs to a distinct triple, and the marker tensor for that triple has a nonzero constant entry. Hence each parameter can be read from a separate coefficient. Size is linear in $s$ since a bounded number of labels of bounded dimensions are needed per input, output, gate and wire use.

\subsubsection{Global ideal equality}\label{source:DetSections:s2}

Let $J$ be the pullback of the relevant defining ideal to the coefficient parameters $x,T$. In the deterministic case write $I=(T_i-f_i(x):1\le i\le l)$. In the bit case take $I$ to be the principal ideal of the product. Before imposing the final tests every solution is complementary. Therefore the representation and limit statements in the degree theorem give the same zero set for $I,J$ in either case. Since $I$ is radical, by the graph presentation in the first case and distinct factors in the second, $J\subseteq I$.

Fix any point on this zero set. The incidence argument of Sections~\ref{source:DetCircuits:s2}--\ref{source:DetCircuits:s4} applies at this point. Indeed the tangent quadratic, the two marker derivatives and the spectral projector along the slice are independent of the values of the tests. The fiber before final tests consists of exactly one oriented choice in the deterministic case, and one for each bit vector in the bit case. It has zero tangent kernel. At a fixed input the bit equations are reduced, and all other constraints determine the scalar lines successively with unit linear coefficient in affine charts. This also covers copy gates, sum gates and inputs. For residuals omit the output tests on the first side only, retaining all invariant plane equations. The graph-chart argument there then determines unique analytic solutions of a subsystem near each incident pair, rejecting any nearby point that does not meet all the remaining tests in that chart.

In the deterministic case there is only one pair up to swap at the chosen point. Evaluate a nonzero marker coordinate for \textbf{each} output separately on the implicit solution. All the resulting analytic germs vanish along the nearby determinant closure, by compactness and swap symmetry. They pull back to units times $T_i-f_i(x)$ individually. In the bit case take the product of the germs for just the choices $b$ with $T=g(x,b)$ at the chosen point. These choices cover all incident pairs up to swap. The omitted branches give unit factors in the local ring.

Thus by the analytic ideal argument in that proof the completions of $I,J$ agree at every closed point of their zero set. This is automatic at all other closed points. Faithful flatness of completion gives equality at every maximal localization, hence equality of the two polynomial ideals. In the deterministic case setting $T_i=0$ now gives exactly the ideal of the original equations. All further affine specializations follow by substitution. The coefficient map stays injective on each affine subspace.

\subsubsection{Ordinary multiple points and their specialization}\label{source:DetSections:s3}

For example one can encode $\prod_{j=0}^{2^q-1}(T-jx)$ with $O(q)$ gates and labels by writing $j$ in bits. The resulting affine plane section has an ordinary $2^q$-fold point at the origin, with pairwise distinct tangent lines. Setting $x=0$ gives the local algebra $\mathbb C[T]/(T^{2^q})$ as the entire affine line section. These examples concern the intersection ideal, including nilpotents, even though the orbit closure itself is reduced.

\subsection{Arithmetic circuits as sections of the matrix multiplication orbit closure}
\label{source:MatrixProducts}

Write $V_N=\overline{\mathrm{GL}_{N^2}^3\cdot\mathrm{MM}_N}$ over $\mathbb C$ and let $W_N$ be the closure of the full matrix algebra in the space of algebra laws under a single basis change. In both cases use reduced vanishing ideals. We will construct sections common to the two varieties.

\textbf{Product theorem.} Let $g(X,b)$ be a division-free arithmetic circuit in ordinary parameters $X$ and $h$ bits $b$, with binary addition, subtraction and multiplication, and arbitrary complex constants. Count gates and input nodes in $s$. For every $N\ge c(s+1)$, for an absolute constant $c$, there is an affine-linear map $\Phi$ on the parameters $X,t$, giving unital algebra tables with radical cube zero, such that
\[
 \Phi^*I(V_N)=\Phi^*I(W_N)=
 \left(\prod_{b\in\{0,1\}^h}\big(t-g(X,b)\big)\right).
\]
Pullback means the generated ideal on the parameter space. Multiplicities in the product are intentional. The parameter $t$ need occur in just one entry. For a circuit without scalar inputs other than zero and one, setting all parameters to zero gives a binary table.

\textbf{Applications.}

\begin{itemize}
\item For every large $N$ there is a binary unital multiplication table outside $V_N$ such that every polynomial vanishing on $W_N$ but nonzero on the table has degree $2^{\Omega(N)}$ or more. This holds in particular for every equation of $V_N$ detecting the table.
\item For either ideal, every generating family has a member of border arithmetic circuit size at least $\exp(\Omega((\log N)^2/(\log\log N)^2))$. This uses the permanent theorem cited in \hyperref[source:Transfer]{the transfer argument}, including its allowance for arbitrary intermediate degrees.
\end{itemize}

The starting point is a projective matrix product criterion for degenerating a matrix algebra. We include the criterion with the local analytic detail required here. The key strengthening of its use in membership reductions is to recover the ideal of a product, including points where many branches coincide.

\subsubsection{An analytic chart for partial matrix products}\label{source:MatrixProducts:s1}

Fix a positive integer $r$, disjoint index sets $I,J$ and a partially specified array of nonzero $r$ by $r$ matrices $M_{ij}$, $i\in I,j\in J$. Let $N=r+|I|+|J|$. Give a central vertex $*$ size $d_*=r$ and each other vertex size $d_a=1$. Use a vector space with corners $U_{ab}$ of dimension $d_ad_b$ and one distinguished vector $e_a$ in each diagonal corner. Define a multiplication table $A$ as follows.

\begin{itemize}
\item Left and right multiplication by $e_a$ select corners with the corresponding first and second index. The $e_a$ are mutually orthogonal idempotents.
\item Among products of the remaining basis vectors the only nonzero ones allowed are $U_{i*}\times U_{*j}\to U_{ij}$, given by the specified bilinear forms $M_{ij}$ in the fixed bases. Missing pairs give zero.
\end{itemize}

The corner rule gives associativity and unit $e=\sum e_a$. The remaining vectors span an ideal with cube zero and split semisimple quotient, hence the radical. The table entries depend affinely on the array.

If there exist matrices $P_i,Q_j$ with $P_iQ_j$ a \textbf{nonzero} scalar multiple of $M_{ij}$ on every specified pair, then $A\in W_N$. Indeed first approximate the matrices by invertible ones, so their products converge projectively as required. In the full matrix algebra use blocks of the indicated sizes, with block identities for the $e_a$. Choose bases of the row and column corners given by the stacked rows of $P_i$ and the concatenated columns of $Q_j$. Choose a basis scalar in each specified output corner to obtain convergence to the indicated $M_{ij}$. Complete all other corner bases arbitrarily.

Rescale each basis vector by a small parameter to a weight. Give the idempotents weight zero, the selected row and column bases weight two, specified outputs weight four and all remaining vectors weight three. All products of radical basis labels except the desired ones acquire positive net exponent by the block rule. At each approximation choose the rescaling sufficiently small to make these unwanted structure constants tend to zero. The rescaling is independent of the convergence rate of the projective products. This proves the assertion.

In the other direction we need a local construction \textbf{on the ambient tensor space}. Near any one table of this form we construct holomorphic arrays $\widehat M_{ij}(T)$ agreeing with $M_{ij}$ along the whole local family. For $T$ in the matrix multiplication orbit in the neighborhood, these arrays admit invertible $P_i,Q_j$ with the prescribed projective products.

First normalize the bilinear tensor $T$ to the law
\[
       T'(x,y)=T\big(T(-,e)^{-1}x,T(e,-)^{-1}y\big)
\]
using the fixed $e$. The two operators are invertible near the table. This fixes all our tables. If $T(x,y)=c(a(x)b(y))$ with invertible maps $a,b$ to the matrix space and $c$ from it, the law in coordinates given by $c$ becomes $X b(e)^{-1}a(e)^{-1}Y$. Both matrix inverses exist by invertibility of the operators. Absorbing the middle matrix shows this law is isomorphic to full matrix multiplication.

Choose distinct complex $\alpha_a$ and form the operator of left multiplication for $T'$ by $\sum\alpha_a e_a$. Its spectral projections around small disjoint circles about the $\alpha_a$ are holomorphic in $T$ by the resolvent integral. Apply each to the vector $u$ obtained by solving $T'(u,e)=e$. On full matrix laws $u$ is the unit, and the projections are left multiplications by orthogonal idempotents summing to the unit, since the spectral projections are polynomials in the operator. The resulting vectors are those idempotents. On our entire family of tables they are exactly $e_a$.

Project each original corner basis vector by left and right multiplication by the respective resulting vectors, in fixed order. The combined list is still a basis near the table. On full matrix laws these independent vectors lie in the respective corners and hence are corner bases by the direct sum. In particular each idempotent has matrix rank $d_a$ by the dimension of its diagonal corner. Read off the specified product entries in the moving basis to define $\widehat M_{ij}$. On full matrix laws, in block coordinates adapted to the idempotents the row and column bases are invertible arrays and the output basis vectors are scalars, proving the promised projective product assertion. No associativity is required of general ambient tensors in order to define the holomorphic functions.

\subsubsection{Linear and bilinear tests on unknown projective vectors}\label{source:MatrixProducts:s2}

We describe an encoding with bounded matrix size $r$. There are two kinds of nodes, row and column. A node carries a vector of bounded length, up to scalar. There are boundedly many types on each side. A specified pair of types carries a fixed list of bilinear equations with coefficients $0,\pm1$, to be imposed at whichever edges of that type are present. For each edge we also specify a distinguished product of two coordinates which will be nonzero at the intended solutions. Some column nodes with two coordinates $(a,b)$ require the extra constraint $b=c a$, with $c$ an external parameter or constant.

Use an anchor row and column with specified product the identity. For actual invertible products, gauge by the inverse of the anchor row on the right of all rows and the inverse change on the left of all columns. The anchor row becomes the identity and the anchor column becomes projectively the specified anchor product, invertible near the family. Add a new fixed column for a row test and fix it against the row anchor. Similarly fix a testing row against the column anchor, multiplying its observed anchor value on the right by the inverse of the observed anchor product. Thus these testing matrices are holomorphic in the local observations, and on our family can be set arbitrarily to nonzero matrices. Individual representatives may be rescaled.

Write $Z=P_i$ for a row unknown and $Z=Q_j^{\mathsf T}$ for a column unknown. A test $ZB\in\mathbb C C$ uses a testing matrix $B$ and prescribed output $C$, transposing both and reversing the product for column tests. Here and below use all two-by-two minors with the observed output viewed as a vector to express proportionality, allowing zero for the unknown product. These are holomorphic equations linear in $Z$. Matrices described by lists of columns are padded by zero columns.

First encode the vector at each node as a projective matrix $Z$ whose slots (columns) are zero or signed copies of individual coordinates times designated standard basis vectors. Here are exact linear tests, including their scheme content.

\begin{itemize}
\item Reserve one positive slot per coordinate. Each used slot $\nu$ with label $a$ is tested by $B=[e_\nu]$, $C=[e_a]$.
\item Copy a coefficient from a slot $\mu$ of label $a$ to a slot $\nu$ of label $b$ by $B=[e_\mu,e_\nu]$, $C=[e_a,e_b]$. To make a negative copy, first copy into a fresh auxiliary slot $\gamma$ with the desired label $b$, then take $B=[e_\gamma,e_\gamma+e_\nu]$, $C=[e_b,0]$.
\item Force an unused slot $\nu$ to zero by $B=[e_\mu,e_\nu]$, $C=[e_a,0]$ with $\mu$ a positive slot of label $a$.
\item Impose the optional parameter condition using the two positive slots as in the copy test, replacing the second column of $C$ by $c$ times its basis vector.
\end{itemize}

Each condition says exactly that all entries other than the prescribed ones vanish or that two scalar coefficients satisfy the indicated linear relation. A constant unit entry of $C$ makes this true as equations over parameter rings. The positive slots give a linear inverse to the matrix encoding before the optional parameter condition.

To implement the edge equations, reserve disjoint slot sets for each pair of types. A slot in this set is zero on all other row or column types. Use a slot per signed monomial of each bilinear equation, with the signed coordinate on the row side and unsigned coordinate on the column side. Give the two copies output labels so that the outer product contributes to one matrix entry per equation. Also place the distinguished product at a separate entry with coefficient one. The positive slots and auxiliary slots from the linear encoding are private to their own side, having zero opposite slots. Choose $r$ once large enough for these slots and the output labels, which requires only constant size. For each edge specify the matrix unit of the distinguished entry. Since $P_i Q_j$ sums the outer products, the proportionality equations give exactly the bilinear equations after the linear substitutions.

These tests are necessary in the holomorphic chart of Section~\ref{source:MatrixProducts:s1} on the dense orbit. Conversely suppose all vector constraints hold and all distinguished products are nonzero. Then the table belongs to $W_N$. Indeed one may perturb the coordinate vectors slightly so all coordinates are nonzero, keeping signed copying and unused slots exact. This ensures that all the linear tests have nonzero products and correct limits, as the optional parameter test uses a first coordinate nonzero in the applications. The distinguished products stay nonzero as well, and all specified products have the required projective limits. Use the fixed test matrices and identity anchors literally and apply the approximation construction in Section~\ref{source:MatrixProducts:s1}. This argument also explains why allowing zero in the linear tests creates no difficulty here.

\subsubsection{Projective variables for a circuit}\label{source:MatrixProducts:s3}

A column wire has coordinates $(a,b)$, representing $b/a$. All primary wires have type zero. For every binary gate create two separate input copies of types one and two, even for repeated inputs. To copy between types use a row $(H,U)$ and impose $Ua=Hb$ separately on the original wire and the copy. Use a different row type for each of the two copy operations. Each input parameter or scalar is fixed by the optional parameter test on a primary wire.

For a Boolean input introduce a row $(H,U)$ of its own type and use the two equations on the one incident wire
\[
                    Ua=Hb,\qquad U(b-a)=0 .
\]
If $a=0$ these force $H=U=0$, impossible. Thus $a,H\ne0$ and in the normalized chart this is exactly the reduced Boolean equation.

For a gate use a row $(H,U,V,Z)$ of type determined by the operation. The input copies are indexed by $1,2$ and the output by $0$. Impose
\[
       U a_1=H b_1,\qquad V a_2=H b_2,\qquad Z a_0=H b_0.
\]
On the first edge also impose $Za_1=Vb_1$ for multiplication or $(Z-U\mp V)a_1=0$ for addition or subtraction. The distinguished product is $Ha$ on each edge here and in the preceding constructions.

In circuit order, finiteness of both inputs forces $H\ne0$, since otherwise $U,V,Z$ would all vanish. It then forces $a_0\ne0$, and the output is exactly the desired value. The copy equations likewise propagate finite values. Finish with the parameter test for $t$ on the output, introducing a fresh output by adding zero if necessary. There are only constantly many types and boundedly many tests per node apart from fan-out, with only linearly many edges in all. Extra isolated vertices permit any larger $N$.

Normalize all $a,H$ to one. For fixed parameters and \textbf{omitting the final test}, there is one solution per bit string, and they are reduced. Indeed in this chart the equations successively eliminate every coordinate in favor of the Boolean coordinates with equations $b^2=b$. The omitted test imposes exactly $t-g(X,b)=0$. These descriptions include the original matrix coordinates because the signed copying constraints are linear eliminations, with one normalization slot per projective matrix.

\subsubsection{Recovering the ideal}\label{source:MatrixProducts:s4}

First arrange distinct branches by replacing $g$ by
\[
                 g'(X,z,b)=g(X,b)+\sum_{i=1}^h z_i b_i
\]
for additional parameters $z_i$. This costs only linear size. Let $\Psi$ denote the family just constructed for $g'$ and $P'$ the product of its branch factors. Since every branch is realized in $W_N$ by Sections~\ref{source:MatrixProducts:s1}--\ref{source:MatrixProducts:s3}, polynomial division gives
\[
              \Psi^* I(V_N)\ \subseteq\ \Psi^* I(W_N)\ \subseteq\ (P').
\]

Fix \textbf{any} parameter point and use the ambient holomorphic observations from Section~\ref{source:MatrixProducts:s1} near the table there. The proportionality equations of Section~\ref{source:MatrixProducts:s2} define a closed incidence in a product of projective matrix spaces over that neighborhood. The fixed testing nodes and anchors have been eliminated by the gauge. With the final test omitted the fiber consists of the finitely many reduced solutions of Section~\ref{source:MatrixProducts:s3}. At each, a square subsystem of the equations has invertible Jacobian in the unknown projective coordinates, since the tangent space of this fiber is zero. The holomorphic implicit function theorem therefore gives an ambient local candidate for each branch. Any solution near the point must be one of these by compactness. On the parameter slice, these candidates are exactly the normalized circuit evaluations by uniqueness.

For each candidate take the minor of the last proportionality test comparing the two designated entries against the two entries $1,t$ of the specified result. More precisely, use their observed values and the testing matrix obtained from the anchor as in Section~\ref{source:MatrixProducts:s2}. Up to sign the minor on the slice is $t-g'(X,z,b)$, since the positive anchor slot of the output wire is normalized to one. Multiply these residuals over all candidates. This holomorphic germ vanishes on the dense matrix multiplication orbit wherever it meets the neighborhood, since there all tests have a solution. It vanishes on $V_N$ there by density in the complex topology, and restricts to $P'$ up to sign.

By \hyperref[source:Transfer]{the analytic test}, $P'$ belongs to the completed pullback ideal of $V_N$ at every parameter point. This membership descends to each local ring by faithful flatness of completion and hence holds globally, since a nonzero class survives in some localization at a maximal ideal. This proves equality throughout. Specialize $z=0$ to obtain the asserted ideal identity for $\Phi$, including repeated branches, by applying the specialization to the generators. All prescribed arrays are constant binary or have individual parameter or scalar entries, and the final parameter occurs in a single test in a single entry. This proves the product theorem.

\subsubsection{Consequences}\label{source:MatrixProducts:s5}

Take a circuit with $k$ squarings of an input $x$ and no bits. Set the output parameter $t=1$. The resulting line has both pullback ideals $(1-x^{2^k})$. Its point at $x=0$ is binary and lies outside both varieties. Every equation detecting this point must restrict to a nonzero polynomial divisible by $1-x^{2^k}$, so has degree at least $2^k$. For every sufficiently large $N$ we can take $k=\Omega(N)$ by the size estimate and padding.

For the circuit conclusion take the signed subset products of Section~\ref{source:Transfer:s3}. The sign is $\prod_j(2b_j-1)$ and the full circuit has size $O(n^2)$, with $2$ obtainable by addition. Choose $n$ a sufficiently small constant times $\sqrt N$, rounded down. The table entries are affine in $X,t$, using only polynomially many operations. The product theorem verifies the hypotheses of the local transfer, proving the claimed lower bound for both ideals, even for generators required only locally at the table $X=0,t=0$.

This last assertion does not say that every polynomial detecting the binary point of the degree argument needs a large circuit. The two applications use different slices.

\subsection{Degree exponential in the square of the matrix size for matrix multiplication equations}
\label{source:MatrixDegrees}

Let $V_N$ be the complex orbit closure of the size-$N$ matrix multiplication tensor and $W_N$ the full matrix algebra law closure under a single change of basis, as in \hyperref[source:MatrixProducts]{the projective product construction}.

\textbf{Theorem.} For every sufficiently large $N$, there is a rational affine line of unital multiplication tables with radical cube zero meeting $W_N$ and $V_N$ at the same finite set of at least $2^{\Omega(N^2)}$ points. Only a single structure constant varies. Consequently, for each of the two varieties, every polynomial separating any exterior point on this line has degree at least $2^{\Omega(N^2)}$. In particular this applies to a member of every set-theoretic defining family.

The rational data here use generic choices. The \hyperref[source:MatrixProducts]{binary exterior example} gives a separate, fully explicit degree bound.

\subsubsection{Many orthogonal configurations}\label{source:MatrixDegrees:s1}

Fix even $k\ge2$, $h=k/2$, and $U=\mathbb C^{4k}$. Choose general injective maps
\[
            A_i: \mathbb C^{h+1}\to U,\qquad
            B_j: \mathbb C^{h+1}\to U^*,\qquad 1\le i,j\le k .
\]
On the product of $2k$ copies of $\mathbb P^h$ with coordinates $x_i,y_j$ consider all $k^2$ equations
\[
                         (B_j y_j)(A_i x_i)=0 .                    \tag{T1}
\]
We prove that the solutions are reduced, finite, at least $2^{k^2/4}$ in number, and that projection to $x_1$ distinguishes them.

Write $D$ for the dimension of the affine parameter space of all the maps. For fixed projective points, evaluation of the maps on chosen representatives gives freely varying vectors and covectors. Failure of independence of the $k$ vectors by $l\ge1$, that is, rank $k-l$, costs $l(4k-k+l)$ dimensions by the rank formula.
The equations on covectors cost another $k(k-l)$, more than $k^2$ in total. Thus no such solution occurs for general parameters. At full vector rank the $k^2$ equations are independent in the covector parameters. The universal incidence there is smooth of dimension $D$ by working in affine charts of the projective points. Consequently generic smoothness gives a finite reduced fiber, possibly empty so far.

Its length is the intersection number
\[
            [\prod_i X_i^h\prod_j Y_j^h]\prod_{i,j}(X_i+Y_j)
\]
by the Chow ring of the product of projective spaces, since (T1) are divisors of the indicated bidegrees with proper intersection. This counts binary $k$ by $k$ arrays having all row and column sums $h$ by choosing the $X$ terms in precisely the one positions. Partition into two-by-two tiles and choose either permutation matrix on each tile independently. This proves the lower bound.

Now suppose two solutions have exactly $u$ coincident row points and $v$ coincident column points, with the positions fixed. With the points held fixed, evaluation of each map at two distinct points is surjective onto two vectors or two covectors, by independence of representatives. For the coincident points retain just one evaluation. Suppose the $2k-u$ evaluated vectors have full rank. Then the two sets of equations together impose $2k^2-uv$ independent linear conditions on the covectors. Indeed only pairs with both endpoints repeated are duplicated. A deficiency of $l$ in the vector rank loses at most $l$ conditions per evaluated covector, at most $2kl$ in total, since each constrained list is a subset of the full vector list. The cost of the deficiency is $l(4k-(2k-u)+l)\ge2kl$, so the same codimension bound holds without any rank restriction.

The dimension of the point choices is $(4k-u-v)h$. Thus the excess of incidence dimension over $D$ is at most
\[
                      uv-(u+v)k/2,
\]
strictly negative when $u>0$ unless $u=v=k$. The finitely many types prove the assertion for $x_1$.

Choose linear forms $L_0,L_1$ on the first row's coordinate space with $L_1$ nonzero on the solutions and $L_0/L_1$ taking distinct values. General choices work. Adjoin the equation
\[
                        L_0(x_1)=\theta L_1(x_1).                \tag{T2}
\]
This selects exactly the number of distinct $\theta$ just counted.

\subsubsection{Packing the subspaces into a multiplication table}\label{source:MatrixDegrees:s2}

Use the partial product construction of Section~\ref{source:MatrixProducts:s1} with central dimension $r=4k+1$. There will be $k$ free row matrices $P_i$ and $k$ free column matrices $Q_j$. We specify auxiliary tests that force their projective limits to be of the following shape, where $v_i=A_i x_i$ and $w_j=B_j y_j$ are written as coordinate vectors. In a row matrix $Z=P_i$ the first row is $(v_i^{\mathsf T},0)$ and the second has just the last coordinate $(v_i)_1$. All other rows vanish. In $Z=Q_j^{\mathsf T}$ use the identical prescription with $w_j$. By a general change of basis on $U$, the first coordinates of \textbf{all} these vectors and covectors at all the finitely many solutions can be taken nonzero. These are finitely many nonempty open conditions on the change of basis.

Use identity anchors and column tests $ZB\in\mathbb C C$ as in Section~\ref{source:MatrixProducts:s2}, transposing row tests for the column matrices. We give the row tests in detail.

\begin{itemize}
\item Force the first $4k$ columns into the first coordinate line by testing each $B=[e_l]$ against $C=[e_1]$. Force the last column and tie its coefficient to the first by testing $[e_1,e_r]$ against $[e_1,e_2]$. These tests use the \textbf{same} $4k+1$ fixed vertices for all $i$. Likewise share the transposed tests for all $j$.
\item For a given $i$ choose a matrix $B$ with first column $e_1$ and further columns a basis of the annihilator of $\operatorname{im}A_i$ in the first $4k$ coordinates, padded with zero final coordinates. Test against $[e_1,0,\ldots,0]$. This uses only one fixed vertex per $i$. For each $j$ do the same with $\operatorname{im}B_j$.
\item For (T2) use one extra test at $P_1$, taking $B=[e_1,c_0-\theta c_1]$ and target $[e_1,0]$. The vectors $c_0,c_1$ have final coordinate zero and represent extensions of $L_0,L_1$ from $\operatorname{im}A_1$ via the inverse of $A_1$ on its image. Choose the common basis in Section~\ref{source:MatrixDegrees:s2} so that $c_1=e_2$. This is possible by choosing the second coordinate functional on $U$ generally, hence taking its restriction for $L_1$. We may simultaneously insist that \textbf{every} coordinate of every solution vector and covector be nonzero. The test matrix is fixed by specifying its value on the row anchor, so only one entry of the array varies.
\item Prescribe $E_{22}$ as the projective product at all free pairs $(i,j)$. With the enforced shapes the product has $(1,1)$ entry $w_j^{\mathsf T}v_i$ and $(2,2)$ entry $(v_i)_1(w_j)_1$, and all other entries vanish. Thus the line condition implies (T1).
\end{itemize}

At every solution the free matrices just described and the indicated fixed matrices realize the tests as nonzero projective products, so the multiplication table lies in $W_N$. Conversely, if the table lies in $V_N$, take a sequence in the dense orbit converging to it. The holomorphic observations of Section~\ref{source:MatrixProducts:s1} admit invertible projective products there. After normalizing the anchors, take a projectively convergent subsequence of each unknown matrix. The fixed testing matrices converge projectively to the prescribed ones. Every line condition persists by the two-rowed minors, allowing zero products. The shape and linear tests recover nonzero vectors, since an entire limiting projective matrix cannot vanish. The free tests then recover (T1) and the extra test gives (T2). This proves the asserted intersection.

All generic choices may be made over the rationals by Zariski density. Annihilator bases can be taken rational by elimination. The total size before adding isolated vertices is $16k+6$, including the two anchors. Thus one can take $k$ even proportional to $N$. Restricting an equation to this one-entry line proves the result by the ordinary root bound.

Since the tensor space has $N^6$ coordinates, this bound is superpolynomial also in the number of coordinates. In particular any binary division-free arithmetic formula detecting one of the exterior points and vanishing on either variety has size at least $2^{\Omega(N^2)}$, by the bound on degree by the number of leaves. This formula conclusion permits arbitrary complex constants.

\subsection{Many generators for matrix multiplication and full matrix algebra closures}
\label{source:MatrixGenerators}

Use $V_N,W_N$ over $\mathbb C$ as in \hyperref[source:MatrixProducts]{the arithmetic section theorem}.

\textbf{Theorem.} For all sufficiently large $N$, both ideals have a common affine-linear section on $M=\Omega(N^3)$ coordinates with pullback ideal
\[
                         (T_1,\ldots,T_M)^D,\qquad D\ge 2^{cN^2}
\]
for an absolute $c>0$. Consequently, already locally at one point, every ideal generating set requires $\exp(\Omega(N^5))$ members. For polynomial generators this many must have degree at least $D$.

The argument adapts the idea of making many branches impose the same equations after specialization from \hyperref[source:DetGenerators]{the determinant generator count}. Here it is essential that one unknown matrix can test many arrays and that we can force it to repeat a single scalar.

\subsubsection{A scalar with many possible values}\label{source:MatrixGenerators:s1}

Take the $k$ by $k$ complete bipartite configuration of \hyperref[source:MatrixDegrees]{the degree proof}, including all its shape and subspace tests, but omit the last test on the first row involving $\theta$. Use as the two leading coordinates on $U$ general linear forms. Over the $D\ge 2^{k^2/4}$ solutions all coordinates used in the tests are nonzero and
\[
                       \beta=(v_1)_2/(v_1)_1
\]
takes $D$ distinct nonzero values. Regard the row and column unknowns as projective matrices, imposing the product-line conditions of Section~\ref{source:MatrixProducts:s1}. The solution scheme is precisely the finite reduced configuration. Indeed the anchor tests are linear elimination on the entries of the unknowns, with inverse given by reading the first row or first column, and on these shapes the remaining product-line conditions are exactly the orthogonality equations.

Let $r=4k+1$ as before. Add a free column $Q$ of the form
\[
                  Q=(u e_1-v e_2)e_1^{\mathsf T}+v e_r e_2^{\mathsf T}.
\]
This is imposed by two linear row tests. Project onto row 1 of $Q$ and require that part proportional to $E_{11}$. Project onto all other rows and require that part proportional to $-E_{21}+E_{r2}$. Each projection matrix is fixed via the opposite anchor. Prescribe $E_{22}$ as projective target for $P_1Q$. Thus
\[
                      (v_1)_1 u-(v_1)_2 v=0,
\]
so $(u:v)=(\beta:1)$ even scheme-theoretically on each branch.

Add a free row $H$ of shape
\[
            H=\sum_{i=1}^k e_i(a e_{2i-1}+b e_{2i})^{\mathsf T}
                         +a e_{k+1}e_r^{\mathsf T}.
\]
Again impose this by two column tests, projecting on the right to the odd positions through $2k$ together with $r$, and to the remaining positions. Require the corresponding coefficient matrices of $a,b$ respectively as targets. Require the projective product $HQ$ to have target $E_{k+1,2}$. This forces $au-bv=0$, hence $(a:b)=(1:\beta)$. All new products in these tests are nonzero. The extra variables are determined with no infinitesimal freedom.

\subsubsection{Many equations sharing this scalar}\label{source:MatrixGenerators:s2}

Take $k$ additional column vertices. Fix their matrices via the row anchor. For each use the first $k$ columns to put the entries of a $k$ by $k$ array $T$ in the odd rows through $2k$ and of $-X$ in the even rows through $2k$. Use column $k+1$ for the vector $e_r$ and put zero elsewhere. Prescribe $E_{k+1,k+1}$ for the product on the left by $H$. In the normalization $a=1$, this gives precisely $T=\beta X$.

Stack the $k$ pairs of arrays into parameter lists $T,X$ each of length $M=k^3$. Denote the resulting affine-linear family of tables by $A(T,X)$. All these entries are read directly on anchor products. The family is therefore injective. The total matrix size remains $O(k)$. By the forward and reverse criteria for projective products, for either variety the preimage as a set is exactly
\[
                     \bigcup_{\beta}\{(T,X):T=\beta X\}.
\]
In the reverse direction take projective limits in the anchor gauge. All the forced coordinates used for normalizations above are nonzero in every solution.

\subsubsection{Ideal on setting \texorpdfstring{$X=0$}{X=0}}\label{source:MatrixGenerators:s3}

For either variety let $J$ be its ideal pulled back by $A(T,0)$. Write $\mathfrak m=(T_1,\ldots,T_M)$. For any equation $F$ consider $F(A(zX,X))$ as a polynomial in $z,X$. Each component of degree $j$ in $X$ has degree at most $j$ in $z$ and vanishes at all $D$ scalars $\beta$. Thus for $j<D$ its coefficient of $z^j$, the degree-$j$ component of $F(A(X,0))$, vanishes. This gives $J\subseteq\mathfrak m^D$.

For the opposite inclusion work near $A(0,0)$ in the ambient tensor space for $V_N$. Use the holomorphic observations and anchor gauge of Section~\ref{source:MatrixProducts:s1}. Omit just the final $k$ product-line tests of Section~\ref{source:MatrixGenerators:s2}, retaining the tests fixing their column matrices. The remaining incidence in the free projective matrix variables has finite reduced fiber over the table, by Sections~\ref{source:MatrixGenerators:s1}--\ref{source:MatrixGenerators:s2}. Hence near each solution a square subsystem with invertible derivative in those variables determines them holomorphically by the implicit function theorem. Compactness of the product of projective spaces ensures all nearby solutions lie in the chosen neighborhoods. Along the slice the solutions before the omitted tests are constant, since the varied matrices enter only the omitted tests after the gauge.

For each solution evaluate one chosen scalar constraint of the omitted tests on its holomorphic candidate. Use the two-rowed minor comparing the chosen position with the target's unit position. This restricts on the slice to $T_i-\beta X_i$ in the indicated normalization. The product over all solutions vanishes on the nearby dense orbit and hence on $V_N$ near the table. By the \hyperref[source:Transfer]{analytic ideal argument}, restricting to $X=0$ puts every degree-$D$ monomial in the completed pullback ideal. The conclusion also holds for $W_N\subseteq V_N$. Faithful flatness gives equality at the origin. The set statement already gives equality at all other points. Thus $J=\mathfrak m^D$ globally.

The space $\mathfrak m^D/\mathfrak m^{D+1}$ has dimension $\binom{D+M-1}{M-1}$. Local generators must span it after pullback, as their multipliers act on it by constants. A polynomial of degree below $D$ gives zero there by affine linearity. Taking $k$ proportional to $N$ with isolated vertices added as necessary proves the theorem, using $\binom{D+M-1}{M-1}\ge (D/(M-1))^{M-1}$.

\subsubsection{An arrangement of planes on three parameters}\label{source:MatrixGenerators:s4}

The same construction gives a useful second section. Start again after the column $Q$ of Section~\ref{source:MatrixGenerators:s1} and introduce a second column $Q'$ defined like $Q$ with positions $3,4$ replacing $1,2$ and coefficients $u',v'$ replacing $u,v$. Explicitly,
\[
               Q'=(u'e_3-v'e_4)e_1^{\mathsf T}+v'e_r e_2^{\mathsf T}.
\]
Use two free rows with the following first rows, all unspecified entries there zero.
\[
               (a,b,a,b),\qquad (c,d,d,e).
\]
Give them the additional entries $a,c$ respectively in position $(2,r)$ and no others. The repeated entries of any one coefficient are prescribed by a single right projection onto their column positions and the corresponding coefficient matrix as target, including unused zero columns in one projection. Require the projective product of the first row matrix with each of $Q,Q'$ to be $E_{22}$. This gives $(a:b)=(1:\beta)$ and $(u':v')=(\beta:1)$. Use the same two targets on the second row matrix, giving $(c:d:e)=(1:\beta:\beta^2)$. In particular $c=0$ would force the whole matrix zero.

Finally use a fixed column matrix with first column $T e_1-X e_2-Y e_4$, second column $e_r$ and other columns zero. Against the second row matrix require $E_{22}$. Every prescribed product is nonzero on the intended witnesses. Thus the preimage for either variety is precisely the union of planes
\[
                    T=\beta X+\beta^2Y .
\]
The three parameters enter affinely, and $(T,X,Y)=(1,0,0)$ gives an exterior point. The $D$ projective normals are on a nonsingular conic, with no three collinear. All additional overhead is constant.

\subsection{Equations of tensor networks with a cycle}
\label{source:GraphEquations}

Let $G$ be any fixed finite simple graph containing a cycle. Give every edge bond dimension $N$ and every vertex $v$ physical dimension $N^{\deg v}$. Denote by $Y_{G,N}$ the reduced complex closure of tensor network realizations. This is the orbit closure of the product of the edge identity tensors, with factors grouped at each vertex, under the product of the physical general linear groups. Indeed realizations use arbitrary square local maps, and invertible maps are dense. For background see \href{https://arxiv.org/abs/2101.03148}{Bernardi, De Lazzari and Gesmundo}.

\textbf{Theorem.} For every sufficiently large $N$ the following statements hold.

\begin{enumerate}
\item On a rational affine line every equation separating any exterior point from $Y_{G,N}$ has degree at least $2^{\Omega(N^2)}$. There are exterior points there.
\item At one point the local ideal requires $\exp(\Omega(N^5))$ generators, with at least that many of degree $2^{\Omega(N^2)}$ or higher for polynomial generators.
\item The \hyperref[source:Transfer]{transfer theorem} and the external permanent bound give a member of border arithmetic circuit size at least $\exp(\Omega((\log N)^2/(\log\log N)^2))$ in every ideal-generating family.
\end{enumerate}

For a forest the edge flattening bounds and component rank-one conditions already suffice set-theoretically. In contrast, item 1 holds even for set-theoretic defining equations. To see the forest assertion, split a nonzero tensor by the component rank-one conditions. Root each tree. For each subtree take the span obtained by contracting the complement. The span lies in the physical space at the root of the subtree tensored with all child spans, since the child factors are disjoint. Expand its basis recursively in these spaces, padding each edge to dimension $N$. This gives the required network. The bounds are necessary by cutting the edges.

\subsubsection{A local retraction for induced subgraphs}\label{source:GraphEquations:s1}

More generally fix an induced subgraph $H$. At its vertex $i$ write the physical space as $V_i\otimes B_i$ where $V_i$ holds the internal edge slots and $B_i$ holds the slots crossing to the outside. Let $b_i=\dim B_i$, $B=\bigotimes_i B_i$, and $b=\dim B$. Let $E(T)$ be the tensor obtained by attaching the crossing identity tensors and the outside internal edge identities to an arbitrary tensor $T\in\bigotimes_i V_i$. Then $E$ is linear and takes $Y_{H,N}$ into $Y_{G,N}$.

Fix $T_0$ concise on every $V_i$, meaning the flattening onto each factor is surjective. Near $E(T_0)$ there is a holomorphic map $R$ such that
\[
 R(E(T))=T,\qquad R(Y_{G,N})\subseteq Y_{H,N}
\]
where both statements are local. The statement applies even at a concise tensor outside the subgraph variety.

Indeed flatten across the cut, taking columns on the $H$ side. At the embedded tensor the column span is $T\otimes B$, of dimension $b$. Fix $b$ columns which are $T\otimes e_\nu$ for a product basis of $B$, by fixing consistent coordinates on every outside internal edge. Their span $L$ varies holomorphically on an ambient neighborhood since a fixed minor stays nonzero. On the graph orbit these columns span the full column space by the cut bound. There they give
\[
                  L=(\bigotimes_i A_i)(T_H\otimes B)
\]
where $A_i$ are invertible local maps and $T_H$ is the graph tensor for $H$. The outside change of basis has no effect on this span.

Consider the linear system on endomorphisms of $V_i\otimes B_i$ that their action in slot $i$ sends $L$ into $L$. On $L=T\otimes B$ with $T$ concise its kernel is precisely
\[
                      I_{V_i}\otimes\operatorname{End}(B_i).
\]
Indeed each block on $V_i$ indexed by a pair of boundary basis elements must send $T$ into its own line, hence is scalar by conciseness. Similarly on the graph orbit the kernel is the conjugate of this algebra by $A_i$, since $T_H$ is concise by the edge identity formula. Thus on both loci its dimension is $b_i^2$.

At the central point take independent rows of the system of full row rank after discarding redundant equations. Complement them by $b_i^2$ fixed linear functionals to obtain an invertible system. Continue the boundary projector $I_{V_i}\otimes e_1 e_1^{\mathsf T}$ holomorphically by keeping its values on those functionals and solving the retained rows, which depend holomorphically on $L$. On the embedded locus it remains constant. On the graph orbit it belongs to the kernel. Take the spectral projector about one using a circle of radius $1/3$. This gives a holomorphic operator $P_i$ of rank $\dim V_i$ by continuity near the central projector. On the graph orbit it has the form
\[
             A_i(I_{V_i}\otimes p_i)A_i^{-1}
\]
where $p_i$ is a rank-one projector, by the resolvent formula and the rank. No bound on the conditioning of $A_i$ is required.

Apply $\bigotimes_i P_i$ to the chosen column indexed by all first boundary coordinates, and read out the first boundary coordinate at every site. This is $R$. It recovers $T$ on the embedded locus. On the graph orbit the projectors inside the $A_i$ send the possibly entangled boundary vector into a product of lines. Reading out therefore gives a local image of $T_H$, including possibly zero. The assertion extends by density and continuity since complex algebraic orbits are Euclidean dense in their closures.

It follows that for every concise point the pullback of the large ideal equals the small ideal locally. In fact, compose any equation of the smaller variety with $R$. Its germ belongs to the analytification of the larger ideal by the analytic Nullstellensatz and reducedness under complex analytification. Pull back by $E$ and use faithful flatness of the analytic local ring over the algebraic local ring. The opposite inclusion follows from the forward construction. This also proves the claim outside the smaller variety.

\subsubsection{Subdivisions preserving unital algebra sections}\label{source:GraphEquations:s2}

Choose a shortest cycle of length $l$ as $H$, so it is induced. In the \hyperref[source:MatrixProducts]{matrix construction}, let $A$ denote any table in an affine family of the displayed corner type, and let $T(A)$ be the tensor of
\[
                    (x_1,\ldots,x_{l-1})\longmapsto
                                   x_1\cdots x_{l-1}
\]
in the law $A$, in fixed bases. This is concise at every site by inserting the unit in the other inputs. On the full matrix law this tensor is the cycle tensor, up to fixed basis choices, by summing over the successive matrix indices. The map on laws is polynomial and equivariant for simultaneous change of basis. Therefore $A\in W_N$ implies $T(A)\in Y_{H,N}$.

Conversely inserting the fixed unit in all but the first two inputs takes any cycle realization into $V_N$ since contracting at an inserted site just places a matrix on the path, absorbable into an adjacent local map. This remains true on the closure. On $T(A)$ this operation recovers $A$. Moreover $T(A)$ is affine-linear on the families used here. In a basis product, intervening idempotents either select compatible corners or kill the term. Three radical inputs kill the product, and two radical inputs use at most one variable structure constant.

Consequently the pullback along $A\mapsto E(T(A))$ of the graph ideal contains the restricted ideal of $V_N$ and is contained in that of $W_N$. The containments follow locally at each parameter by the retraction and the two polynomial maps, hence globally. In \hyperref[source:MatrixDegrees]{the degree construction} the two endpoints have identical membership on the line. In \hyperref[source:MatrixGenerators]{the generator construction} they give the same power of a maximal ideal, and in \hyperref[source:MatrixProducts]{the arithmetic construction} they give the same product ideal. These observations prove all three assertions, since for fixed $G$ the ambient dimension and the cost of the affine substitutions are polynomial in $N$.

\subsection{At least \texorpdfstring{$\exp(\Omega(r^{5/2}))$}{exp(Omega(r to the power 5/2))} ideal generators at a single point of a Segre secant}
\label{source:SegreGenerators}

Work over an algebraically closed field of any characteristic. Let $V_r$ be the reduced border rank at most $r$ locus in $r$ by $r$ by $r$ tensors, and $C_r$ the reduced border cactus rank at most $r$ locus. There is a common affine-linear section on $M=\Omega(r^2)$ coordinates for which the pullback of \textbf{each} ideal is
\[
                 (T_1,\ldots,T_M)^D,\qquad D=2^{\Omega(\sqrt r)}.
\]
Here $r$ is any sufficiently large integer. Each ideal needs at least $\exp(\Omega(r^{5/2}))$ generators even locally at the central tensor of the section. For polynomial generators, at least this many have degree at least $D$.

This bound counts generators without imposing symmetry on them. It concerns the ideal with its scheme structure. On the displayed section alone one could define the underlying set with just the coordinate functions.

\subsubsection{A rank-one section with many simultaneous output constraints}\label{source:SegreGenerators:s1}

Take a positive integer $n$, put $D=2^n$ and $m=n^2$, and let $T,X$ be two $m$ by $m$ matrices of parameters. Choose constants $c_i$ so that all $D$ subset sums of $c_1,\ldots,c_n$ are distinct. There are finitely many proper linear hyperplanes to avoid over an infinite field. Write $\beta_b=\sum_i c_i b_i$ for a Boolean string $b$.

On projective coordinates $u,b_1,\ldots,b_n,z$, impose the quadrics
\[
         b_i^2=u b_i,\qquad
         uz=u\sum_i c_i b_i,\qquad
         z^2=z\sum_i c_i b_i
\]
and the matrix equation
\[
                            u^2 T-uz X=0 .
\]

As in \hyperref[source:SecProduct]{the product construction}, the projective scheme has no point at $u=0$. In the chart $u=1$ the bits give a product of rings and $z$ is determined, so the scheme over $S=k[T,X]$ is
\[
                  \coprod_b\operatorname{Spec} S/(T-\beta_b X).
\]
For matrices the parentheses denote the ideal generated by all entries.

Turn this scheme into a rank-one section as follows. In a symmetric matrix $A$ on the $n+2$ coordinates read each quadratic monomial as its matrix entry. Form a block diagonal matrix with blocks $A$, then the $n+2$ scalar checks, then the single matrix block $A_{uu}T-A_{uz}X$. On rank-one charts, a nonzero diagonal entry of $A$ kills all the other blocks by the two-rowed minors. The minors in $A$ express the normalized matrix as the square of its pivot column. These charts cover since $A$ cannot vanish and is symmetric of rank one. Thus this realizes the asserted relative scheme, even on nonreduced bases.

\subsubsection{Cost of the extension}\label{source:SegreGenerators:s2}

Denote the image of the $uu$ coordinate basis vector by $H$ and the images of the other symmetric coordinate basis vectors by $D_j$. There are $s=\binom{n+3}2-1$ such $D_j$. All but one have at most five supported columns, counting the two columns of an off-diagonal pair and the scalar checks using the monomial. Only $D_{uz}$ needs up to $m+5$ columns. It is essential to charge this larger cost only once.

Use the two-sided lift of Ganz~\cite[Theorem~3.1 and Section~6.3]{GanzUnit}, as in Section~\ref{source:SecProduct:s2}. Take $\ell_j=5$ for the small matrices and $\ell_{uz}=n+5$ for the large one. The required $2(\ell_j-1)(\ell_j-2)$ bounds the column support in each case. Factor each $D_j$ using its supported columns and a constant coordinate inclusion.

\subsubsection{The ideal}\label{source:SegreGenerators:s3}

The lift adds $3\ell_j$ private rows and columns per index and supplies $2\ell_j^2$ independent rank-one slices per index. The choice of $\ell_j$ can vary. Indeed the private block test in the cited construction is internal to each index. In a chart with a private pivot all other private blocks vanish by the minors between distinct blocks, and hence so do their mixed blocks. Their remaining contributions are multiples of the original $D_j$, by the single relation on the private block. The single-index test then gives the isolated sections. Along a rank-one point of the original graph the mixed entries are linear in the private entries. The minors with an original pivot express each private entry as quadratic in the private entries, so they vanish locally by Nakayama. The signed sums of lifts recover the $D_j$ and their span meets the graph exactly in the kernel of the $uu$ coordinate.

Adjoin the slice $H$ from $A=E_{uu}$. The resulting count $r_0=1+\sum_j 2\ell_j^2=O(n^2)$ exceeds the matrix side $2(n+2)+m+\sum_j 3\ell_j$ for large $n$. For given large $r$ take $n=\lfloor c\sqrt r\rfloor$ with $c>0$ sufficiently small. Add $r-r_0$ isolated diagonal slices on disjoint new coordinates and pad to size $r$. This adds just those isolated sections by the same pivot test. The entries of $T,X$ are read off from $H$ and the signed sum for $D_{uz}$, respectively.

The finite section module restricts to
\[
             S^{r-1}\oplus\bigoplus_b S/(T-\beta_b X).
\]
By Section~\ref{source:SecProduct:s3}, the pullback of $I(C_r)$ contains the $(r-1)$st Fitting ideal of this module, which is $\prod_b(T-\beta_b X)$ by the block presentation. These containments hold in every local ring and thus globally. Setting $X=0$ gives the power $\mathfrak m^D$ of the coordinate ideal in $T$.

Conversely, every point $T=\beta_b X$ has a rank-one witness of $uu$ entry one, so replacing $H$ by the witness gives a basis of rank-one slices. For any pulled-back equation $F(T,X)$ of $V_r$, take the degree-$j$ part in $X$ of $F(\theta X,X)$. This is polynomial in $\theta$ of degree at most $j$, vanishing at $D$ distinct scalars. For $j<D$ it vanishes identically. Its leading possible coefficient is exactly the degree-$j$ part of $F(X,0)$. This proves the reverse containment since $I(C_r)\subseteq I(V_r)$.

Finally $\mathfrak m^D/\mathfrak m^{D+1}$ has dimension $\binom{D+M-1}{M-1}$ for $M=m^2$. The logarithm is at least $(M-1)\log(D/(M-1))=\Omega(n^5)$. Any local generating family must span this quotient after restriction, and polynomials of degree less than $D$ map to zero.


\begin{thebibliography}{10}

\bibitem{LitBIP}
Markus Bl{\"a}ser, Christian Ikenmeyer, Vladimir Lysikov, Anurag Pandey, and
  Frank-Olaf Schreyer.
\newblock {Variety Membership Testing, Algebraic Natural Proofs, and Geometric
  Complexity Theory}.
\newblock \href{https://arxiv.org/abs/1911.02534}{arXiv:1911.02534}, 2019.

\bibitem{LitBB2}
Weronika Buczy{\'n}ska and Jaros{\l}aw Buczy{\'n}ski.
\newblock {Apolarity, border rank and multigraded Hilbert scheme}.
\newblock \href{https://arxiv.org/abs/1910.01944}{arXiv:1910.01944}, 2019.

\bibitem{LitBB}
Weronika Buczy{\'n}ska and Jaros{\l}aw Buczy{\'n}ski.
\newblock {Apolarity for border cactus decompositions}.
\newblock \href{https://arxiv.org/abs/2601.19558}{arXiv:2601.19558}, 2026.

\bibitem{LitB}
Jaros{\l}aw Buczy{\'n}ski.
\newblock {Cactus barriers}.
\newblock \href{https://arxiv.org/abs/2602.11309}{arXiv:2602.11309}, 2026.

\bibitem{UCR}
Ciro Ciliberto and Francesco Russo.
\newblock Varieties with minimal secant degree and linear systems of maximal
  dimension on surfaces.
\newblock {\em Advances in Mathematics}, 200:1--50, 2006.

\bibitem{LitDM}
Mat{\v e}j Dole{\v z}{\'a}lek and Mateusz Micha{\l}ek.
\newblock {Nonlinear methods for tensors: determinantal equations for secant
  varieties beyond cactus}.
\newblock \href{https://arxiv.org/abs/2602.12762}{arXiv:2602.12762}, 2026.

\bibitem{LitDK}
Jan Draisma and Jochen Kuttler.
\newblock {Bounded-rank tensors are defined in bounded degree}.
\newblock \href{https://arxiv.org/abs/1103.5336}{arXiv:1103.5336}, 2011.

\bibitem{LitEG}
Klim Efremenko, Ankit Garg, Rafael Oliveira, and Avi Wigderson.
\newblock {Barriers for Rank Methods in Arithmetic Complexity}.
\newblock \href{https://arxiv.org/abs/1710.09502}{arXiv:1710.09502}, 2017.

\bibitem{FultonYoung}
William Fulton.
\newblock {\em Young Tableaux: With Applications to Representation Theory and
  Geometry}, volume~35 of {\em London Mathematical Society Student Texts}.
\newblock Cambridge University Press, 1996.

\bibitem{Fulton1998}
William Fulton.
\newblock {\em Intersection Theory}.
\newblock Springer, 2 edition, 1998.

\bibitem{GanzUnit}
David Ganz.
\newblock Defining degree and universal linear sections of the unit tensor
  orbit closure.
\newblock \href{https://hexagonmath.org/2612.02199v1}{Hexagon preprint 2612.02199v1}, 2026.

\bibitem{GanzConcise}
David Ganz.
\newblock Minimal border rank of concise tensors is {NP}-hard in every
  characteristic: commuting matrices, {Hilbert} schemes of points, and
  equations.
\newblock \href{https://hexagonmath.org/2612.04058v1}{Hexagon preprint 2612.04058v1}, 2026.

\bibitem{LitHIL}
Jonathan~D. Hauenstein, Christian Ikenmeyer, and J.M. Landsberg.
\newblock {Equations for lower bounds on border rank}.
\newblock \href{https://arxiv.org/abs/1305.0779}{arXiv:1305.0779}, 2013.

\bibitem{UHeintz}
Joos Heintz.
\newblock Definability and fast quantifier elimination in algebraically closed
  fields.
\newblock {\em Theoretical Computer Science}, 24:239--277, 1983.

\bibitem{LitHi}
Lutz Hille.
\newblock {Moduli of Representations, Quiver Grassmannians, and Hilbert
  Schemes}.
\newblock \href{https://arxiv.org/abs/1505.06008}{arXiv:1505.06008}, 2015.

\bibitem{LitJLP}
Joachim Jelisiejew, J.M. Landsberg, and Arpan Pal.
\newblock {Concise tensors of minimal border rank}.
\newblock \href{https://arxiv.org/abs/2205.05713}{arXiv:2205.05713}, 2022.

\bibitem{LitK}
Pascal Koiran.
\newblock {On tensor rank and commuting matrices}.
\newblock \href{https://arxiv.org/abs/2006.02374}{arXiv:2006.02374}, 2020.

\bibitem{LitK2}
Pascal Koiran.
\newblock {On the uniqueness and computation of commuting extensions}.
\newblock \href{https://arxiv.org/abs/2401.01302}{arXiv:2401.01302}, 2024.

\bibitem{UKruskal}
Joseph~B. Kruskal.
\newblock Three-way arrays: rank and uniqueness of trilinear decompositions,
  with application to arithmetic complexity and statistics.
\newblock {\em Linear Algebra and its Applications}, 18:95--138, 1977.

\bibitem{ULM}
J.~M. Landsberg and Laurent Manivel.
\newblock On the ideals of secant varieties of {Segre} varieties.
\newblock {\em Foundations of Computational Mathematics}, 4:397--422, 2004.

\bibitem{LitLM}
J.M. Landsberg and Mateusz Micha{\l}ek.
\newblock {Abelian Tensors}.
\newblock \href{https://arxiv.org/abs/1504.03732}{arXiv:1504.03732}, 2015.

\bibitem{MTV2007}
Evgeny Mukhin, Vitaly Tarasov, and Alexander Varchenko.
\newblock Schubert calculus and representations of general linear group, \href{https://arxiv.org/abs/0711.4079}{arXiv:0711.4079}, 2007.

\bibitem{OpenAIHC}
{OpenAI}.
\newblock Circuit lower bounds for Hamiltonian cycle and the permanent.
\newblock \href{https://github.com/openai/math/blob/main/preprints/Circuit-lower-bounds-for-Hamiltonian-cycle-and-the-permanent-November-24-2026/paper.pdf}{Preprint, 24 November 2026}.

\bibitem{LitQi}
Yang Qi.
\newblock {Equations for the third secant variety of the Segre product of n
  projective spaces}.
\newblock \href{https://arxiv.org/abs/1311.2566}{arXiv:1311.2566}, 2013.

\bibitem{LitR}
Markus Reineke.
\newblock {Every projective variety is a quiver Grassmannian}.
\newblock \href{https://arxiv.org/abs/1204.5730}{arXiv:1204.5730}, 2012.

\bibitem{LitSS}
Marcus Schaefer and Daniel {\v S}tefankovi{\v c}.
\newblock {The Complexity of Tensor Rank}.
\newblock \href{https://arxiv.org/abs/1612.04338}{arXiv:1612.04338}, 2016.

\bibitem{LitSh}
Yaroslav Shitov.
\newblock {How hard is the tensor rank?}
\newblock \href{https://arxiv.org/abs/1611.01559}{arXiv:1611.01559}, 2016.

\bibitem{LitSn}
Andrew Snowden.
\newblock {Syzygies of Segre embeddings and Delta-modules}.
\newblock \href{https://arxiv.org/abs/1006.5248}{arXiv:1006.5248}, 2010.

\bibitem{Strassen1983}
Volker Strassen.
\newblock Rank and optimal computation of generic tensors.
\newblock {\em Linear Algebra and its Applications}, 52--53:645--685, 1983.

\end{thebibliography}
\end{document}